\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,automata}
\usepackage[hyphens]{url}
\usepackage[pdfauthor={David Ganz},
  pdftitle={Growth exponents of bounded l-ary partition functions: maximal growth, minimal growth and the Calkin-Wilf problems},
  pdfsubject={Bounded l-ary partition functions, joint spectral radius, Calkin-Wilf problems},
  pdfkeywords={l-ary partitions, hyper-l-ary expansions, Stern sequence, joint spectral radius, lower spectral radius, regular sequences, invariant polytopes},
  colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!60!black]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem*{theoremA*}{Theorem A}
\newtheorem*{theoremB*}{Theorem B}
\newtheorem*{theoremL*}{Theorem L}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\bkl}{b_{k,\ell}}
\newcommand{\Bkl}{B_{k,\ell}}
\newcommand{\aup}{\alpha^{+}}
\newcommand{\alo}{\alpha^{-}}
\newcommand{\jsr}{\hat\rho}
\newcommand{\lsr}{\check\rho}
\newcommand{\one}{\mathbf{1}}

\newcommand{\Good}{\mathcal{G}}

\newcommand{\ind}[1]{[\,#1\,]}

\DeclareMathOperator{\Mx}{Max}
\DeclareMathOperator{\Mn}{Min}

\usepackage{etoolbox}
\makeatletter
\newcommand{\LTfooterfill}{\vskip 0pt plus 1fil minus \textheight\relax}
\patchcmd{\LT@output}{\vss}{\LTfooterfill}{}{}
\patchcmd{\LT@output}{\vss}{\LTfooterfill}{}{}
\makeatother
\begin{document}

\title[Growth exponents of bounded $\ell$-ary partition functions]{Growth exponents of bounded $\ell$-ary partition functions:\\ maximal growth, minimal growth and the Calkin--Wilf problems}

\author{David Ganz}
\thanks{ORCID: 0009-0007-5800-6981.}


\date{December 26, 2026}

\begin{abstract}
Let $b_{k,\ell}(n)$ count representations of $n$ in base $\ell\ge 2$ with digits from $0$ to $k$. For $k\ge\ell-1$, let $\alpha^+(k)$ and $\alpha^-(k)$ be the upper and lower limits of $\log b_{k,\ell}(n)/\log n$. We classify every equality between consecutive values of either exponent. All such equalities occur below $\ell^2$. From $\ell^2-1$ onward a comparison of continuation counts shows that increasing the digit bound increases both exponents strictly. A separate finite-block argument gives explicit gaps on either side of the mean exponent $\log_\ell((k+1)/\ell)$ whenever $\ell$ does not divide $k+1$.

Below $\ell^2$ we give a borrow-based proof of the maximum formula of Dumont, Sidorov and Thomas, also recorded by Feng, Liardet and Thomas. Its consequence for Calkin--Wilf problem CW2 was stated explicitly by Gadagkar. We determine the exact minimum on every interval $[\ell^m,\ell^{m+1})$. For $2\ell-1\le k=a\ell+r<\ell^2$ with $0\le r<\ell-1$, a minimizer is $\ell^m+r+1$ for every $m\ge1$.

For $a\ge\ell$ and $0\le r\le 2\ell-2-a$, we obtain $\alpha^-(a\ell+r)=\log_\ell((a+\sqrt{a^2+4(r+1)})/2)$. For $\ell\le a\le 2\ell-1$ and $a-\ell<r\le\ell-2$, we obtain $\alpha^+(a\ell+r)=\log_\ell((a+1+\sqrt{(a+1)^2-4(\ell-1-r)})/2)$. The paper also gives explicit recurrences for repeated digits and a table of 121 upper exponents for bases $2$ through $8$.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Bounded \texorpdfstring{$\ell$}{l}-ary partitions}
Fix an integer base $\ell\ge2$ and a digit bound $k\ge0$. For $n\ge0$ let
\begin{equation}\label{eq:def}
\bkl(n)=\#\Bigl\{(a_p)_{p\ge0}\;:\;a_p\in\{0,1,\dots,k\},\ \sum_{p\ge0}a_p\ell^p=n\Bigr\},
\end{equation}
the number of partitions of $n$ into powers of $\ell$ in which each power is used at most $k$ times. Equivalently, $\bkl(n)$ counts the representations of $n$ in base $\ell$ with the redundant digit set $\{0,\dots,k\}$. Its generating function is the infinite product
\begin{equation}\label{eq:gf}
\Bkl(z)=\sum_{n\ge0}\bkl(n)z^n=\prod_{j\ge0}\bigl(1+z^{\ell^j}+z^{2\ell^j}+\dots+z^{k\ell^j}\bigr),
\end{equation}
which satisfies the Mahler-type functional equation $\Bkl(z)=(1+z+\dots+z^k)\,\Bkl(z^\ell)$.

Partitions into powers of a fixed base form a classical topic. The unrestricted case $k=\infty$ was studied by Mahler~\cite{mahler1940}, de Bruijn~\cite{debruijn1948} and Pennington~\cite{pennington1953}, who determined the asymptotics of $\log b_{\infty,\ell}(n)$. These are of order $(\log n)^2$, and de Bruijn found an oscillating second-order term. Knuth~\cite{knuth1966} gave an elementary treatment of the binary partition recurrence; the binary partition function is~\cite{oeisA018819}, and its values at even arguments are~\cite{oeisA000123}. Generating functions of partition problems of this kind were also studied by Carlitz~\cite{carlitz1965}. Arithmetic properties of $m$-ary partition functions were developed by Churchhouse~\cite{churchhouse1969}, R{\o}dseth~\cite{rodseth1970}, Andrews~\cite{andrews1971}, Gupta~\cite{gupta1972}, Dolph, Reynolds and Sellers~\cite{drs2000}, R{\o}dseth and Sellers~\cite{rodsethsellers2001}, Andrews, Fraenkel and Sellers~\cite{afs2015,afs2016}, Andrews, Brietzke, R{\o}dseth and Sellers~\cite{abrs2017}, Anders, Dennison, Lansing and Reznick~\cite{adlr2013} (parity of binary partition functions with general finite digit sets), Edgar~\cite{edgar2017}, Ulas and \.Zmija~\cite{ulaszmija2019} and \.Zmija~\cite{zmija2023,zmija2024}. Recent work on colored and polynomial variants includes \cite{dilchericksen2019,dilchericksen2026,kapre2612.00355,kapre2612.02731}. The general theory of partitions is treated in the monographs of Andrews~\cite{andrewsbook} and Andrews--Eriksson~\cite{andrewseriksson}.

For bounded multiplicities the case $k=\ell$ is particularly well known. The partitions are then called \emph{hyper-$\ell$-ary}~\cite{courtrightsellers2004,ejs2016,frankel2026}. For $\ell=2$, $b_{2,2}(n)=s(n+1)$, where $s$ is Stern's diatomic sequence~\cite{stern1858,lucas1878,lehmer1929,oeisA002487}, defined by $s(0)=0$, $s(1)=1$, $s(2n)=s(n)$ and $s(2n+1)=s(n)+s(n+1)$. For $\ell=3$ the hyperternary function $b_{3,3}$ is~\cite{oeisA054390}. Stern's sequence enumerates the positive rationals through the Calkin--Wilf tree~\cite{calkinwilf2000}. It carries a large literature~\cite{northshield2010,urbiha2001,dilcherstolarsky2007,klavzar2007,coons2010,adamczewski2010,baakecoons2018,monroe2021} and many generalizations~\cite{batesmansour2011,mansourshattuck2011,mansourshattuck2015,wakhare2018,mps2026,gkp2026}. Its maximal values were determined by Lucas~\cite{lucas1878} and studied further by Lansing~\cite{lansing2014}, Paulin~\cite{paulin2017} and Coons and Tyler~\cite{coonstyler2014}. The extremal problem is closely related to extremal values of continuants~\cite{ramharter1983,gaifulin2016}. Defant~\cite{defant2016} and Coons and Spiegelhofer~\cite{coonsspiegelhofer2017} determined the maximal order of $b_{\ell,\ell}$ for every base $\ell$. Two other simple cases are $b_{\ell-1,\ell}\equiv1$, by uniqueness of base-$\ell$ expansions, and $b_{\ell^2-1,\ell}(n)=\lfloor n/\ell\rfloor+1$. For $\ell=2$ the latter is a classical identity; see \cite{reznick1990} and the references there.

\subsection{Growth exponents and the Calkin--Wilf problems}
For finite $k$ the sequence $\bkl$ is $\ell$-regular in the sense of Allouche and Shallit~\cite{allouche1992,allouche2003,alloucheshallitbook}. This follows from Becker's theorem on Mahler-type functional equations~\cite{becker1994}, and also directly from the recurrence~\eqref{eq:rec} below. Arithmetic properties of the values of such Mahler products, including transcendence and irrationality exponents, have also been studied; see~\cite{coons2010,bellcoons2017,krisman2612.01215} for products closely related to $B_{2,2}(z)=\prod_j(1+z^{2^j}+z^{2^{j+1}})$. The average order of $\bkl$ is governed by the Mahler equation. By Bell and Coons~\cite{bellcoons2017} one has $\Bkl(z)\asymp(1-z)^{-\log_\ell(k+1)}$ as $z\to1^-$, so $\sum_{n<N}\bkl(n)$ has order $N^{\log_\ell(k+1)}$, with an oscillating factor in general~\cite{dumas2013,dumas2014,heubergerkrenn2020,coons2026}. The individual values $\bkl(n)$ fluctuate much more. Their upper and lower orders are the subject of this paper. For $k\ge\ell-1$ we put
\begin{equation}\label{eq:exponents}
\aup(k)=\aup_\ell(k)=\limsup_{n\to\infty}\frac{\log\bkl(n)}{\log n},\qquad
\alo(k)=\alo_\ell(k)=\liminf_{n\to\infty}\frac{\log\bkl(n)}{\log n},
\end{equation}
and we say that $\bkl$ has a \emph{growth exponent} if $\aup(k)=\alo(k)$.

Reznick~\cite{reznick1990} studied $\ell=2$. He showed that $b_{2^r-1,2}(n)\sim c\,n^{r-1}$ and that $b_{2k+1,2}(n)\asymp n^{\log_2(k+1)}$. He computed $\alo=0$ and $\aup=\log_2\frac{1+\sqrt5}{2}$ for $k=2$, and asked whether two-sided power bounds hold for all odd orders $k+1$. Protasov~\cite{protasov2000} treated general $\ell$ by a geometric method based on the joint spectral radius. He showed that, for $k+1\ge\ell+1$ and suitable nonnegative integer matrices $A_0,\dots,A_{\ell-1}$,
\[
\max_{\ell^{m-1}\le n<\ell^m}\bkl(n)\asymp\jsr^{\,m},\qquad \min_{\ell^{m-1}\le n<\ell^m}\bkl(n)\asymp\lsr^{\,m},
\]
where $\jsr$ and $\lsr$ are the joint and the lower spectral radius of $\{A_0,\dots,A_{\ell-1}\}$. Moreover
\[
\Bigl\lfloor\frac{k+1}{\ell}\Bigr\rfloor\le\lsr\le\frac{k+1}{\ell}\le\jsr\le\Bigl\lceil\frac{k+1}{\ell}\Bigr\rceil.
\]
In particular $\aup(k)=\log_\ell\jsr$ and $\alo(k)=\log_\ell\lsr$. Protasov also computed these numbers in several families: $\lsr=1$ for $\ell+1\le k+1\le 2\ell-1$, $\jsr$ equal to the golden ratio for $k=\ell$, $\jsr=2$ for $\ell+2\le k+1\le 2\ell-1$, and $\jsr=\lsr=(k+1)/\ell$ for $\ell\mid k+1$. For $\ell=2$ he computed the exact values for $k+1\in\{5,7,9,11,13\}$. Guglielmi and Protasov~\cite{gp2013} later developed an invariant-polytope algorithm and computed the exact values of $\jsr$ and $\lsr$ for $\ell=2$ and many more odd orders, and for one pair with $\ell=3$; see also~\cite{protasov2004,protasov2017,pjb2010}. The relation between regular sequences and the joint spectral radius is discussed in~\cite{coons2017,cem2022,cegm2023,coonsspiegelhofer2018,bellcoonshare2016}.

Calkin and Wilf, in an unpublished manuscript described by Coons~\cite{coons2026}, listed nine problems about $\bkl$. Coons~\cite{coons2026} recently answered five of the eight problems that were still open: CW1, CW3, CW4, CW5 and CW8. He proved, among other things, that $\bkl$ is monotone if and only if $\ell\mid k+1$, that it grows smoothly if and only if $k+1$ is a power of $\ell$, and that it grows at least linearly if and only if $k\ge\ell^2-1$. His list of remaining problems included CW6 and CW7 on digit sets, and the following question.
\begin{quote}
\textbf{CW2.} \emph{Is $k=\ell^2-1$ the first time we get linear maximum growth?}
\end{quote}
CW2 already follows from the maximal-order theorem of Dumont, Sidorov and Thomas~\cite[\S6.5, Prop.~6.9]{dst1999}. Gadagkar~\cite[Thm.~1]{gadagkar2026} states the answer explicitly. Coons~\cite{coons2026} also asks two questions about strict increase.
\begin{quote}
\emph{Is it always the case that $\aup(k)<\aup(k+1)$ for all $k\ge\ell-1$? What about the limit inferiors?}
\end{quote}

\subsection{Main results below \texorpdfstring{$\ell^2$}{l²}}
Throughout we write
\begin{equation}\label{eq:ar}
k=a\ell+r,\qquad 0\le r\le\ell-1,
\end{equation}
so that $\ell\le k\le\ell^2-1$ corresponds to $1\le a\le\ell-1$. We begin with the known maximum theorem. In the notation of Dumont, Sidorov and Thomas~\cite[\S6.5, Prop.~6.9 and proof]{dst1999}, $(d,q,r,s)=(\ell,k+1,a,r)$. Their two maxima $X_m,Y_m$ correspond to the two possible lengths of the sum in~\eqref{eq:rec}. For $a>r$ the two recursions give $X_m-Y_m=X_{m-1}$ and hence the scalar recursion below. Their alternating integers $n_m$ give equality. For $a\le r$ their geometric bound is attained by repeating $a$ and ending with zero. The initial-segment formulation follows by taking the maximum over successive windows, since the maxima increase. See also Feng, Liardet and Thomas~\cite[discussion following (15)]{flt2014} for the upper exponent.

\begin{theorem}[Dumont, Sidorov and Thomas~{\cite{dst1999}}]\label{thm:max-intro}
Let $\ell\ge2$ and $\ell\le k\le\ell^2-1$, write $k=a\ell+r$ as in~\eqref{eq:ar}, and put $c=\min(r+1,a+1)$. Define $y_0=1$, $y_1=a+1$ and $y_{m+2}=a\,y_{m+1}+c\,y_m$. Then for every $m\ge0$
\[
\max_{0\le n<\ell^{m+1}}\bkl(n)=y_m.
\]
For $m\ge1$ the maximum is attained at the integer $n_*$ with $m+1$ base-$\ell$ digits defined as follows. If $r\ge a$, then $n_*=(a\,a\cdots a\,0)_\ell$, with $m$ digits $a$. If $r<a$, then $n_*$ has last digit $0$, and for $1\le j\le m$ its digit in position $j$ is $a$ if $m-j$ is even and $r$ if $m-j$ is odd. Consequently
\[
\aup(k)=\log_\ell\rho_k,\qquad \rho_k=\frac{a+\sqrt{a^2+4c}}2,
\]
and $\max_{n<\ell^{m+1}}\bkl(n)=\frac{\rho_k+1}{\sqrt{a^2+4c}}\,\rho_k^{\,m}\,(1+o(1))$.
\end{theorem}

For $r\ge a$ we have $c=a+1$, $\rho_k=a+1$ and $y_m=(a+1)^m$. For $k=\ell$ the theorem gives Fibonacci maxima and the exponent $\log_\ell\frac{1+\sqrt5}2$, in agreement with Lucas, Defant and Coons--Spiegelhofer. The exponent for $a=1$ is in Protasov's work~\cite{protasov2000}.

\begin{corollary}[CW2, Gadagkar~{\cite[Thm.~1]{gadagkar2026}}]\label{cor:cw2-intro}
For every $\ell\ge2$,
\[
b_{\ell^2-2,\ell}(n)=O\bigl(n^{\theta_\ell}\bigr),\qquad \theta_\ell=\log_\ell\frac{(\ell-1)+\sqrt{(\ell-1)(\ell+3)}}{2}<1,
\]
and this exponent is sharp. Hence $\bkl(n)=o(n)$ for every $k<\ell^2-1$, while $b_{\ell^2-1,\ell}(n)=\lfloor n/\ell\rfloor+1$, and $\max_{n\le N}\bkl(n)$ is superlinear in $N$ for every $k>\ell^2-1$. So $k=\ell^2-1$ is the first, and the only, digit bound with linear maximal growth.
\end{corollary}

For $\ell=2$ the exponent is $\theta_2=\log_2\frac{1+\sqrt5}{2}\approx0.694$. For $\ell=3$ it is $\theta_3=\log_3(1+\sqrt3)\approx0.915$, and $\theta_\ell\to1$ as $\ell\to\infty$, with $1-\theta_\ell\sim\frac{1}{\ell^2\ln\ell}$.

Our lower bound uses a second inequality for the same borrow counts. We also determine an integer attaining every window minimum.

\begin{theorem}[Minimal growth below $\ell^2$]\label{thm:min-intro}
Let $\ell\ge2$ and $\ell\le k\le\ell^2-1$ with $k=a\ell+r$, and put $c'=\ell-1-r$. Define
\[
L_k=\begin{cases}a,& a+r\le\ell-1,\\[2pt] \dfrac{(a+1)+\sqrt{(a+1)^2-4c'}}{2},& a+r\ge\ell-1.\end{cases}
\]
(The two expressions agree when $a+r=\ell-1$.) Then $\min_{\ell^m\le n<\ell^{m+1}}\bkl(n)\ge C_1L_k^{\,m}$ for all $m\ge1$, and $\bkl(\ell^m)\le C_\varepsilon(L_k+\varepsilon)^m$ for every $\varepsilon>0$. Consequently $\alo(k)=\log_\ell L_k$. For $m\ge1$ a minimizing integer is $\ell^{m+1}-1$ when $k\le2\ell-2$. When $k\ge2\ell-1$ one may take $\ell^m+r+1$ if $r<\ell-1$ and $\ell^m$ otherwise.
\end{theorem}

The two theorems settle the monotonicity questions completely in this range.

\begin{corollary}[Strictness pattern]\label{cor:strict-intro}
Let $\ell\ge2$ and consider consecutive pairs $(k,k+1)$ with $\ell-1\le k<\ell^2-1$.
\begin{enumerate}[label=(\roman*)]
\item $\aup(k)=\aup(k+1)$ holds exactly for the $(\ell-1)(\ell-2)/2$ pairs with $k=a\ell+r$ and $1\le a\le r\le\ell-2$. For all other pairs $\aup(k)<\aup(k+1)$. The smallest example is $\aup_3(4)=\aup_3(5)=\log_32$.
\item $\alo(k)=\alo(k+1)$ holds exactly for the $\ell(\ell-1)/2$ pairs with $k\in[a\ell+\ell-1,\,(a+1)\ell+\ell-3-a]$ for some $0\le a\le\ell-2$. For all other pairs $\alo(k)<\alo(k+1)$.
\item (Protasov~\cite{protasov2000}) $\alo(k)=0$ if and only if $k\le2\ell-2$. In all other cases $\alo(k)\ge\log_\ell2$.
\item For $\ell-1\le k\le\ell^2-1$, the sequence $\bkl$ has a growth exponent if and only if $k\equiv-1\pmod\ell$.
\end{enumerate}
\end{corollary}

The failure of universal strict increase for the upper exponent follows already from~\cite{dst1999,protasov2000}, for instance at $(\ell,k)=(3,4)$. The lower plateau through $2\ell-2$ is recorded in~\cite{protasov2000,flt2014} and explicitly applied to Coons's question in~\cite[Thm.~2]{gadagkar2026}. Theorem~\ref{thm:strict-all} below shows that the lists in (i) and (ii) exhaust all equalities for $k\ge\ell-1$. The base-four example $\aup_4(5)=\aup_4(6)=1/2$ is also discussed in~\cite{trure}.

\subsection{The method}
The proofs rest on an elementary encoding. Since $k=a\ell+r<(a+1)\ell$, each admissible digit splits uniquely as $a_p=u_p+\ell v_p$ with $0\le u_p\le\ell-1$ and $0\le v_p\le a$, subject only to the condition that $v_p=a$ forces $u_p\le r$. Put $U=\sum u_p\ell^p$ and $V=\sum v_p\ell^p$. When $a\le\ell-1$ these are ordinary base-$\ell$ expansions, and $n=U+\ell V$. Thus $\bkl(n)$ counts the integers $V$ with digits in $[0,a]$ such that $\ell V\le n$ and no position carries a forbidden pair, a \emph{clash}, of the form $(u_p,v_p)$ with $v_p=a$ and $u_p>r$, where $U=n-\ell V$.

The digits of $U=n-\ell V$ are produced by a subtraction with borrows that runs from low to high positions. This turns $\bkl(n)$ into the number of accepted paths of a small automaton driven by the digits of $n$. Counting the good prefixes $T_p$ and the prefixes $s_p$ that cannot be extended by the digit $a$ yields the two inequalities
\[
T_{p+1}=(a+1)T_p-s_p,\qquad (a-r)T_p-s_p\;\le\; s_{p+1}\;\le\;(\ell-1-r)T_p .
\]
The left inequality leads to the known maximum recursion. To attain it, we track which prefixes end with a borrow. The right inequality gives the lower exponent. Counting prefixes that leave no borrow also gives the exact minimum, including the cases where the elementary estimate $T_p\ge a^p$ loses a constant factor.

\subsection{Beyond \texorpdfstring{$\ell^2$}{l²}}
We count strings of redundant digits with prescribed low-order residues and arbitrary final carry. Every such string extends to a complete representation after a bounded number of additional digits of the target. This allows us to compare exponents without fixing the final carry at each step.

\begin{theorem}[Growth for arbitrary digit bounds]\label{thm:whole-intro}
Let $\ell\ge2$ and $k\ge\ell-1$. If $\ell\mid k+1$, both exponents equal $\log_\ell((k+1)/\ell)$. Otherwise
\[
\alo(k)<\log_\ell((k+1)/\ell)<\aup(k).
\]
For every $k\ge\ell^2-1$ both $\alo(k)<\alo(k+1)$ and $\aup(k)<\aup(k+1)$ hold.
\end{theorem}

Section~\ref{sec:carry} gives quantitative gaps. Earlier density results already imply the existence criterion. Feng, Liardet and Thomas~\cite[Thm.~19 and Rem.~21(3)]{flt2014}, using Feng and Sidorov~\cite[Prop.~1.4]{fs2011}, give an exponent on a set of density one strictly below the mean exponent in the nondivisible case. Thus the lower limit is strictly below the mean, while the upper limit is at least the mean. Our finite argument gives strictness on both sides and also applies to nonconsecutive digit sets containing the ordinary digits.

The same residue counts give two closed formulas. On $k=a\ell+r$, $a\ge\ell$ and $0\le r\le2\ell-2-a$, the lower growth rate $\ell^{\alo(k)}$ is the positive root of $x^2-ax-(r+1)$ (Theorem~\ref{thm:lower-block}). When $\ell\le a\le2\ell-1$ and $a-\ell<r\le\ell-2$, the upper rate $\ell^{\aup(k)}$ is the larger root of $x^2-(a+1)x+\ell-1-r$ (Theorem~\ref{thm:family-proved}). The recurrences at powers and repeated digits in Section~\ref{sec:structure} supply the matching bounds. For other cases we use invariant polytopes~\cite{gp2013,gp2016,mejstrik2020}.

\begin{theorem}[Certified upper exponents]\label{thm:cert-intro}
For each of the $121$ pairs $(\ell,k)$ listed in Table~\ref{tab:certs}, with $2\le\ell\le8$, $k\ge\ell^2$ and $\ell\nmid k+1$, the upper exponent equals $\aup_\ell(k)=\log_\ell\jsr$, where $\jsr$ is the algebraic integer given in the table, with its minimal polynomial and an extremal product. In every case $\jsr>(k+1)/\ell$, so $\bkl$ has no growth exponent.
\end{theorem}

The binary entries overlap the computations of Protasov~\cite{protasov2000} and Guglielmi and Protasov~\cite{gp2013}, and $(3,13)$ occurs in~\cite{gp2013,pjb2010}. Table~\ref{tab:certs} identifies these overlaps. Section~\ref{sec:structure} also supplies symbolic lower bounds for upper exponents via powers, repunits and repeated digits.

Table~\ref{tab:summary} summarizes the formulas and selected bounds, with the residue class $-1$ treated separately. Both strict inequalities of Theorem~\ref{thm:whole-intro} apply throughout the remaining classes.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\caption{Selected results on the exponents. Apart from the first row, assume $\ell\nmid k+1$. Certified rows are listed in Table~\ref{tab:certs}.}\label{tab:summary}
\begin{tabular}{p{3.3cm}p{5.0cm}p{5.4cm}}
\toprule
range of $k$ & $\aup(k)$ & $\alo(k)$\\
\midrule
$\ell\mid k+1$ & $=\log_\ell\frac{k+1}\ell$ (Theorem~\ref{thm:residue}) & $=\log_\ell\frac{k+1}\ell$ (Theorem~\ref{thm:residue})\\
$\ell\le k<\ell^2$ & exact, Dumont et al.~\cite{dst1999} & exact (Theorem~\ref{thm:min-intro})\\
$k=\ell^2$ & certified through base $8$ & exact (Theorem~\ref{thm:lower-block})\\
$k=\ell^2+r$, $1\le r\le\ell-2$ & exact (Theorem~\ref{thm:family-proved}) & exact (Theorem~\ref{thm:lower-block})\\
$\ell<a<2\ell$, $r>a-\ell$ & exact (Theorem~\ref{thm:family-proved}) & exact if $a+r\le2\ell-2$ (Theorem~\ref{thm:lower-block})\\
$\ell<a<2\ell$, $r\le a-\ell$ & repeated-digit bounds in Section~\ref{sec:structure} and certified rows & exact if $a+r\le2\ell-2$ (Theorem~\ref{thm:lower-block})\\
$k\ge2\ell^2$ & bounds (Theorem~\ref{thm:gap}) and certified rows & bounds (Theorem~\ref{thm:gap})\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What is new}
The maximum formula, its recurrence and alternating maximizers in Theorems~\ref{thm:max-intro} and~\ref{thm:max} belong to Dumont, Sidorov and Thomas~\cite{dst1999}. The CW2 answer in Corollary~\ref{cor:cw2-intro} is the application made explicit by Gadagkar~\cite{gadagkar2026}. The upper plateau pattern is an immediate consequence of the known formula. The spectral framework and the two-sided bounds are due to Protasov~\cite{protasov2000}. The divisible case also appears in~\cite[Prop.~6.8]{dst1999}.

Our contribution below $\ell^2$ is a common borrow proof of the maximum formula and the lower-exponent classification, together with exact window minima (Theorem~\ref{thm:winmin}). The main extensions are the uniform comparison for consecutive digit bounds, the quantitative gaps about the mean and the two quadratic formulas above $\ell^2$. The computations supply individual upper exponents and tests of the remaining conjectures. We do not claim priority for all entries of the table.

\subsection{Organization}
Section~\ref{sec:prelim} gives the basic estimates and matrix representation. Sections~\ref{sec:encoding}--\ref{sec:min} treat the borrow automaton and finite extrema. Section~\ref{sec:carry} proves the general comparisons. Section~\ref{sec:beyond} gives the polytope computations. Section~\ref{sec:structure} connects the general bounds with explicit recurrences, and Section~\ref{sec:open} records the problem status.

\subsection*{Notation}
We write $[x,y]$ for the set of integers $x\le n\le y$ when no confusion can arise, $\ind{P}\in\{0,1\}$ for the indicator of a statement $P$, and $(d_m\cdots d_1d_0)_\ell=\sum_jd_j\ell^j$ for base-$\ell$ expansions. We write $\log_\ell$ for the base-$\ell$ logarithm and $f\asymp g$ if $c\,g\le f\le C\,g$ for positive constants $c$ and $C$. The spectral radius of a square matrix $A$ is $\rho(A)$. For a word $w=e_1e_2\cdots e_t$ over $\{0,\dots,\ell-1\}$ we write $A_w=A_{e_t}\cdots A_{e_2}A_{e_1}$; Section~\ref{sec:prelim} explains this ordering convention. The values $b(n)$ with $n<0$ are taken to be $0$.

\section{Preliminaries}\label{sec:prelim}

\subsection{The basic recurrence}
Comparing coefficients in $\Bkl(z)=(1+z+\dots+z^k)\Bkl(z^\ell)$ gives
\begin{equation}\label{eq:rec0}
\bkl(n)=\sum_{\substack{j\ge0\\ \ell j\le n\le \ell j+k}}\bkl(j),\qquad n\ge0 .
\end{equation}
Writing $n=\ell n'+e$ with $0\le e\le\ell-1$, the condition $\ell j\le n\le\ell j+k$ means $n'-\lfloor (k-e)/\ell\rfloor\le j\le n'$, so
\begin{equation}\label{eq:rec}
\bkl(\ell n+e)=\sum_{i=0}^{\lfloor (k-e)/\ell\rfloor}\bkl(n-i),\qquad n\ge0,\ 0\le e\le\ell-1,
\end{equation}
with the convention $\bkl(m)=0$ for $m<0$. Combinatorially, \eqref{eq:rec} records the choice of the lowest digit $a_0\equiv e\pmod\ell$, namely $a_0=e+\ell i$ with $0\le i\le\lfloor (k-e)/\ell\rfloor$, after which the remaining digits represent $n-i$. The identity \eqref{eq:rec} also holds for $n<0$, since then both sides vanish. Together with $\bkl(0)=1$ it determines $\bkl$.

We collect some elementary facts.

\begin{lemma}\label{lem:elementary}
Let $\ell\ge2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $b_{k,\ell}(n)\le b_{k',\ell}(n)$ for all $n$ whenever $k\le k'$.
\item If $k\ge\ell-1$ then $\bkl(n)\ge1$ for every $n\ge0$. If $k<\ell-1$ then $\bkl(n)=0$ for infinitely many $n$.
\item $b_{\ell-1,\ell}\equiv1$, and $b_{k,\ell}(n)=\ind{\text{all base-$\ell$ digits of $n$ are }\le k}$ for $0\le k\le\ell-1$.
\item For $m\ge1$, $b_{\ell^m-1,\ell}(n)$ is the number of partitions of $n$ into parts from $\{1,\ell,\dots,\ell^{m-1}\}$. In particular $b_{\ell^2-1,\ell}(n)=\lfloor n/\ell\rfloor+1$, and $b_{\ell^m-1,\ell}(n)\sim \ell^{-m(m-1)/2}n^{m-1}/(m-1)!$ as $n\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The digit sets are nested, so every representation counted by $b_{k,\ell}(n)$ is counted by $b_{k',\ell}(n)$.
(b) If $k\ge\ell-1$, the standard base-$\ell$ expansion of $n$ is admissible. If $k<\ell-1$, no number whose last digit is $\ell-1$ has a representation, since the last digit of a representation is $a_0\le k$ and $a_0\equiv n\pmod\ell$.
(c) If $k\le\ell-1$, the digits $a_p$ lie in $[0,\ell-1]$, and a representation with such digits is the base-$\ell$ expansion.
(d) Since $(1-z^{\ell^{m}\ell^j})/(1-z^{\ell^j})=1+z^{\ell^j}+\dots+z^{(\ell^m-1)\ell^j}$, the product telescopes:
\[
B_{\ell^m-1,\ell}(z)=\prod_{j\ge0}\frac{1-z^{\ell^{j+m}}}{1-z^{\ell^j}}=\prod_{i=0}^{m-1}\frac{1}{1-z^{\ell^i}}.
\]
This is the generating function of partitions into parts from $\{1,\ell,\dots,\ell^{m-1}\}$. For $m=2$, a partition of $n$ into parts $1$ and $\ell$ is determined by its number $j\in[0,\lfloor n/\ell\rfloor]$ of parts equal to $\ell$. The asymptotic formula is the classical one for partitions into a finite set of parts with greatest common divisor $1$; see~\cite[p.~256]{flajoletsedgewick} and Coons~\cite[(4)]{coons2026}.
\end{proof}

\begin{remark}
In particular every $\bkl$ with $k\ge\ell-1$ is bounded below by $1$ and above by a polynomial in $n$; by Theorem~\ref{thm:sandwich} below, $\bkl(n)\le Cn^{\log_\ell(a+1)}$ for $k=a\ell+r$. The bound $\bkl(n)\le\sum_{0\le j\le n/\ell}\bkl(j)$, which follows from~\eqref{eq:rec0}, will also be useful.
\end{remark}

\subsection{Average order}
For $X\ge0$ put $F_k(X)=\sum_{0\le n<X}\bkl(n)$, and $F_k(X)=0$ for $X\le0$. Then $F_k(X)$ is the number of finitely supported digit strings $(a_p)$ with $a_p\in[0,k]$ and value less than $X$.

\begin{lemma}\label{lem:average}
For every $X\ge1$,
\begin{equation}\label{eq:Frec}
F_k(X)=\sum_{d=0}^{k}F_k\Bigl(\Bigl\lceil\frac{X-d}{\ell}\Bigr\rceil\Bigr).
\end{equation}
Consequently $F_k(\ell^m)\le(k+1)^m$ for all $m\ge0$. If $k\ge1$ and $C=\lceil k/(\ell-1)\rceil$, then $F_k(\ell^m)\ge F_k(\ell^m-C)\ge (k+1)^{m-m_0}$ for all $m\ge m_0$, where $m_0$ is the least integer with $\ell^{m_0}>C$.
\end{lemma}

\begin{proof}
Split off the lowest digit $d=a_0\in[0,k]$. The value is $d+\ell j'$, where $j'$ is the value of the remaining string, and $d+\ell j'<X$ holds if and only if $j'<\lceil (X-d)/\ell\rceil$. This gives \eqref{eq:Frec}. Since $F_k$ is nondecreasing and $\lceil (X-d)/\ell\rceil\le\lceil X/\ell\rceil$, we get $F_k(X)\le(k+1)F_k(\lceil X/\ell\rceil)$. Iterating from $F_k(1)=1$ yields $F_k(\ell^m)\le(k+1)^m$.

For the lower bound note that $C(\ell-1)\ge k$, that is, $C+d\le C\ell$ for all $0\le d\le k$. For $X=\ell^m-C$ with $m\ge1$,
\[
\Bigl\lceil\frac{\ell^m-C-d}{\ell}\Bigr\rceil=\ell^{m-1}-\Bigl\lfloor\frac{C+d}{\ell}\Bigr\rfloor\ge\ell^{m-1}-C,
\]
so $F_k(\ell^m-C)\ge(k+1)F_k(\ell^{m-1}-C)$ whenever $\ell^{m-1}-C\ge1$. Iterating down to $m_0$ and using $F_k(\ell^{m_0}-C)\ge1$ proves the claim.
\end{proof}

For $k\ge1$ we have $F_k(\ell^m)\asymp(k+1)^m$, and the average of $\bkl$ over the window $[\ell^m,\ell^{m+1})$ is of order $((k+1)/\ell)^m$. For the window lower bound simply append a digit $1$ in position $m$ to all strings counted by $F_k(\ell^m)$. Much finer results are known. Bell and Coons~\cite{bellcoons2017} and Coons~\cite{coons2026} give $\Bkl(z)=C_{k,\ell}(z)(1-z)^{-\log_\ell(k+1)}(1+o(1))$ with an oscillating factor satisfying $C_{k,\ell}(z)=C_{k,\ell}(z^\ell)$, and Dumas~\cite{dumas2013,dumas2014} obtains $\sum_{n\le x}\bkl(n)=\psi(\log_\ell x)\,x^{\log_\ell(k+1)}(1+o(1))$ with a continuous $1$-periodic $\psi$, whenever the joint spectral radius is smaller than $k+1$. Heuberger and Krenn~\cite{heubergerkrenn2020} developed a general framework for the asymptotic analysis of summatory functions of regular sequences, including the fluctuating factors. Related Mellin-transform techniques for digital sums go back to Flajolet, Grabner, Kirschenhofer, Prodinger and Tichy~\cite{fgkpt1994}; see also~\cite{grabnerheuberger2006,ccw2026,ckl2026}. We need none of this.

\subsection{Exponents and windows}
Put
\[
\Mx_k(m)=\max_{0\le n<\ell^{m+1}}\bkl(n),\qquad \Mn_k(m)=\min_{\ell^m\le n<\ell^{m+1}}\bkl(n).
\]

\begin{lemma}\label{lem:windows}
Let $k\ge\ell-1$. Then
\[
\aup(k)=\limsup_{m\to\infty}\frac{\log \Mx_k(m)}{m\log\ell},\qquad \alo(k)=\liminf_{m\to\infty}\frac{\log \Mn_k(m)}{m\log\ell}.
\]
\end{lemma}

\begin{proof}
All values are at least $1$ by Lemma~\ref{lem:elementary}(b), so all logarithms are nonnegative. If $\ell^m\le n<\ell^{m+1}$, then $\log\bkl(n)/\log n\le\log\Mx_k(m)/(m\log\ell)$. Conversely, if $\Mx_k(m)\to\infty$, choose $n_m<\ell^{m+1}$ with $\bkl(n_m)=\Mx_k(m)$. Then $n_m\to\infty$ and $\log\bkl(n_m)/\log n_m\ge\log\Mx_k(m)/((m+1)\log\ell)$. This proves the first identity when $\Mx_k(m)\to\infty$. If $\Mx_k(m)$ stays bounded, both sides are $0$.

For the second identity, every $n\in[\ell^m,\ell^{m+1})$ has $\log\bkl(n)/\log n\ge\log\Mn_k(m)/((m+1)\log\ell)$, and the minimizer $n$ in the window satisfies $\log\bkl(n)/\log n\le\log\Mn_k(m)/(m\log\ell)$.
\end{proof}

\subsection{Transfer matrices}
Let $W=k+2$ and $x(n)=(\bkl(n),\bkl(n-1),\dots,\bkl(n-W+1))^{\mathsf T}\in\Z_{\ge0}^W$. For $0\le e\le\ell-1$ and $0\le t\le W-1$, write $e-t=\ell(-q_t)+f_t$ with $0\le f_t\le\ell-1$, so that $q_t=\lceil (t-e)/\ell\rceil$. Then \eqref{eq:rec} gives
\[
\bkl(\ell n+e-t)=\bkl(\ell(n-q_t)+f_t)=\sum_{i=0}^{\lfloor (k-f_t)/\ell\rfloor}\bkl(n-q_t-i).
\]
Since $q_t+i\le\lceil (k+1)/\ell\rceil+\lfloor k/\ell\rfloor\le k+1=W-1$ for $\ell\ge2$, all terms on the right are coordinates of $x(n)$. Define the $0/1$ matrix $A_e$ by
\begin{equation}\label{eq:Ae}
(A_e)_{t,s}=\ind{q_t\le s\le q_t+\lfloor (k-f_t)/\ell\rfloor},\qquad 0\le t,s\le W-1 .
\end{equation}
Then
\begin{equation}\label{eq:transfer}
x(\ell n+e)=A_ex(n)\quad(n\ge0),\qquad x(0)=e_1:=(1,0,\dots,0)^{\mathsf T},\qquad A_0e_1=e_1 .
\end{equation}
If $n=(d_t\cdots d_1d_0)_\ell$, then $x(n)=A_{d_0}A_{d_1}\cdots A_{d_t}e_1$ and $\bkl(n)=e_1^{\mathsf T}A_{d_0}\cdots A_{d_t}e_1$. Leading zeros do not matter because $A_0e_1=e_1$. Appending digits $e_1,e_2,\dots,e_s$ (in this order) to the right of the expansion of $n$ multiplies $x(n)$ by $A_w:=A_{e_s}\cdots A_{e_1}$, the word $w=e_1\cdots e_s$ being read in the order in which digits are appended. This representation exhibits $\bkl$ as an $\ell$-regular sequence of rank at most $k+2$, in the sense of Allouche and Shallit~\cite[Thm.~2.2]{allouche1992}; compare Becker~\cite{becker1994}, Nishioka~\cite{nishioka1996} and Mahler~\cite{mahler1929} for the functional-equation side. Each row of $A_e$ contains a block of consecutive ones of length $\lfloor (k-f_t)/\ell\rfloor+1\in\{a,a+1\}$ if $k=a\ell+r$; compare~\cite[Lemma~8]{protasov2000}, where the same recursion is used on a window of the smaller size $\lceil k/(\ell-1)\rceil$; see Proposition~\ref{prop:window} below.

\begin{proposition}[Minimal window]\label{prop:window}
Let $k\ge\ell-1$ and $s_0=\lceil k/(\ell-1)\rceil$. For $t<W$ and every $e$, the largest column index used in row $t$ of $A_e$ is $\lfloor(t-e+k)/\ell\rfloor$. Consequently:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the vector $y(n)=(\bkl(n),\dots,\bkl(n-s_0+1))^{\mathsf T}$ satisfies $y(\ell n+e)=B_ey(n)$, where $B_e$ is the upper left $s_0\times s_0$ block of $A_e$, and no smaller initial window is closed under the displayed row recursions;
\item every column of $A_e$ with index larger than $\lfloor(2k+1)/\ell\rfloor$ vanishes;
\item $\jsr(A_0,\dots,A_{\ell-1})=\jsr(B_0,\dots,B_{\ell-1})$.
\end{enumerate}
\end{proposition}

\begin{proof}
Row $t$ uses the columns $q_t,\dots,q_t+\lfloor(k-f_t)/\ell\rfloor$, and $q_t+\lfloor(k-f_t)/\ell\rfloor=\lfloor(\ell q_t+k-f_t)/\ell\rfloor=\lfloor(t-e+k)/\ell\rfloor$, because $\ell q_t-f_t=t-e$. Rows $t<s$ therefore use only columns $<s$ if and only if $\lfloor(s-1+k)/\ell\rfloor\le s-1$ (take $e=0$), that is, if and only if $k\le(\ell-1)s$. This gives (a). The largest index used by any row is $\lfloor(W-1+k)/\ell\rfloor=\lfloor(2k+1)/\ell\rfloor$, which gives (b). For (c), (a) shows that each $A_e$ is block lower triangular, with diagonal blocks $B_e$ and $D_e$, where $D_e$ is the lower right block. For $t\ge s_0$, the entries $(A_e)_{t,j}$ with $j\ge t$ vanish unless $j=t=s_0=k/(\ell-1)$, so every $D_e$ is lower triangular with diagonal entries in $\{0,1\}$, and $\jsr(D_0,\dots,D_{\ell-1})\le1$. The joint spectral radius of a block triangular family is the maximum of the joint spectral radii of its diagonal blocks~\cite{bergerwang1992,jungersbook}. Finally, $\jsr(B_0,\dots)\ge1$, because the first coordinate of $B_{d_0}\cdots B_{d_t}e_1$ is $\bkl(n)\ge1$.
\end{proof}

For $\ell=2$ the minimal window has size $s_0=k$, which is the size of Protasov's matrices for $\ell=2$ (in~\cite{protasov2000,gp2013} the number of digits $k+1$ is called $r$, and the matrices are $(r-1)\times(r-1)$). For larger $\ell$ the reduction is substantial. For example, for $(\ell,k)=(3,10)$ one has $W=12$ but $s_0=5$, and the columns of $A_e$ with index above $7$ vanish; compare Appendix~\ref{app:example}. In the certificates of Section~\ref{sec:beyond} we work with the full matrices $A_e$ of size $W$, which makes the verifier simpler. Since only the first $s_0$ coordinates influence $\bkl$, invariant polytopes could equally be computed for the blocks $B_e$.

\begin{example}\label{ex:stern-mats}
For $\ell=k=2$ we have $W=4$ and
\[
A_0=\begin{pmatrix}1&1&0&0\\0&1&0&0\\0&1&1&0\\0&0&1&0\end{pmatrix},\qquad
A_1=\begin{pmatrix}1&0&0&0\\1&1&0&0\\0&1&0&0\\0&1&1&0\end{pmatrix}.
\]
Both matrices have spectral radius $1$, while $\rho(A_1A_0)^{1/2}=\frac{1+\sqrt5}2$. For $\ell=2$ and $k=4$ the six-dimensional matrices satisfy $\rho(A_0)=\rho(A_1)=1+\sqrt2\approx2.4142<2.5$, while $\rho(A_1A_0)^{1/2}\approx2.5386>2.5=(k+1)/\ell$. This value is the joint spectral radius; see Table~\ref{tab:certs} and~\cite{protasov2000,gp2013}.
\end{example}

\subsection{Joint and lower spectral radius}
For a finite family $\mathcal A=\{A_0,\dots,A_{\ell-1}\}$ of real $W\times W$ matrices and any submultiplicative norm, the \emph{joint spectral radius} and the \emph{lower spectral radius} are
\[
\jsr(\mathcal A)=\lim_{t\to\infty}\max_{|w|=t}\|A_w\|^{1/t},\qquad
\lsr(\mathcal A)=\lim_{t\to\infty}\min_{|w|=t}\|A_w\|^{1/t}.
\]
The first notion goes back to Rota and Strang~\cite{rotastrang1960}, and the second to Gurvits~\cite{gurvits1995}; see the monograph of Jungers~\cite{jungersbook} and the survey of Breuillard~\cite{breuillard2022}. Both limits exist by Fekete's lemma, and they do not depend on the norm. Moreover $\max_{|w|=t}\rho(A_w)^{1/t}\le\jsr\le\max_{|w|=t}\|A_w\|^{1/t}$ for every $t$. The Berger--Wang theorem~\cite{bergerwang1992} (see also~\cite{elsner1995}) says that $\jsr=\limsup_t\max_{|w|=t}\rho(A_w)^{1/t}$. For a single matrix this is Gelfand's formula~\cite{gelfand1941}. The joint spectral radius is continuous in the family~\cite{heilstrang1995}. The lower spectral radius is in general only upper semicontinuous; Bochi and Morris~\cite{bochimorris2015} describe its continuity points. Joint spectral radii appeared early in the study of refinement equations and wavelets~\cite{daubechieslagarias1992,daubechieslagarias1992b} and of desynchronized systems in control~\cite{kozyakin1990,barabanov1988}. Extremal norms, that is norms with $\max_e\|A_e\|=\jsr$, exist for irreducible families~\cite{barabanov1988,wirth2002,protasov1996,protasov1997}.

The family $\mathcal A$ has the \emph{finiteness property} if $\jsr=\rho(A_w)^{1/|w|}$ for some word $w$, which is then called \emph{spectrum maximizing}. Lagarias and Wang~\cite{lagariaswang1995} conjectured that every finite family has this property. The conjecture is false, as shown by Bousch and Mairesse~\cite{bouschmairesse2002}, Blondel, Theys and Vladimirov~\cite{btv2003}, and Kozyakin; an explicit counterexample was given by Hare, Morris, Sidorov and Theys~\cite{hmst2011}. See also Morris and Sidorov~\cite{morrissidorov2013}, Jenkinson and Pollicott~\cite{jenkinsonpollicott2018} and Dai, Huang and Xiao~\cite{dhx2011} for the ergodic-theoretic side. Nevertheless, most families arising in applications seem to possess spectrum maximizing products, and the invariant-polytope algorithm of Guglielmi and Protasov~\cite{gp2013,gp2016}, developed further by Mejstrik~\cite{mejstrik2020} and preceded by the complex-polytope approach of Guglielmi, Wirth and Zennaro~\cite{gwz2005,guglielmizennaro2009}, often proves this property and computes $\jsr$ exactly. The joint spectral radius of a pair of matrices is not computable to arbitrary precision in polynomial time unless $\mathrm{P}=\mathrm{NP}$, and deciding whether it is at most $1$ is undecidable~\cite{blondeltsitsiklis1997,blondeltsitsiklis2000}. Many approximation schemes are available: Gripenberg's branch-and-bound method~\cite{gripenberg1996}, the tree-based method of M\"oller and Reif~\cite{mollerreif2014}, sum-of-squares relaxations~\cite{parrilojadbabaie2008}, path-complete Lyapunov functions~\cite{ajpr2014}, conic programming~\cite{pjb2010}, $p$-radius methods~\cite{jungersprotasov2011}, ergodic lower bounds~\cite{morris2010}, methods exploiting graph structure~\cite{cgp2018}, and the experimental comparisons in~\cite{changblondel2013}. Nonnegative families are particularly tractable~\cite{jpb2008,jpb2009}, and the classical Perron--Frobenius theory~\cite{perron1907,frobenius1912,kreinrutman1948,seneta,bermanplemmons,hornjohnson,lindmarcus} is used throughout.

For regular sequences in general, Coons~\cite{coons2017} showed that the maximal order of growth is $\log_\ell$ of the joint spectral radius of a linear representation. The spectral theory of regular sequences is developed in~\cite{cem2022,cegm2023,coonsspiegelhofer2018}, and growth classifications of matrix semigroups appear in~\cite{bellcoonshare2016}. For $\bkl$ we need only the following lemma.

\begin{lemma}\label{lem:jsr}
Let $k\ge\ell-1$ and let $A_0,\dots,A_{\ell-1}$ be the matrices~\eqref{eq:Ae}. Then
\[
\limsup_{m\to\infty}\Mx_k(m)^{1/m}=\jsr(A_0,\dots,A_{\ell-1}),
\]
so that $\aup(k)=\log_\ell\jsr(A_0,\dots,A_{\ell-1})$.
\end{lemma}

\begin{proof}
Use the norm $\|M\|=\max_j\sum_i|M_{ij}|$. Every $n<\ell^{m+1}$ has an expansion of length $m+1$ (with leading zeros), so $\bkl(n)=e_1^{\mathsf T}A_we_1\le\|A_w\|$ for a word $w$ of length $m+1$. Hence $\Mx_k(m)\le\max_{|w|=m+1}\|A_w\|$, and $\limsup\Mx_k(m)^{1/m}\le\jsr$.

For the lower bound fix $n_0\ge W$ with $h$ base-$\ell$ digits. Since $k\ge\ell-1$, all coordinates of $x(n_0)$ are at least $1$. For a word $w$ of length $t$ let $N$ be the integer obtained by appending $w$ to the digits of $n_0$, so that $N<\ell^{h+t}$ and $x(N)=A_wx(n_0)\ge A_w\one$ entrywise, where $\one$ is the all-ones vector. Since $A_w\ge0$, the vector $A_w\one$ has coordinate sum $\sum_{i,j}(A_w)_{ij}\ge\|A_w\|$. Hence some coordinate of $x(N)$, that is some value $\bkl(N-s)$ with $0\le s<W$, is at least $\|A_w\|/W$. Therefore $\Mx_k(h+t-1)\ge W^{-1}\max_{|w|=t}\|A_w\|\ge W^{-1}\jsr^{\,t}$, because $\max_{|w|=t}\|A_w\|\ge\jsr^t$ for every $t$ by submultiplicativity. Thus $\liminf_m \Mx_k(m)^{1/m}\ge\jsr$. The formula for $\aup$ follows from Lemma~\ref{lem:windows}.
\end{proof}

\begin{remark}
The proof shows more: $W^{-1}\jsr^{\,m-h+1}\le\Mx_k(m)\le\max_{|w|=m+1}\|A_w\|$. For irreducible families the right side is $O(\jsr^m)$ by the existence of an extremal norm. In general it is $O(m^{W}\jsr^m)$. Protasov~\cite[Thm.~1]{protasov2000} proves the sharper two-sided estimate $\Mx_k(m)\asymp\jsr^m$ for all $k\ge\ell$. We will not need it, since our explicit results give two-sided bounds directly.
\end{remark}

We state Protasov's theorem in our notation. We use it only for comparison and for the attribution of Corollary~\ref{cor:strict-intro}(iii).

\begin{theorem}[Protasov~{\cite[Thm.~1 and Cors.~2--3]{protasov2000}}]\label{thm:protasov}
Let $\ell\ge2$ and $k\ge\ell$. There are $0/1$ matrices $\tilde A_0,\dots,\tilde A_{\ell-1}$ of size $s=\lceil k/(\ell-1)\rceil$, and positive constants $\alpha_1,\dots,\alpha_4$, such that for all sufficiently large $m$
\[
\alpha_1\jsr^m\le\max_{\ell^{m-1}\le n<\ell^m}\bkl(n)\le\alpha_2\jsr^m,\qquad
\alpha_3\lsr^m\le\min_{\ell^{m-1}\le n<\ell^m}\bkl(n)\le\alpha_4\lsr^m,
\]
where $\jsr=\jsr(\tilde A_0,\dots,\tilde A_{\ell-1})$ and $\lsr=\lsr(\tilde A_0,\dots,\tilde A_{\ell-1})$. Moreover
\begin{equation}\label{eq:protasov-sandwich}
\Bigl\lfloor\frac{k+1}\ell\Bigr\rfloor\le\lsr\le\frac{k+1}\ell\le\jsr\le\Bigl\lceil\frac{k+1}\ell\Bigr\rceil,
\end{equation}
and in particular $\aup(k)=\log_\ell\jsr$, $\alo(k)=\log_\ell\lsr$ and $\alpha_3n^{\alo(k)}\le\bkl(n)\le\alpha_2\ell\, n^{\aup(k)}$ for all $n>\ell(k+1)$.
\end{theorem}

Protasov's matrices are exactly the blocks $B_e$ of Proposition~\ref{prop:window}. Indeed, he works with the same vector $v(n)=(\bkl(n),\dots,\bkl(n-s+1))^{\mathsf T}$ and the same relations $v(\ell n+e)=\tilde A_ev(n)$~\cite[(34), (35) and Lemma~8]{protasov2000}. His dimension is $s=k'+\lceil(k'+r'-1)/(\ell-1)\rceil$, where $k+1=k'\ell+r'$ with $0\le r'<\ell$~\cite[(32)]{protasov2000}, and since $k=k'\ell+r'-1$ this equals $\lceil k/(\ell-1)\rceil=s_0$. For $\ell=2$ and $k=6$, for example, the two $6\times6$ matrices displayed in~\cite[\S8.3]{gp2013} coincide with our $B_0$ and $B_1$. Hence $\jsr$ and $\lsr$ in Theorem~\ref{thm:protasov} are the joint and lower spectral radii of $B_0,\dots,B_{\ell-1}$, and $\jsr$ is also the joint spectral radius of the full family~\eqref{eq:Ae} by Proposition~\ref{prop:window}(c) (or Lemma~\ref{lem:jsr}). The full lower spectral radius is at least that of the blocks $B_e$ by restricting each product to its upper left block. We use the smaller matrices for lower spectral radii.

\subsection{Two classical inputs}
The residue class $k\equiv-1\pmod\ell$ behaves differently from all other classes, and the general sandwich bounds~\eqref{eq:protasov-sandwich} follow from it. Both results are known. We include short proofs because we use them repeatedly and because the proofs illustrate the average-order technique.

\begin{theorem}[Residue class $-1$]\label{thm:residue}
Let $a\ge0$ and $k=a\ell+\ell-1$. Then
\begin{equation}\label{eq:A1}
b_{k,\ell}(n)=\sum_{0\le j\le n/\ell}b_{a,\ell}(j)=F_a\bigl(\lfloor n/\ell\rfloor+1\bigr)\qquad(n\ge0).
\end{equation}
In particular $b_{k,\ell}$ is nondecreasing, $\Mx_k(m)=F_a(\ell^m)$, and there are constants $C_1,C_2>0$ with
\begin{equation}\label{eq:A2}
C_1n^{\log_\ell(a+1)}\le b_{k,\ell}(n)\le C_2n^{\log_\ell(a+1)}\qquad(n\ge1).
\end{equation}
Hence $\alo(k)=\aup(k)=\log_\ell(a+1)=\log_\ell\frac{k+1}{\ell}$. If $a\le\ell-1$, then $F_a(\ell^m)=(a+1)^m$ exactly.
\end{theorem}

\begin{proof}
Since $k+1=(a+1)\ell$,
\[
\Bkl(z)=\prod_{j\ge0}\frac{1-z^{(a+1)\ell^{j+1}}}{1-z^{\ell^j}}=\frac1{1-z}\prod_{j\ge0}\frac{1-z^{(a+1)\ell^{j+1}}}{1-z^{\ell^{j+1}}}=\frac{B_{a,\ell}(z^\ell)}{1-z}.
\]
Comparing coefficients gives~\eqref{eq:A1}. Monotonicity and $\Mx_k(m)=F_a(\ell^m)$ follow at once. If $a=0$ then $b_{k,\ell}\equiv1$, so assume $a\ge1$. By Lemma~\ref{lem:average} applied to $F_a$ (note $a\le k$, and the recursion~\eqref{eq:Frec} holds for any digit bound), $F_a(\ell^m)\le(a+1)^m$, and $F_a(\ell^m-C)\ge(a+1)^{m-m_0}$ with $C=\lceil a/(\ell-1)\rceil$. For $\ell^{m+1}\le n<\ell^{m+2}$ we have $\ell^m+1\le\lfloor n/\ell\rfloor+1\le\ell^{m+1}$, hence $(a+1)^{m-m_0}\le b_{k,\ell}(n)\le(a+1)^{m+1}$, and~\eqref{eq:A2} follows after adjusting constants for small $n$. Finally, if $a\le\ell-1$, every digit string with digits in $[0,a]$ is a base-$\ell$ expansion, so the strings of value below $\ell^m$ are exactly the $(a+1)^m$ strings of length $m$.
\end{proof}

\begin{remark}[Attribution]\label{rem:residue-attr}
See Dumont, Sidorov and Thomas~\cite[Props.~6.7--6.8]{dst1999}, Reznick~\cite[Thm.~4.7]{reznick1990} in base two, Protasov~\cite{protasov2000} and Coons~\cite[Thms.~3--4]{coons2026}. The indexing in~\eqref{eq:A1} agrees with Gadagkar's correction~\cite[Rem.~6]{gadagkar2026}. In particular, if $k+1=u\ell$, the residual digit bound is $u-1$ and the exponent is $\log_\ell u$.
\end{remark}

\begin{theorem}[Sandwich bounds]\label{thm:sandwich}
Let $k=a\ell+r\ge\ell$ with $a\ge1$. Then
\begin{equation}\label{eq:sandwich}
\log_\ell a\le\alo(k)\le\log_\ell\frac{k+1}\ell\le\aup(k)\le\log_\ell(a+1).
\end{equation}
\end{theorem}

\begin{proof}
Since $a\ell-1\le k\le a\ell+\ell-1$, Lemma~\ref{lem:elementary}(a) gives $b_{a\ell-1,\ell}\le\bkl\le b_{a\ell+\ell-1,\ell}$. Theorem~\ref{thm:residue}, applied with $a-1$ and with $a$, gives the outer inequalities (for $a=1$ the left function is $b_{\ell-1,\ell}\equiv1$). For the middle inequalities use Lemma~\ref{lem:average}: $F_k(\ell^{m+1})\le(k+1)^{m+1}$ and $F_k(\ell^{m+1})\ge c(k+1)^{m+1}$ with $c=(k+1)^{-m_0}$. The window $[\ell^m,\ell^{m+1})$ contains $(\ell-1)\ell^m$ integers, so $\Mn_k(m)\le F_k(\ell^{m+1})/((\ell-1)\ell^m)\le\frac{(k+1)\ell}{\ell-1}\bigl(\frac{k+1}{\ell}\bigr)^m$, and Lemma~\ref{lem:windows} gives $\alo(k)\le\log_\ell\frac{k+1}\ell$. Likewise $\Mx_k(m)\ge F_k(\ell^{m+1})/\ell^{m+1}\ge c\bigl(\frac{k+1}{\ell}\bigr)^{m+1}$, which gives $\aup(k)\ge\log_\ell\frac{k+1}\ell$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:sandwich} is the logarithmic form of Protasov's inequalities~\eqref{eq:protasov-sandwich}, combined with his Corollary~2. Coons~\cite[Thm.~2]{coons2026} proves the cruder bounds $n^{m-1}\ll\bkl(n)\ll n^m$ for $\ell^m-1<k<\ell^{m+1}-1$.
\end{remark}

\begin{corollary}\label{cor:B}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For fixed $\ell$ and $k\to\infty$, $\aup(k)$ and $\alo(k)$ both equal $\log_\ell k-1+O(1/k)$. More precisely, both lie in an interval of length $\log_\ell\frac{a+1}{a}\le\frac{1}{a\ln\ell}$.
\item If $k\ge\ell^2-1$ then $\alo(k)\ge1$, since $\bkl\ge b_{\ell^2-1,\ell}=\lfloor n/\ell\rfloor+1$. This is the lower-growth half of CW3 as answered by Coons~\cite[Thm.~1]{coons2026}.
\item For $k\ge\ell-1$, if $\ell\mid k+1$, then $\bkl$ has a growth exponent. If $\ell\nmid k+1$, then $\bkl$ has a growth exponent if and only if $\alo(k)=\aup(k)=\log_\ell\frac{k+1}{\ell}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) and (b) are immediate from~\eqref{eq:sandwich} and Lemma~\ref{lem:elementary}. (c) The first assertion is Theorem~\ref{thm:residue}, and the second follows from the middle inequalities in~\eqref{eq:sandwich}.
\end{proof}

\section{The digit-pair encoding and the borrow automaton}\label{sec:encoding}

Throughout this section $\ell\ge2$ and $\ell\le k\le\ell^2-1$. We write $k=a\ell+r$ with $1\le a\le\ell-1$ and $0\le r\le\ell-1$, and $b=\bkl$.

\subsection{Digit pairs}
\begin{lemma}\label{lem:pairs}
The map $(u,v)\mapsto u+\ell v$ is a bijection from
\[
\mathcal P_k=\{(u,v)\in\Z^2:0\le u\le\ell-1,\ 0\le v\le a,\ v=a\Rightarrow u\le r\}
\]
onto $\{0,1,\dots,k\}$.
\end{lemma}

\begin{proof}
Every $d\in[0,k]$ has a unique Euclidean division $d=u+\ell v$ with $0\le u\le\ell-1$. Since $d\le a\ell+r<(a+1)\ell$, we have $0\le v\le a$, and $v=a$ forces $u=d-a\ell\le r$. Conversely, every pair in $\mathcal P_k$ gives $u+\ell v\le(a-1)\ell+\ell-1<a\ell$ if $v<a$, and $u+\ell v\le a\ell+r=k$ if $v=a$. Both sets have $k+1$ elements.
\end{proof}

A pair $(u,v)$ with $0\le u\le\ell-1$ and $0\le v\le a$ that is \emph{not} in $\mathcal P_k$, that is a pair with $v=a$ and $u>r$, is called a \emph{clash}. There are $\ell-1-r$ clashing pairs.

\begin{proposition}[Digit-pair encoding]\label{prop:encoding}
For every $n\ge0$, $b(n)$ is the number of integers $V\ge0$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item every base-$\ell$ digit $v_p$ of $V$ lies in $[0,a]$;
\item $\ell V\le n$;
\item writing $U=n-\ell V=\sum_pu_p\ell^p$ in base $\ell$, no position $p$ carries a clash $(u_p,v_p)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $(a_p)$ be a representation of $n$ with digits in $[0,k]$, and let $(u_p,v_p)\in\mathcal P_k$ correspond to $a_p$ under Lemma~\ref{lem:pairs}. Since $u_p,v_p\le\ell-1$, the numbers $U=\sum u_p\ell^p$ and $V=\sum v_p\ell^p$ have base-$\ell$ digits $u_p$ and $v_p$, and $n=\sum(u_p+\ell v_p)\ell^p=U+\ell V$. Thus $V$ satisfies (i), (ii) and (iii). The representation can be recovered from $V$, because $U=n-\ell V$ determines the digits $u_p$. Conversely, if $V$ satisfies (i)--(iii), then $a_p=u_p+\ell v_p$ defines a representation of $n$ with all $(u_p,v_p)\in\mathcal P_k$, that is with $a_p\in[0,k]$.
\end{proof}

\begin{example}\label{ex:encoding}
Let $\ell=3$ and $k=7$, so that $a=2$, $r=1$, and the clashes are the pairs $(u,v)=(2,2)$. For $n=21=(210)_3$ the admissible $V$ are those with base-$3$ digits in $\{0,1,2\}$ and $3V\le21$, namely $V=0,1,\dots,7$:
\begin{center}
\begin{tabular}{c|cccccccc}
$V$ & $000$ & $001$ & $002$ & $010$ & $011$ & $012$ & $020$ & $021$\\ \hline
$U=21-3V$ & $210$ & $200$ & $120$ & $110$ & $100$ & $020$ & $010$ & $000$
\end{tabular}
\end{center}
(all in base $3$). No column contains a clash, so $b_{7,3}(21)=8$. For $n=23=(212)_3$ the same eight values of $V$ occur, but $V=002$ gives $U=(122)_3$ and $V=012$ gives $U=(022)_3$. Both have a clash in position $0$, where $(u_0,v_0)=(2,2)$ corresponds to the forbidden digit $a_0=8$. Hence $b_{7,3}(23)=6$. By Theorem~\ref{thm:max-intro}, $21=(210)_3$ is the maximizer $n_*$ for $m=2$, and indeed $\max_{n<27}b_{7,3}(n)=y_2=8$.
\end{example}

\subsection{The borrow automaton}
Fix $n$ with base-$\ell$ digits $n_0,n_1,\dots$ (with $n_p=0$ for large $p$). For a finite or infinite string $v_0,v_1,\dots$ with entries in $[0,a]$ put $v_{-1}=0$, $\beta_0=0$ and, recursively,
\begin{equation}\label{eq:borrow}
x_p=n_p-v_{p-1}-\beta_p,\qquad u_p=x_p\bmod\ell\in[0,\ell-1],\qquad\beta_{p+1}=\ind{x_p<0}.
\end{equation}
Since $v_{p-1}\le\ell-1$ and $\beta_p\le1$, we have $-\ell\le x_p\le\ell-1$, so $u_p=x_p+\ell\beta_{p+1}$.

\begin{lemma}[Subtraction with borrows]\label{lem:subtraction}
For every $p\ge0$,
\[
\sum_{q<p}u_q\ell^q=\sum_{q<p}(n_q-v_{q-1})\ell^q+\beta_p\ell^p .
\]
If $V=\sum_qv_q\ell^q$ is finite, then $\ell V\le n$ if and only if $\beta_p=0$ for all large $p$. In that case the $u_q$ are the base-$\ell$ digits of $U=n-\ell V$.
\end{lemma}

\begin{proof}
Summing $u_q\ell^q=(n_q-v_{q-1})\ell^q-\beta_q\ell^q+\beta_{q+1}\ell^{q+1}$ over $q<p$ telescopes to the identity, because $\beta_0=0$. If $p$ exceeds the lengths of $n$ and of $\ell V$, the identity reads $U_p:=\sum_{q<p}u_q\ell^q=n-\ell V+\beta_p\ell^p$, with $0\le U_p<\ell^p$. If $n\ge\ell V$, then $n-\ell V<\ell^p$ forces $\beta_p=0$ and $U_p=n-\ell V$. If $n<\ell V$, then $\beta_p=1$.
\end{proof}

The key structural feature of~\eqref{eq:borrow} is causality: $u_p$ and $\beta_{p+1}$ depend only on $v_0,\dots,v_{p-1}$ (and on $n$). Thus, for a string $\sigma=(v_0,\dots,v_{p-1})$, the quantities $u_p(\sigma)$ and $\beta_{p+1}(\sigma)$ are well defined, as are $u_q(\sigma)$ for $q\le p$. Moreover $(u_p,\beta_{p+1})$ depends only on $n_p$ and on the \emph{state} $(v_{p-1},\beta_p)$.

\begin{definition}\label{def:good}
A string $\sigma=(v_0,\dots,v_{p-1})\in[0,a]^p$ is \emph{good} (for $n$) if no position $q<p$ has $v_q=a$ and $u_q(\sigma)>r$. A good string $\sigma$ is \emph{special} if $u_p(\sigma)>r$, that is, if $(\sigma,a)$ is not good. Let $\Good_p(n)$ be the set of good strings of length $p$, $T_p=T_p(n)=\#\Good_p(n)$, and let $s_p=s_p(n)$ be the number of special strings of length $p$.
\end{definition}

So $T_0=1$ (the empty string is good) and $s_0=\ind{u_0>r}=\ind{n_0>r}$.

\begin{lemma}[Counting good strings]\label{lem:countb}
Suppose $n<\ell^{M+1}$ with $M\ge0$. Then
\[
b(n)=\#\{\sigma\in\Good_M(n):\beta_{M+1}(\sigma)=0\}\le T_M(n).
\]
If moreover $n\ge\ell^M$ and $M\ge1$, then $b(n)\ge T_{M-1}(n)$.
\end{lemma}

\begin{proof}
If $V$ is counted by $b(n)$, then $\ell V\le n<\ell^{M+1}$, so $V<\ell^M$ and $v_q=0$ for $q\ge M$. Positions $q\ge M$ cannot carry a clash, since $a\ge1$. By Lemma~\ref{lem:subtraction}, $\ell V\le n$ holds if and only if the borrow vanishes eventually. Since $v_q=0$ for $q\ge M$ and $n_q=0$ for $q>M$, this happens if and only if $\beta_{M+1}=0$. Indeed, if $\beta_{M+1}=0$ then $x_q=n_q\ge0$ for $q>M$, and if $\beta_{M+1}=1$ then $x_q=-1$ and $\beta_{q+1}=1$ for all $q>M$. By Proposition~\ref{prop:encoding}, $b(n)$ equals the stated count.

For the lower bound, let $\sigma=(v_0,\dots,v_{M-2})$ be good and extend it by $v_{M-1}=0$ and $v_q=0$ for $q\ge M$. Then $V<\ell^{M-1}$, so $\ell V<\ell^M\le n$. No clash occurs at positions $q\ge M-1$, since $v_q=0\ne a$, and no clash occurs before position $M-1$ because $\sigma$ is good. By Proposition~\ref{prop:encoding}, $V$ is counted by $b(n)$. Distinct $\sigma$ give distinct $V$.
\end{proof}

\subsection{The two fundamental relations}
\begin{lemma}\label{lem:R}
For every $n$ and $p\ge0$:
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item $T_{p+1}=(a+1)T_p-s_p$;
\item[\textup{(R2$^-$)}] $s_{p+1}\ge(a-r)T_p-s_p$;
\item[\textup{(R2$^+$)}] $s_{p+1}\le(\ell-1-r)T_p$;
\item[\textup{(R3)}] $0\le s_p\le T_p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(R1) A good string $\sigma$ of length $p$ extends to a good string $(\sigma,w)$ for every $w\in[0,a]$, except $w=a$ when $\sigma$ is special. Every good string of length $p+1$ arises in this way from its prefix, which is good.

For (R2$^\pm$), fix $\sigma\in\Good_p(n)$ and write $\beta=\beta_{p+1}(\sigma)$. By~\eqref{eq:borrow}, $u_{p+1}(\sigma,w)=(n_{p+1}-w-\beta)\bmod\ell$. As $w$ runs through $[0,a]$, these are $a+1\le\ell$ distinct residues. At most $r+1$ of them lie in $[0,r]$, so at least $a-r$ values of $w$ give $u_{p+1}>r$. Likewise at most $\ell-1-r$ residues lie in $[r+1,\ell-1]$, so at most $\ell-1-r$ values of $w$ give $u_{p+1}>r$. Every good extension $(\sigma,w)$ with $u_{p+1}(\sigma,w)>r$ is special. The extension $(\sigma,w)$ fails to be good only if $\sigma$ is special and $w=a$, which removes at most one candidate per special $\sigma$. Summing over $\sigma$ gives $s_{p+1}\ge(a-r)T_p-s_p$ and $s_{p+1}\le(\ell-1-r)T_p$.

(R3) is trivial.
\end{proof}

When $r\ge a$, inequality (R2$^-$) is empty. When $r<a$ it is the engine of the upper bound in Section~\ref{sec:max}. Inequality (R2$^+$) is the engine of the lower bound in Section~\ref{sec:min}.

\begin{remark}[Why a scalar reduction is possible]\label{rem:scalar}
The joint spectral radius of the $(k+2)$-dimensional matrices $A_e$ has been reduced to two scalar counters. This works because the effect of the next digit $w$ on the clash condition depends on the current state only through a \emph{cyclic shift} of the residues $n_{p+1}-w-\beta$. Any window of $a+1$ consecutive residues meets the ``safe'' set $[0,r]$ in at least $a+1-(\ell-1-r)$ and at most $r+1$ elements. So the inequalities (R2$^\pm$) are uniform in the state. Equality in (R2$^-$) requires that the cyclic window be positioned optimally at every step. Section~\ref{sec:max} shows that this can be achieved simultaneously for all good strings by a suitable choice of the digits of $n$.
\end{remark}

\begin{remark}[A transducer picture]\label{rem:transducer}
For fixed $n$ the recursion~\eqref{eq:borrow} defines a letter-to-letter transducer. Its states are the pairs $(v_{p-1},\beta_p)\in[0,a]\times\{0,1\}$. On input letter $v_p$ it moves to $(v_p,\beta_{p+1})$, and it outputs $u_p$. Clash avoidance means that the output letter $u_p$ and the input letter $v_p$ never form a forbidden pair. Thus $b(n)$ is the number of accepting paths of length $M$ in a non-deterministic automaton with $2(a+1)$ states whose transitions are controlled by the digits of $n$. This is the automata-theoretic content of the regularity of $\bkl$; compare~\cite{frougnysakarovitch2010,alloucheshallitbook}. The scalar counters $T_p$ and $s_p$ aggregate over states, and the inequalities (R2$^\pm$) hold uniformly in the state. This is what makes the reduction work for $k<\ell^2$.
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,node distance=2.6cm,every state/.style={minimum size=13mm,inner sep=1pt}]
\node[state] (A) {$(v,0)$};
\node[state,right=of A] (B) {$(v',0)$};
\node[state,below=1.7cm of A] (C) {$(v,1)$};
\node[state,right=of C] (D) {$(v',1)$};
\draw[->] (A) -- node[above]{\small $n_p\ge v$: $u_p=n_p-v$} (B);
\draw[->] (A) -- node[pos=0.25,left=2pt]{\small $n_p<v$} (D);
\draw[->] (C) -- node[pos=0.25,right=2pt]{\small $n_p\ge v+1$} (B);
\draw[->] (C) -- node[below]{\small $n_p<v+1$: $u_p=\ell+n_p-v-1$} (D);
\end{tikzpicture}
\caption{One step of the borrow automaton~\eqref{eq:borrow}. From state $(v_{p-1},\beta_p)=(v,\beta)$ the input letter $v_p=v'$ leads to state $(v',\beta_{p+1})$. The output digit is $u_p=n_p-v-\beta+\ell\beta_{p+1}$. The step is forbidden (a clash) if $v'=a$ and $u_p>r$.}
\label{fig:automaton}
\end{figure}

\subsection{Relation with the matrices \texorpdfstring{$A_e$}{A_e}}
The digit-pair counts give an independent description of the transfer matrices. Lemma~\ref{lem:countb} shows that $b(n)$ is a sum over paths of the automaton of Remark~\ref{rem:transducer}, read from the least significant digit upwards. The product $A_{d_0}\cdots A_{d_t}e_1$ acts on the column from right to left, starting with the most significant digit. The borrow description uses $2(a+1)$ states. For $k\ge\ell^2$ the high parts need no longer be ordinary digits, but one may keep track of a single larger carry (Section~\ref{sec:carry}).

\section{Maximal growth below \texorpdfstring{$\ell^2$}{l²}}\label{sec:max}

In this section we prove Theorem~\ref{thm:max-intro}. We keep the notation of Section~\ref{sec:encoding}: $\ell\le k\le\ell^2-1$, $k=a\ell+r$ with $1\le a\le\ell-1$, and $b=\bkl$. Put
\[
c=\min(r+1,a+1),\qquad y_0=1,\quad y_1=a+1,\quad y_{m+2}=a\,y_{m+1}+c\,y_m,
\]
and let $\rho=\rho_k=\frac{a+\sqrt{a^2+4c}}{2}$ and $\sigma=\frac{a-\sqrt{a^2+4c}}{2}$ be the roots of $x^2=ax+c$.

\begin{lemma}\label{lem:ym}
For all $m\ge0$,
\[
y_m=\frac{(\rho+1)\rho^m-(\sigma+1)\sigma^m}{\rho-\sigma}.
\]
In particular $y_m=(a+1)^m$ if $r\ge a$, and $y_m=\frac{\rho+1}{\sqrt{a^2+4c}}\rho^m(1+o(1))$ in all cases. The sequence $(y_m)$ is strictly increasing, and $a+1\ge\rho\ge\frac{1+\sqrt5}2$.
\end{lemma}

\begin{proof}
The right side satisfies the recurrence. At $m=0$ it equals $1$. At $m=1$ it equals $(\rho^2+\rho-\sigma^2-\sigma)/(\rho-\sigma)=\rho+\sigma+1=a+1$. If $r\ge a$ then $c=a+1$, $\rho=a+1$ and $\sigma=-1$, so the second term vanishes. Since $a>0$ we have $|\sigma|<\rho$, which gives the asymptotic formula. Finally, $\rho\le a+1$ because $(a+1)^2-a(a+1)-c=a+1-c\ge0$, and $\rho\ge\frac{1+\sqrt5}{2}$ because $a\ge1$ and $c\ge1$.
\end{proof}

\begin{theorem}[Dumont, Sidorov and Thomas~{\cite[\S6.5]{dst1999}}]\label{thm:max}
For every $m\ge0$, $\Mx_k(m)=y_m$. For $m\ge1$ the maximum is attained at the integer $n_*=n_*(m)$ described in Theorem~\ref{thm:max-intro}.
\end{theorem}

The proof has two parts: an upper bound valid for all $n<\ell^{m+1}$, and an exact evaluation at $n_*$.

\subsection{The upper bound}
\begin{proposition}\label{prop:maxupper}
For every $n\ge0$ and $p\ge0$, $T_p(n)\le y_p$. Consequently $b(n)\le y_m$ for all $n<\ell^{m+1}$.
\end{proposition}

\begin{proof}
If $r\ge a$, the trivial bound $T_p\le(a+1)^p=y_p$ holds, since good strings are strings over an alphabet of size $a+1$. Suppose $r<a$, so that $c=r+1$. Apply (R1) at $p+1$, then (R2$^-$), then (R1) at $p$ in the form $s_p=(a+1)T_p-T_{p+1}$:
\begin{align*}
T_{p+2}&=(a+1)T_{p+1}-s_{p+1}\\
&\le(a+1)T_{p+1}-(a-r)T_p+s_p\\
&=(a+1)T_{p+1}-(a-r)T_p+(a+1)T_p-T_{p+1}\\
&=a\,T_{p+1}+(r+1)T_p .
\end{align*}
Moreover $T_0=1=y_0$ and $T_1=(a+1)-s_0\le a+1=y_1$. Since the recurrence $y_{p+2}=ay_{p+1}+cy_p$ has nonnegative coefficients, induction gives $T_p\le y_p$ for all $p$. The last assertion follows from Lemma~\ref{lem:countb} with $M=m$.
\end{proof}

\subsection{Attainment when \texorpdfstring{$r\ge a$}{r>= a}}
\begin{proposition}\label{prop:attain1}
If $r\ge a$ and $m\ge1$, then $b\bigl((a\,a\cdots a\,0)_\ell\bigr)=(a+1)^m$, where the expansion has $m$ digits $a$ followed by one $0$.
\end{proposition}

\begin{proof}
Let $n=n_*$, so $n_0=0$ and $n_p=a$ for $1\le p\le m$. Take any string $v_0,\dots,v_{m-1}\in[0,a]$, and $v_p=0$ for $p\ge m$. Then $x_0=0$ and, inductively, $x_p=a-v_{p-1}\ge0$ for $1\le p\le m$, so no borrow ever occurs. Hence $u_0=0$ and $u_p=a-v_{p-1}\le a\le r$ for $p\ge1$, so no clash can occur. Moreover $\beta_{m+1}=0$. By Lemma~\ref{lem:countb} all $(a+1)^m$ strings are counted.
\end{proof}

\subsection{Attainment when \texorpdfstring{$r<a$}{r<a}}
Now let $r<a$, so $c=r+1$, and let $m\ge1$. Let $n=n_*$ have digits $n_0=0$ and, for $1\le j\le m$, $n_j=a$ if $m-j$ is even and $n_j=r$ if $m-j$ is odd. Thus the top digit is $n_m=a$, the digits alternate $a,r,a,r,\dots$ downwards from position $m$, and $n_0=0$. All computations below refer to this $n$.

\begin{definition}
A string $\sigma=(v_0,\dots,v_{p-1})$ of length $p\ge1$ is \emph{loaded} if $v_{p-1}=a$ and $\beta_p(\sigma)=1$.
\end{definition}

The following lemma is the heart of the argument. It shows that a borrow can never reach a position carrying the digit $a$ while the incoming digit of $V$ also equals $a$.

\begin{lemma}[No loaded good strings]\label{lem:loaded}
For $1\le p\le m+1$, no good string of length $p$ is loaded.
\end{lemma}

\begin{proof}
We argue by induction on $p$. For $p=1$, $\beta_1=\ind{x_0<0}=0$ because $x_0=n_0=0$. Let $p\ge2$ and suppose a good string $\sigma$ of length $p$ is loaded, that is, $v_{p-1}=a$ and $x_{p-1}=n_{p-1}-v_{p-2}-\beta_{p-1}<0$. Note that $1\le p-1\le m$, so $n_{p-1}\in\{a,r\}$.

\emph{Case $n_{p-1}=a$.} Since $v_{p-2}\le a$, the inequality $x_{p-1}<0$ forces $v_{p-2}=a$ and $\beta_{p-1}=1$, and then $x_{p-1}=-1$ and $u_{p-1}=\ell-1>r$. As $v_{p-1}=a$, position $p-1$ carries a clash, contradicting goodness.

\emph{Case $n_{p-1}=r$.} Goodness at position $p-1$, where $v_{p-1}=a$, requires $u_{p-1}\le r$. Since $x_{p-1}<0$, we have $u_{p-1}=\ell+x_{p-1}=\ell+r-v_{p-2}-\beta_{p-1}$, so $u_{p-1}\le r$ means $v_{p-2}+\beta_{p-1}\ge\ell$. As $v_{p-2}\le a\le\ell-1$ and $\beta_{p-1}\le1$, this forces $a=\ell-1$, $v_{p-2}=a$ and $\beta_{p-1}=1$. So the prefix $(v_0,\dots,v_{p-2})$, which is good, is loaded at length $p-1$. If $p-1=1$ this contradicts $\beta_1=0$. If $p-1\ge2$ it contradicts the induction hypothesis.
\end{proof}

\begin{corollary}\label{cor:loaded}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $1\le p\le m$ and $n_p=a$, then every good string $\sigma$ of length $p$ has $\beta_{p+1}(\sigma)=0$.
\item Every good string of length $m$ has $\beta_{m+1}=0$. Hence $b(n_*)=T_m(n_*)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) $x_p=a-v_{p-1}-\beta_p<0$ would force $v_{p-1}=a$ and $\beta_p=1$, that is, $\sigma$ loaded, which is impossible by Lemma~\ref{lem:loaded}. (ii) is (i) for $p=m$ together with Lemma~\ref{lem:countb}.
\end{proof}

The next lemma computes $s_{p+1}$ exactly by examining both parities. Note that $s_0(n_*)=\ind{n_0>r}=0$.

\begin{lemma}[Equality in (R2$^-$)]\label{lem:R2eq}
For $0\le p\le m-1$, $s_{p+1}(n_*)=(a-r)T_p(n_*)-s_p(n_*)$.
\end{lemma}

\begin{proof}
Fix a good string $\sigma$ of length $p$ and write $\beta=\beta_{p+1}(\sigma)$. As $w$ runs over $[0,a]$, $u_{p+1}(\sigma,w)=(n_{p+1}-w-\beta)\bmod\ell$. We count the $w$ with $u_{p+1}>r$, and we determine whether $w=a$ is among them. Recall that $(\sigma,w)$ is good unless $\sigma$ is special and $w=a$.

\emph{Case $n_{p+1}=a$.} Then $p=0$ or $n_p=r$.
\begin{itemize}
\item If $\beta=1$: for $0\le w\le a-1$ we get $u_{p+1}=a-1-w\in[0,a-1]$, which exceeds $r$ exactly for $w\in[0,a-r-2]$, giving $a-r-1$ values. For $w=a$ we get $x_{p+1}=-1$ and $u_{p+1}=\ell-1>r$. In total exactly $a-r$ values of $w$ give $u_{p+1}>r$, and $w=a$ is one of them.
\item If $\beta=0$: $u_{p+1}=a-w\in[0,a]$, which exceeds $r$ exactly for $w\in[0,a-r-1]$, giving $a-r$ values. Here $w=a$ gives $u_{p+1}=0$, which is not among them.
\end{itemize}
Now suppose $\sigma$ is special. Then $p\ge1$, since $s_0=0$, and $n_p=r$. Since $u_p>r$, the computation $u_p=x_p\le n_p=r$ if $x_p\ge0$ shows that $x_p<0$, so $\beta=1$. Hence a special $\sigma$ loses exactly the extension $w=a$, which is one of its $a-r$ candidates.

\emph{Case $n_{p+1}=r$.} Then either $p=0$ and $\beta=\beta_1=0$, or $p\ge1$ and $n_p=a$, giving $\beta=0$ by Corollary~\ref{cor:loaded}(i). For $w\le r$ we get $u_{p+1}=r-w\le r$. For $r+1\le w\le a$ we get $x_{p+1}=r-w<0$ and $u_{p+1}=\ell+r-w\in[\ell+r-a,\ell-1]$, and these values exceed $r$ because $a<\ell$. So exactly $a-r$ values of $w$ give $u_{p+1}>r$, and $w=a$ is one of them. A special $\sigma$ loses exactly the extension $w=a$, which is among its $a-r$ candidates.

In both cases every good $\sigma$ has exactly $a-r$ special extensions among its candidates $w\in[0,a]$. A special $\sigma$ loses exactly one of them, and a non-special $\sigma$ loses none. Summing over $\sigma$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:max}]
The upper bound is Proposition~\ref{prop:maxupper}. For $m=0$ the maximum over $[0,\ell)$ is $b(0)=1=y_0$. For $m\ge1$ and $r\ge a$, Proposition~\ref{prop:attain1} gives $b(n_*)=y_m$. For $m\ge1$ and $r<a$, Lemma~\ref{lem:R2eq} shows that the inequality in the proof of Proposition~\ref{prop:maxupper} is an equality for $0\le p\le m-2$, that is, $T_{p+2}(n_*)=aT_{p+1}(n_*)+(r+1)T_p(n_*)$. Also $T_0=1$ and $T_1=a+1-s_0=a+1$. Hence $T_p(n_*)=y_p$ for $0\le p\le m$. By Corollary~\ref{cor:loaded}(ii), $b(n_*)=T_m(n_*)=y_m$.
\end{proof}

\begin{remark}
The proof shows a little more: along $n_*$, at a digit $r$ above position zero every special string has an outgoing borrow, and at every position carrying the digit $a$ no good string has an outgoing borrow. The digit pattern $a,r,a,r,\dots$ is designed so that the window of residues $\{n_{p+1}-w-\beta:0\le w\le a\}$ meets $[r+1,\ell-1]$ in exactly $a-r$ elements, and so that the only element lost by a special string is one of them.
\end{remark}

\subsection{Consequences}
\begin{proof}[Proof of Theorem~\ref{thm:max-intro}]
The exact maximum and the maximizer are Theorem~\ref{thm:max}, and the asymptotic formula is Lemma~\ref{lem:ym}. Lemma~\ref{lem:windows} gives $\aup(k)=\limsup_m\log y_m/(m\log\ell)=\log_\ell\rho_k$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cw2-intro}]
For $k=\ell^2-2$ we have $a=\ell-1$, $r=\ell-2<a$ and $c=r+1=\ell-1$, so
\[
\rho_{\ell^2-2}=\frac{(\ell-1)+\sqrt{(\ell-1)^2+4(\ell-1)}}{2}=\frac{(\ell-1)+\sqrt{(\ell-1)(\ell+3)}}{2}.
\]
This is less than $\ell$ because $(\ell-1)(\ell+3)=(\ell+1)^2-4<(\ell+1)^2$. For $n\ge1$ let $m=\lfloor\log_\ell n\rfloor$. By Theorem~\ref{thm:max} and Lemma~\ref{lem:ym}, $b_{\ell^2-2,\ell}(n)\le y_m\le C\rho^m\le Cn^{\theta_\ell}$. The exponent is sharp, since $b(n_*(m))=y_m\ge c\rho^m\ge c'n_*(m)^{\theta_\ell}$. By Lemma~\ref{lem:elementary}(a), $\bkl(n)\le b_{\ell^2-2,\ell}(n)=O(n^{\theta_\ell})$ for every $k\le\ell^2-2$. On the other hand $b_{\ell^2-1,\ell}(n)=\lfloor n/\ell\rfloor+1$ by Lemma~\ref{lem:elementary}(d). Finally, for $k\ge\ell^2$ choose $\ell^m\le N<\ell^{m+1}$. By Lemma~\ref{lem:average}, $\max_{n\le N}\bkl(n)\ge F_k(\ell^m)/\ell^m\gg ((k+1)/\ell)^m\gg N^{\log_\ell((k+1)/\ell)}$. The exponent is strictly greater than $1$.
\end{proof}

\begin{remark}
This is the specialization of~\cite[Prop.~6.9]{dst1999} to $q=d^2-1$ and the answer given in~\cite[Thm.~1]{gadagkar2026}. The strict comparison with the average exponent follows from Theorem~\ref{thm:gap} below. For the minimum-growth question CW3 see Coons~\cite{coons2026}.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:strict-intro}\textup{(i)}]
Write $\aup(k)=\log_\ell\rho_k$ for $\ell\le k\le\ell^2-1$, and $\aup(\ell-1)=0$ since $b_{\ell-1,\ell}\equiv1$. Within the block $a$ (that is, $a\ell\le k\le a\ell+\ell-1$) the number $\rho_k$ is the positive root of $x^2=ax+\min(r+1,a+1)$. It increases strictly in $r$ for $0\le r\le a$ and equals $a+1$ for $a\le r\le\ell-1$. Passing from $k=a\ell+\ell-1$ (where $\rho=a+1$) to $k=(a+1)\ell$ (where $\rho$ is the positive root of $x^2=(a+1)x+1$) increases $\rho$ strictly. Passing from $k=\ell-1$ to $k=\ell$ changes $\aup$ from $0$ to $\log_\ell\frac{1+\sqrt5}2$. Hence $\aup(k)=\aup(k+1)$ exactly when $k$ and $k+1$ lie in the same plateau $\{a\ell+r:a\le r\le\ell-1\}$ of some block $a\le\ell-2$; for $a=\ell-1$ the plateau is the single point $k=\ell^2-1$. These are the pairs $(a\ell+r,a\ell+r+1)$ with $1\le a\le r\le\ell-2$. Their number is $\sum_{a=1}^{\ell-2}(\ell-1-a)=(\ell-1)(\ell-2)/2$.
\end{proof}

\begin{remark}[The plateau seen directly]\label{rem:plateau}
The plateau $\aup(a\ell+a)=\dots=\aup(a\ell+\ell-1)=\log_\ell(a+1)$ can be seen without the automaton. The upper bound comes from $\bkl\le b_{a\ell+\ell-1,\ell}$ and Theorem~\ref{thm:residue}. The lower bound comes from the computation in Proposition~\ref{prop:attain1}: at $n=(a\cdots a0)_\ell$ every string $V$ with digits in $[0,a]$ produces digits $u_p=a-v_{p-1}\le a\le r$, so no clash can occur as soon as $r\ge a$. For $a=1$ and $k=\ell+1$ this is the observation that $b_{\ell+1,\ell}((1\cdots10)_\ell)=2^m$.
\end{remark}

\subsection{Examples}\label{subsec:max-examples}
\begin{example}[Stern and Fibonacci]
For $k=\ell$ we have $a=1$, $r=0$, $c=1$ and $y_m=F_{m+2}$, the Fibonacci numbers~\cite{oeisA000045}. The maximizer is $n_*=(1010\cdots10)_\ell$, with digits $1$ in positions $m,m-2,\dots$ and $0$ elsewhere. For $\ell=2$, with $b_{2,2}(n)=s(n+1)$, this is Lucas's classical result that the maximum of Stern's sequence on $[2^{m},2^{m+1}]$ is $F_{m+2}$~\cite{lucas1878,lehmer1929,lansing2014,paulin2017}. For general $\ell$ the maximal order was determined by Defant~\cite{defant2016} and Coons--Spiegelhofer~\cite{coonsspiegelhofer2017}, and the exponent $\log_\ell\frac{1+\sqrt5}2$ by Protasov~\cite{protasov2000}.
\end{example}

\begin{example}[Pell numbers]
For $\ell=3$ and $k=6$ we have $a=2$, $r=0$, $c=1$, $y_m=1,3,7,17,41,99,\dots$ and $\rho=1+\sqrt2$. These are the numerators of the continued fraction convergents of $\sqrt2$~\cite{oeisA001333}. The maximizer is $(2020\cdots20)_3$.
\end{example}

\begin{example}[$\ell=3$, $k=7$]
Here $a=2$, $r=1$, $c=2$, $y_m=1,3,8,22,60,164,448,\dots$~\cite{oeisA028859} and $\rho=1+\sqrt3$. This is the case $k=\ell^2-2$ of Corollary~\ref{cor:cw2-intro}, so $\aup_3(7)=\theta_3=\log_3(1+\sqrt3)\approx0.9148$. For instance $b_{7,3}((21210)_3)=b_{7,3}(210)=60$.
\end{example}

\begin{example}[The automaton along $n_*$]\label{ex:trace}
For $\ell=3$, $k=7$ ($a=2$, $r=1$, $c=2$) and $m=4$, the maximizer is $n_*=(21210)_3=210$, with digits $n_0,\dots,n_4=0,1,2,1,2$. Running the borrow automaton over all strings $v_0v_1\cdots$ gives the following counts of good strings $T_p$, special strings $s_p$, and good strings without outgoing borrow ($\beta_{p+1}=0$):
\begin{center}
\begin{tabular}{c|cccccc}
$p$ & 0 & 1 & 2 & 3 & 4 & 5\\ \hline
$n_p$ & 0 & 1 & 2 & 1 & 2 & 0\\
$T_p$ & 1 & 3 & 8 & 22 & 60 & 164\\
$s_p$ & 0 & 1 & 2 & 6 & 16 & 60\\
$\#\{\beta_{p+1}=0\}$ & 1 & 2 & 8 & 16 & 60 & 60
\end{tabular}
\end{center}
Thus $T_p=y_p$ for $p\le4$, (R1) holds with $T_{p+1}=3T_p-s_p$, and (R2$^-$), which reads $s_{p+1}\ge T_p-s_p$, holds with equality for $0\le p\le3$, as predicted by Lemma~\ref{lem:R2eq}. By Lemma~\ref{lem:countb}, $b_{7,3}(210)$ equals the number of good strings of length $4$ without outgoing borrow, namely $60=y_4$. For comparison, for $n=(22222)_3=242$ the counts are $T_p=1,2,5,13,34$ and $b_{7,3}(242)=34$. For $n=(11110)_3=120$ they are $T_p=1,3,8,21,55$, but only $34$ of the $55$ good strings of length $4$ end without a borrow, so $b_{7,3}(120)=34$. For $n=(10000)_3=81$ one again has $T_4=55$, but $b_{7,3}(81)=22$. The maximizer is the integer for which both relations are tight at every step and no borrow survives at the top.
\end{example}

\begin{example}[Large $\ell$]
For $k=\ell^2-2$ one has $\rho_k=\ell-\frac1{\ell+1}+O(\ell^{-3})$. Thus $1-\theta_\ell=\frac{1}{\ell(\ell+1)\ln\ell}(1+o(1))$: the maximal growth of $b_{\ell^2-2,\ell}$ is sublinear, but only barely.
\end{example}

Table~\ref{tab:below} lists $\rho_k$, $L_k$ (from Section~\ref{sec:min}) and the corresponding exponents for $2\le\ell\le6$ and $\ell-1\le k\le\ell^2-1$.

{\small
\setlength{\tabcolsep}{5pt}
\begin{longtable}{rrcccccc}
\caption{Exact growth exponents below $\ell^2$: $\aup(k)=\log_\ell\rho_k$ (Dumont et al.~\cite{dst1999}, Theorem~\ref{thm:max-intro}), $\alo(k)=\log_\ell L_k$ (Theorem~\ref{thm:min-intro}), and the average exponent $\log_\ell((k+1)/\ell)$.}\label{tab:below}\\
\toprule
$\ell$ & $k$ & $(a,r)$ & $\rho_k$ & $\aup(k)$ & $L_k$ & $\alo(k)$ & $\log_\ell\frac{k+1}\ell$\\
\midrule
\endfirsthead
\toprule
$\ell$ & $k$ & $(a,r)$ & $\rho_k$ & $\aup(k)$ & $L_k$ & $\alo(k)$ & $\log_\ell\frac{k+1}\ell$\\
\midrule
\endhead
\bottomrule
\endfoot
2 & 1 & (0,1) & $1$ & 0.000000 & $1$ & 0.000000 & 0.000000 \\
2 & 2 & (1,0) & $\tfrac{1+\sqrt{5}}{2}$ & 0.694242 & $1$ & 0.000000 & 0.584963 \\
2 & 3 & (1,1) & $2$ & 1.000000 & $2$ & 1.000000 & 1.000000 \\
\midrule
3 & 2 & (0,2) & $1$ & 0.000000 & $1$ & 0.000000 & 0.000000 \\
3 & 3 & (1,0) & $\tfrac{1+\sqrt{5}}{2}$ & 0.438018 & $1$ & 0.000000 & 0.261860 \\
3 & 4 & (1,1) & $2$ & 0.630930 & $1$ & 0.000000 & 0.464974 \\
3 & 5 & (1,2) & $2$ & 0.630930 & $2$ & 0.630930 & 0.630930 \\
3 & 6 & (2,0) & $1+\sqrt{2}$ & 0.802261 & $2$ & 0.630930 & 0.771244 \\
3 & 7 & (2,1) & $1+\sqrt{3}$ & 0.914838 & $\tfrac{3+\sqrt{5}}{2}$ & 0.876036 & 0.892789 \\
3 & 8 & (2,2) & $3$ & 1.000000 & $3$ & 1.000000 & 1.000000 \\
\midrule
4 & 3 & (0,3) & $1$ & 0.000000 & $1$ & 0.000000 & 0.000000 \\
4 & 4 & (1,0) & $\tfrac{1+\sqrt{5}}{2}$ & 0.347121 & $1$ & 0.000000 & 0.160964 \\
4 & 5 & (1,1) & $2$ & 0.500000 & $1$ & 0.000000 & 0.292481 \\
4 & 6 & (1,2) & $2$ & 0.500000 & $1$ & 0.000000 & 0.403677 \\
4 & 7 & (1,3) & $2$ & 0.500000 & $2$ & 0.500000 & 0.500000 \\
4 & 8 & (2,0) & $1+\sqrt{2}$ & 0.635777 & $2$ & 0.500000 & 0.584963 \\
4 & 9 & (2,1) & $1+\sqrt{3}$ & 0.724992 & $2$ & 0.500000 & 0.660964 \\
4 & 10 & (2,2) & $3$ & 0.792481 & $\tfrac{3+\sqrt{5}}{2}$ & 0.694242 & 0.729716 \\
4 & 11 & (2,3) & $3$ & 0.792481 & $3$ & 0.792481 & 0.792481 \\
4 & 12 & (3,0) & $\tfrac{3+\sqrt{13}}{2}$ & 0.861839 & $3$ & 0.792481 & 0.850220 \\
4 & 13 & (3,1) & $\tfrac{3+\sqrt{17}}{2}$ & 0.916253 & $2+\sqrt{2}$ & 0.885777 & 0.903677 \\
4 & 14 & (3,2) & $\tfrac{3+\sqrt{21}}{2}$ & 0.961344 & $2+\sqrt{3}$ & 0.949984 & 0.953445 \\
4 & 15 & (3,3) & $4$ & 1.000000 & $4$ & 1.000000 & 1.000000 \\
\midrule
5 & 4 & (0,4) & $1$ & 0.000000 & $1$ & 0.000000 & 0.000000 \\
5 & 5 & (1,0) & $\tfrac{1+\sqrt{5}}{2}$ & 0.298994 & $1$ & 0.000000 & 0.113283 \\
5 & 6 & (1,1) & $2$ & 0.430677 & $1$ & 0.000000 & 0.209062 \\
5 & 7 & (1,2) & $2$ & 0.430677 & $1$ & 0.000000 & 0.292030 \\
5 & 8 & (1,3) & $2$ & 0.430677 & $1$ & 0.000000 & 0.365212 \\
5 & 9 & (1,4) & $2$ & 0.430677 & $2$ & 0.430677 & 0.430677 \\
5 & 10 & (2,0) & $1+\sqrt{2}$ & 0.547628 & $2$ & 0.430677 & 0.489896 \\
5 & 11 & (2,1) & $1+\sqrt{3}$ & 0.624474 & $2$ & 0.430677 & 0.543959 \\
5 & 12 & (2,2) & $3$ & 0.682606 & $2$ & 0.430677 & 0.593693 \\
5 & 13 & (2,3) & $3$ & 0.682606 & $\tfrac{3+\sqrt{5}}{2}$ & 0.597987 & 0.639739 \\
5 & 14 & (2,4) & $3$ & 0.682606 & $3$ & 0.682606 & 0.682606 \\
5 & 15 & (3,0) & $\tfrac{3+\sqrt{13}}{2}$ & 0.742348 & $3$ & 0.682606 & 0.722706 \\
5 & 16 & (3,1) & $\tfrac{3+\sqrt{17}}{2}$ & 0.789218 & $3$ & 0.682606 & 0.760374 \\
5 & 17 & (3,2) & $\tfrac{3+\sqrt{21}}{2}$ & 0.828057 & $2+\sqrt{2}$ & 0.762966 & 0.795889 \\
5 & 18 & (3,3) & $4$ & 0.861353 & $2+\sqrt{3}$ & 0.818272 & 0.829483 \\
5 & 19 & (3,4) & $4$ & 0.861353 & $4$ & 0.861353 & 0.861353 \\
5 & 20 & (4,0) & $2+\sqrt{5}$ & 0.896981 & $4$ & 0.861353 & 0.891668 \\
5 & 21 & (4,1) & $2+\sqrt{6}$ & 0.927522 & $\tfrac{5+\sqrt{13}}{2}$ & 0.906689 & 0.920573 \\
5 & 22 & (4,2) & $2+\sqrt{7}$ & 0.954341 & $\tfrac{5+\sqrt{17}}{2}$ & 0.942977 & 0.948192 \\
5 & 23 & (4,3) & $2+2\sqrt{2}$ & 0.978305 & $\tfrac{5+\sqrt{21}}{2}$ & 0.973507 & 0.974636 \\
5 & 24 & (4,4) & $5$ & 1.000000 & $5$ & 1.000000 & 1.000000 \\
\midrule
6 & 5 & (0,5) & $1$ & 0.000000 & $1$ & 0.000000 & 0.000000 \\
6 & 6 & (1,0) & $\tfrac{1+\sqrt{5}}{2}$ & 0.268569 & $1$ & 0.000000 & 0.086033 \\
6 & 7 & (1,1) & $2$ & 0.386853 & $1$ & 0.000000 & 0.160558 \\
6 & 8 & (1,2) & $2$ & 0.386853 & $1$ & 0.000000 & 0.226294 \\
6 & 9 & (1,3) & $2$ & 0.386853 & $1$ & 0.000000 & 0.285097 \\
6 & 10 & (1,4) & $2$ & 0.386853 & $1$ & 0.000000 & 0.338291 \\
6 & 11 & (1,5) & $2$ & 0.386853 & $2$ & 0.386853 & 0.386853 \\
6 & 12 & (2,0) & $1+\sqrt{2}$ & 0.491904 & $2$ & 0.386853 & 0.431525 \\
6 & 13 & (2,1) & $1+\sqrt{3}$ & 0.560931 & $2$ & 0.386853 & 0.472886 \\
6 & 14 & (2,2) & $3$ & 0.613147 & $2$ & 0.386853 & 0.511392 \\
6 & 15 & (2,3) & $3$ & 0.613147 & $2$ & 0.386853 & 0.547411 \\
6 & 16 & (2,4) & $3$ & 0.613147 & $\tfrac{3+\sqrt{5}}{2}$ & 0.537139 & 0.581246 \\
6 & 17 & (2,5) & $3$ & 0.613147 & $3$ & 0.613147 & 0.613147 \\
6 & 18 & (3,0) & $\tfrac{3+\sqrt{13}}{2}$ & 0.666810 & $3$ & 0.613147 & 0.643323 \\
6 & 19 & (3,1) & $\tfrac{3+\sqrt{17}}{2}$ & 0.708910 & $3$ & 0.613147 & 0.671950 \\
6 & 20 & (3,2) & $\tfrac{3+\sqrt{21}}{2}$ & 0.743797 & $3$ & 0.613147 & 0.699180 \\
6 & 21 & (3,3) & $4$ & 0.773706 & $2+\sqrt{2}$ & 0.685330 & 0.725144 \\
6 & 22 & (3,4) & $4$ & 0.773706 & $2+\sqrt{3}$ & 0.735008 & 0.749953 \\
6 & 23 & (3,5) & $4$ & 0.773706 & $4$ & 0.773706 & 0.773706 \\
6 & 24 & (4,0) & $2+\sqrt{5}$ & 0.805708 & $4$ & 0.773706 & 0.796489 \\
6 & 25 & (4,1) & $2+\sqrt{6}$ & 0.833142 & $4$ & 0.773706 & 0.818378 \\
6 & 26 & (4,2) & $2+\sqrt{7}$ & 0.857232 & $\tfrac{5+\sqrt{13}}{2}$ & 0.814429 & 0.839442 \\
6 & 27 & (4,3) & $2+2\sqrt{2}$ & 0.878757 & $\tfrac{5+\sqrt{17}}{2}$ & 0.847024 & 0.859739 \\
6 & 28 & (4,4) & $5$ & 0.898244 & $\tfrac{5+\sqrt{21}}{2}$ & 0.874447 & 0.879324 \\
6 & 29 & (4,5) & $5$ & 0.898244 & $5$ & 0.898244 & 0.898244 \\
6 & 30 & (5,0) & $\tfrac{5+\sqrt{29}}{2}$ & 0.919337 & $5$ & 0.898244 & 0.916545 \\
6 & 31 & (5,1) & $\tfrac{5+\sqrt{33}}{2}$ & 0.938325 & $3+\sqrt{5}$ & 0.923992 & 0.934264 \\
6 & 32 & (5,2) & $\tfrac{5+\sqrt{37}}{2}$ & 0.955621 & $3+\sqrt{6}$ & 0.946289 & 0.951438 \\
6 & 33 & (5,3) & $\tfrac{5+\sqrt{41}}{2}$ & 0.971526 & $3+\sqrt{7}$ & 0.966036 & 0.968099 \\
6 & 34 & (5,4) & $\tfrac{5+3\sqrt{5}}{2}$ & 0.986261 & $3+2\sqrt{2}$ & 0.983808 & 0.984278 \\
6 & 35 & (5,5) & $6$ & 1.000000 & $6$ & 1.000000 & 1.000000 \\
\end{longtable}
}

\subsection{The set of maximizers}
The maximizer $n_*$ of Theorem~\ref{thm:max} is in general not unique. Table~\ref{tab:argmax} lists the number of maximizers of $b$ on $[0,\ell^{m+1})$ for two consecutive values of $m$, computed by exhaustive enumeration. In these finite tests $n_*$ is the smallest maximizer. Every maximizer for $m\ge1$ has exactly $m+1$ digits since $y_{m-1}<y_m$ by Lemma~\ref{lem:ym}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rrrrl|rrrrl}
\toprule
$\ell$ & $k$ & $m$ & \#max & smallest & $\ell$ & $k$ & $m$ & \#max & smallest\\
\midrule
2&2&15/16&2/2&$(10)^{8}$ & 4&8&7/8&26/30&$(20)^{4}$\\
3&3&9/10&4/4&$(10)^5$ & 4&9&7/8&8/8&$(21)^3\,20$\\
3&4&9/10&4/4&$1^90$ & 4&10&7/8&6/6&$2^70$\\
3&5&9/10&29526/88575&$1^90$ & 4&11&7/8&21848/87384&$2^70$\\
3&6&9/10&17/19&$(20)^5$ & 4&12&7/8&190/382&$(30)^4$\\
3&7&9/10&4/4&$(21)^4\,20$ & 4&13&7/8&30/34&$(31)^3\,30$\\
3&8&9/10&3/3&$2^90$ & 4&14&7/8&6/6&$(32)^3\,30$\\
4&4&7/8&6/6&$(10)^4$ & 4&15&7/8&4/4&$3^70$\\
4&5&7/8&6/6&$1^70$ & 5&20&6/7&485/1457&$(40)^3\,0$\\
4&6&7/8&576/1152&$1^70$ & 5&23&6/7&8/8&$(43)^3\,0$\\
\bottomrule
\end{tabular}
\caption{Number of maximizers of $\bkl$ on $[0,\ell^{m+1})$ for two consecutive values of $m$. The last column gives the smallest maximizer for the first value of $m$, as a base-$\ell$ word, where $(xy)^j$ means $j$ repetitions. In each case it equals $n_*(m)$ from Theorem~\ref{thm:max}.}\label{tab:argmax}
\end{table}

\subsection{The constant in the maximal order}
Theorem~\ref{thm:max} determines $\Mx_k(m)$ exactly, but does not alone determine the normalized maximal order $\limsup_n b(n)/n^{\aup(k)}$. Since $n_*(m)/\ell^m\to\kappa_k$, where
\[
\kappa_k=\begin{cases}\dfrac{a\ell}{\ell-1},& r\ge a,\\[6pt] \dfrac{\ell k}{\ell^2-1},& r<a,\end{cases}
\]
Lemma~\ref{lem:ym} gives the following.

\begin{proposition}\label{prop:maxorder}
For $\ell\le k\le\ell^2-1$ with $r\le\ell-2$, let $\alpha=\aup(k)=\log_\ell\rho_k$. Then
\[
\limsup_{n\to\infty}\frac{\bkl(n)}{n^{\alpha}}\ge K_k:=\frac{\rho_k+1}{\sqrt{a^2+4c}}\,\kappa_k^{-\alpha}.
\]
For $k=\ell$ this reads $K_\ell=(\ell^2-1)^{\log_\ell\varphi}/\sqrt5$ with $\varphi=\frac{1+\sqrt5}{2}$, and equality holds by Defant's theorem~\cite{defant2016}.
\end{proposition}

\begin{proof}
We have $b(n_*(m))/n_*(m)^\alpha=y_m/(\ell^{m\alpha}\kappa_k^\alpha(1+o(1)))=y_m/(\rho_k^m\kappa_k^\alpha(1+o(1)))$, and $y_m\rho_k^{-m}\to(\rho_k+1)/\sqrt{a^2+4c}$. For $k=\ell$ we get $(\varphi+1)/\sqrt5=\varphi^2/\sqrt5$ and $\kappa_\ell^{-\alpha}=((\ell^2-1)/\ell^2)^{\log_\ell\varphi}=(\ell^2-1)^{\log_\ell\varphi}\varphi^{-2}$. Defant proved that $\limsup s_\ell(n)/n^{\log_\ell\varphi}=(\ell^2-1)^{\log_\ell\varphi}/\sqrt5$, where $s_\ell(n)=b_{\ell,\ell}(n-1)$. The shift by one does not affect the limit superior.
\end{proof}

Whether equality holds in general is a delicate question, because a number slightly smaller than $n_*$ with a slightly smaller value of $b$ may give a larger ratio. We computed $\max_{\ell^m\le n<\ell^{m+1}}b(n)/n^{\alpha}$ for the three largest feasible values of $m$, for all $2\le\ell\le5$ and $\ell\le k\le\ell^2-2$ with $r\le\ell-2$. A selection is shown in Table~\ref{tab:Kk}, and the omitted cases all have $r\ge a$ and agree with $K_k$. The data show a clean dichotomy. Equality appears to hold exactly when $r\ge a-1$. Whenever $r\le a-2$, the window suprema stabilize at values strictly larger than $K_k$: this happens for $(\ell,k)=(3,6)$, $(4,8)$, $(4,12)$, $(4,13)$, $(5,10)$, $(5,15)$, $(5,16)$, $(5,20)$, $(5,21)$ and $(5,22)$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rrlll|rrlll}
\toprule
$\ell$&$k$&$K_k$&window sup&&$\ell$&$k$&$K_k$&window sup&\\
\midrule
2&2&0.958854&0.958855&$=$ & 4&14&0.294687&0.294688&$=$\\
3&3&1.111948&1.111948&$=$ & 5&6&0.908371&0.908372&$=$\\
3&4&0.774281&0.774282&$=$ & 5&10&0.807578&0.826346&$>$\\
3&6&0.629801&0.638293&$>$ & 5&11&0.641877&0.641877&$=$\\
3&7&0.445576&0.445576&$=$ & 5&15&0.512184&0.529517&$>$\\
4&4&1.144883&1.144912&$=$ & 5&16&0.427783&0.429723&$>$\\
4&8&0.745655&0.762040&$>$ & 5&17&0.366917&0.366917&$=$\\
4&9&0.571093&0.571094&$=$ & 5&20&0.325500&0.331797&$>$\\
4&10&0.459651&0.459652&$=$ & 5&21&0.282962&0.284686&$>$\\
4&12&0.437944&0.446453&$>$ & 5&22&0.249546&0.249633&$>$\\
4&13&0.354154&0.355057&$>$ & 5&23&0.222461&0.222461&$=$\\
\bottomrule
\end{tabular}
\caption{The constant $K_k$ of Proposition~\ref{prop:maxorder} compared with $\max_{\ell^m\le n<\ell^{m+1}}\bkl(n)/n^{\aup(k)}$ for the largest computed window ($m=20,12,9,8$ for $\ell=2,3,4,5$). The mark ``$=$'' means agreement within the visible numerical convergence, and ``$>$'' means that the window supremum is stable and strictly larger. The cases marked ``$>$'' are exactly those with $r\le a-2$.}\label{tab:Kk}
\end{table}

\begin{conjecture}\label{conj:maxorder}
For $\ell\le k\le\ell^2-2$ with $r\le\ell-2$, $\limsup_n\bkl(n)/n^{\aup(k)}=K_k$ if and only if $r\ge a-1$.
\end{conjecture}

\begin{question}\label{q:maxorder}
Determine $\limsup_n\bkl(n)/n^{\aup(k)}$ exactly for all $\ell\le k\le\ell^2-1$, generalizing the theorems of Coons--Tyler~\cite{coonstyler2014} and Defant~\cite{defant2016}.
\end{question}

\section{Minimal growth below \texorpdfstring{$\ell^2$}{l²}}\label{sec:min}

We keep the notation of Section~\ref{sec:encoding} and put
\[
c'=\ell-1-r\in[0,\ell-1],
\]
the number of clashing values of $u$. Let $L=L_k$ be as in Theorem~\ref{thm:min-intro}: $L=a$ if $a+r\le\ell-1$ (equivalently $c'\ge a$), and otherwise $L$ is the larger root of
\[
g(x)=x^2-(a+1)x+c'.
\]
When $a+r=\ell-1$, that is $c'=a$, the roots of $g$ are $a$ and $1$, so the two definitions agree. When $c'\le a$ the discriminant $(a+1)^2-4c'\ge(a-1)^2$ is nonnegative, and $g(a)=c'-a\le0$, so the larger root is at least $a$. When $r=\ell-1$ we get $c'=0$ and $L=a+1$.

\begin{theorem}\label{thm:min}
Let $\ell\le k\le\ell^2-1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $C_1>0$ such that $b(n)\ge C_1L^m$ for all $m\ge1$ and all $\ell^m\le n<\ell^{m+1}$.
\item For every $\varepsilon>0$ there is $C_2$ such that $b(\ell^m)\le C_2(L+\varepsilon)^m$ for all $m\ge1$. If $L=1$, then $b(\ell^m)=O(m^2)$.
\end{enumerate}
Consequently $\alo(k)=\log_\ell L$.
\end{theorem}

\subsection{The lower bound}
\begin{proof}[Proof of Theorem~\ref{thm:min}\textup{(a)}]
Fix $n$ with $\ell^m\le n<\ell^{m+1}$. By Lemma~\ref{lem:countb}, $b(n)\ge T_{m-1}(n)$, and we bound $T_p=T_p(n)$ from below for all $p$.

By (R1) and (R3), $T_{p+1}=(a+1)T_p-s_p\ge aT_p$, so $T_p\ge a^p$. This proves (a) when $L=a$, with $C_1=1/a$.

Now assume $c'\le a$, so $L=\lambda$ is the larger root of $g$. Let $\mu=a+1-\lambda$ be the other root, so that $\lambda\mu=c'\ge0$, $\mu\ge0$ and $\mu\le1$, because $\lambda\ge a$. By (R1) at $p+1$ and (R2$^+$),
\[
T_{p+2}=(a+1)T_{p+1}-s_{p+1}\ge(\lambda+\mu)T_{p+1}-\lambda\mu T_p .
\]
Hence $D_p:=T_{p+1}-\mu T_p$ satisfies $D_{p+1}\ge\lambda D_p$, so $D_p\ge\lambda^pD_0$. Also $D_0=T_1-\mu\ge a-\mu$, since $T_1=a+1-s_0\ge a$. If $a\ge2$ then $D_0\ge1$. If $a=1$, then $c'\le a$ means $r\in\{\ell-2,\ell-1\}$. For $r=\ell-1$ we have $c'=0$, $\mu=0$ and $D_0=T_1\ge1$. For $r=\ell-2$ we have $L=1$, and (a) is trivial because $b(n)\ge1$. In the remaining cases $D_0\ge1$ and $T_{p+1}\ge D_p\ge\lambda^p$, because $\mu T_p\ge0$. Thus for $m\ge2$, $b(n)\ge T_{m-1}\ge\lambda^{m-2}$. For $m=1$ we use $b(n)\ge1$ and decrease the constant.
\end{proof}

\subsection{The upper bound at powers of \texorpdfstring{$\ell$}{l}}
Let $n=\ell^m$, so $n_0=\dots=n_{m-1}=0$ and $n_m=1$. Let $V$ be counted by $b(\ell^m)$. Then $\ell V\le\ell^m$, so $V\le\ell^{m-1}$ and $V$ is described by $v_0,\dots,v_{m-1}$. If $V\ne0$, let $j$ be the least index with $v_j\ne0$. The borrow automaton~\eqref{eq:borrow} runs as follows.
\begin{itemize}
\item For $p\le j$: $x_p=0$, so $u_p=0$ and there is no borrow.
\item If $j+1\le m-1$: $x_{j+1}=-v_j<0$, so $u_{j+1}=\ell-v_j$, and $u_{j+1}>r$ if and only if $v_j\le c'$.
\item For $j+2\le p\le m-1$: the incoming borrow is $1$ and persists, $x_p=-v_{p-1}-1$, and $u_p=\ell-1-v_{p-1}$. Thus $u_p>r$ if and only if $v_{p-1}<c'$.
\end{itemize}
Clash avoidance at positions $j+1,\dots,m-1$ therefore implies the following \emph{necessary} condition: for every $p\in[j+1,m-1]$, if $v_{p-1}<c'$ then $v_p\ne a$. (At $p=j+1$ the true condition, $v_j\le c'\Rightarrow v_{j+1}\ne a$, is slightly stronger.) Let $M$ be the $(a+1)\times(a+1)$ matrix, indexed by $[0,a]$, with
\[
M_{w,w'}=\begin{cases}0,& w<c'\text{ and }w'=a,\\ 1,&\text{otherwise.}\end{cases}
\]
Then $(v_j,\dots,v_{m-1})$ is a walk of length $m-1-j$ in the directed graph with adjacency matrix $M$, starting at a vertex $v_j\in[1,a]$. The number of such walks is at most $a\|M^{m-1-j}\|_\infty$, where $\|\cdot\|_\infty$ is the maximum row sum. Counting also $V=0$, we obtain
\begin{equation}\label{eq:walkbound}
b(\ell^m)\le1+a\sum_{t=0}^{m-1}\|M^t\|_\infty .
\end{equation}

\begin{lemma}\label{lem:rhoM}
$\rho(M)=L$.
\end{lemma}

\begin{proof}
If $c'>a$, every row of $M$ is $(1,\dots,1,0)$, so $M$ has rank one and $\rho(M)=a=L$. If $c'=0$, all entries are $1$ and $\rho(M)=a+1=L$. Let $1\le c'\le a$. Row $w$ of $M$ is $(1,\dots,1,\ind{w\ge c'})$, so every vector in the image of $M$ is constant on each of the classes $\{w<c'\}$ and $\{w\ge c'\}$. Every eigenvector for a nonzero eigenvalue lies in the image of $M$, hence in the two-dimensional space of vectors that are constant on these classes. On this space, in the coordinates (value on $\{w<c'\}$, value on $\{w\ge c'\}$), the matrix $M$ acts as
\[
\begin{pmatrix}c'&a-c'\\c'&a+1-c'\end{pmatrix},
\]
because the class $\{w\ge c'\}$ has $a+1-c'$ elements, exactly one of which, namely $w=a$, is excluded from the rows $w<c'$. The characteristic polynomial of this matrix is $x^2-(a+1)x+c'=g(x)$, so $\rho(M)=\lambda=L$. This also covers the case $a=c'=1$, where $g$ has the double root $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:min}\textup{(b)}]
By Gelfand's formula~\cite{gelfand1941}, $\|M^t\|_\infty\le C_\varepsilon(\rho(M)+\varepsilon)^t$. Inserting this into~\eqref{eq:walkbound} and using Lemma~\ref{lem:rhoM} gives (b) when $L>1$. If $L=1$, then $a=1$ and $c'\ge1$. For $c'=1$ the rows of $M$ are $(1,0)$ and $(1,1)$, so $\|M^t\|_\infty=t+1$. For $c'\ge2$ both rows are $(1,0)$ and $\|M^t\|_\infty=1$. In both cases~\eqref{eq:walkbound} gives $b(\ell^m)=O(m^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:min-intro}]
Part~(a) gives $b(n)\ge C_1L^m\ge C_1L^{-1}n^{\log_\ell L}$ on $[\ell^m,\ell^{m+1})$, so $\alo(k)\ge\log_\ell L$. Part~(b) gives $\log b(\ell^m)/\log\ell^m\le\log_\ell(L+\varepsilon)+o(1)$ for every $\varepsilon>0$, so $\alo(k)\le\log_\ell L$. The minimum assertion follows from the all-maximal digit calculation below and Theorem~\ref{thm:winmin}.
\end{proof}

\begin{remark}
The upper bound uses only the necessary condition at the transitions. It is nevertheless sharp at the level of exponents, because the lower bound of part~(a) matches it. The two arguments are dual. The lower bound uses (R2$^+$), the fact that at most $c'$ residues in any window are unsafe. The upper bound uses the fact that along $n=\ell^m$ the persistent borrow makes the unsafe residues exactly those produced by $v_{p-1}<c'$. So the extremal configuration for the lower bound is ``one long borrow'', just as the extremal configuration for the upper exponent is ``no borrow at the critical positions''.
\end{remark}

\subsection{Corollaries}
\begin{proof}[Proof of Corollary~\ref{cor:strict-intro}\textup{(iii)}]
Let $\ell-1\le k\le2\ell-2$ and $n=\ell^m-1$, whose base-$\ell$ digits all equal $\ell-1$. In any representation, $a_0\equiv\ell-1\pmod\ell$ and $a_0\le2\ell-2$, so $a_0=\ell-1$. The remaining digits represent $(n-a_0)/\ell=\ell^{m-1}-1$. By induction, $\bkl(\ell^m-1)=1$ for all $m$, so $\alo(k)=0$. If $k\ge2\ell-1$, then $\bkl\ge b_{2\ell-1,\ell}$, and Theorem~\ref{thm:residue} with $a=1$ gives $b_{2\ell-1,\ell}(n)\asymp n^{\log_\ell2}$, so $\alo(k)\ge\log_\ell2$.
\end{proof}

This statement is due to Protasov~\cite{protasov2000}. He proves that $\lsr=1$ exactly when $\ell+1\le k+1\le2\ell-1$, and $\lsr>1$ otherwise. The extremal integers $\ell^m-1$ are the familiar ``all digits maximal'' numbers. For $\ell=2$, $k=2$ they give $s(2^m)=1$ in Stern's sequence.

\begin{proof}[Proof of Corollary~\ref{cor:strict-intro}\textup{(ii)}]
On $[\ell-1,2\ell-2]$ the exponent is $0$. For $a\ge1$ and $k=a\ell+r$, we have $L=a$ for $0\le r\le\ell-1-a$. For $\ell-1-a\le r\le\ell-1$, $L$ is the larger root of $x^2-(a+1)x+(\ell-1-r)$, which increases strictly with $r$ (the constant term decreases), from $a$ at $r=\ell-1-a$ to $a+1$ at $r=\ell-1$. At $r=0$ of block $a+1$ the value is $L=a+1$ again, provided $a+1\le\ell-1$. Hence $\alo$ is nondecreasing on $[\ell-1,\ell^2-1]$ and constant exactly on the runs
\[
\bigl[a\ell+\ell-1,\ (a+1)\ell+\ell-2-a\bigr],\qquad 0\le a\le\ell-2,
\]
and strictly increasing elsewhere. The run with index $a$ contains $\ell-1-a$ consecutive pairs, so there are $\sum_{a=0}^{\ell-2}(\ell-1-a)=\ell(\ell-1)/2$ non-strict pairs among the $\ell^2-\ell$ pairs $(k,k+1)$ with $\ell-1\le k<\ell^2-1$.
\end{proof}

For example, for $\ell=3$ the non-strict pairs are $(2,3)$, $(3,4)$ and $(5,6)$, and for $\ell=4$ they are $(3,4)$, $(4,5)$, $(5,6)$, $(7,8)$, $(8,9)$ and $(11,12)$.

\begin{proof}[Proof of Corollary~\ref{cor:strict-intro}\textup{(iv)}]
For $k=\ell-1$ we have $b\equiv1$. For $k=a\ell+\ell-1$ with $a\ge1$ we have $\rho_k=L_k=a+1$, in agreement with Theorem~\ref{thm:residue}. Suppose $r<\ell-1$, so $c'\ge1$.
\begin{itemize}
\item If $r\ge a$, then $\rho_k=a+1$, while $g(a+1)=c'>0$ and $a+1$ exceeds the vertex $(a+1)/2$ of $g$, so $L_k<a+1=\rho_k$. (If $L_k=a$ this is obvious.)
\item If $r<a$, then $a<\rho_k<a+1\le\ell$, where $\rho_k$ is the positive root of $x^2=ax+r+1$. If $L_k=a$ we are done. Otherwise, using $\rho_k^2=a\rho_k+r+1$, we get $g(\rho_k)=a\rho_k+r+1-(a+1)\rho_k+\ell-1-r=\ell-\rho_k>0$. Since $\rho_k>a\ge(a+1)/2$, $\rho_k$ lies to the right of the larger root of $g$, so $\rho_k>L_k$.
\end{itemize}
In both cases $\alo(k)<\aup(k)$.
\end{proof}

\subsection{The approach to linear growth}
Theorems~\ref{thm:max} and~\ref{thm:min} describe precisely how both exponents approach $1$ as $k$ increases to $\ell^2-1$. Write $k=\ell^2-1-j$ with $0\le j\le\ell-1$, so that $a=\ell-1$, $r=\ell-1-j$, $c=\ell-j$ and $c'=j$. Then
\[
\rho_k=\frac{(\ell-1)+\sqrt{(\ell+1)^2-4j}}{2},\qquad L_k=\frac{\ell+\sqrt{\ell^2-4j}}{2},\qquad\frac{k+1}{\ell}=\ell-\frac{j}{\ell}.
\]
(For $j=\ell-1$ the second formula gives $L_k=\ell-1=a$, in agreement with the case $c'\ge a$.)

\begin{proposition}\label{prop:near}
Fix $j\ge1$ and let $\ell\to\infty$. For $k=\ell^2-1-j$,
\begin{align*}
\aup(k)&=1-\frac{j}{\ell(\ell+1)\ln\ell}+O\Bigl(\frac{j^2}{\ell^4\ln\ell}\Bigr),\\
\log_\ell\frac{k+1}{\ell}&=1-\frac{j}{\ell^2\ln\ell}-\frac{j^2}{2\ell^4\ln\ell}+O\Bigl(\frac{j^3}{\ell^6\ln\ell}\Bigr),\\
\alo(k)&=1-\frac{j}{\ell^2\ln\ell}-\frac{3j^2}{2\ell^4\ln\ell}+O\Bigl(\frac{j^3}{\ell^6\ln\ell}\Bigr).
\end{align*}
In particular $\aup(k)-\log_\ell\frac{k+1}{\ell}\sim\frac{j}{\ell^3\ln\ell}$, while $\log_\ell\frac{k+1}{\ell}-\alo(k)\sim\frac{j^2}{\ell^4\ln\ell}$.
\end{proposition}

\begin{proof}
From $\sqrt{1-t}=1-\frac t2-\frac{t^2}8+O(t^3)$ we get $\rho_k=\ell-\frac{j}{\ell+1}-\frac{j^2}{(\ell+1)^3}+O(j^3\ell^{-5})$ and $L_k=\ell-\frac j\ell-\frac{j^2}{\ell^3}+O(j^3\ell^{-5})$. Taking logarithms, $\ln(\rho_k/\ell)=-\frac{j}{\ell(\ell+1)}+O(j^2\ell^{-4})$, $\ln(L_k/\ell)=-\frac{j}{\ell^2}-\frac{3j^2}{2\ell^4}+O(j^3\ell^{-6})$ and $\ln(1-j/\ell^2)=-\frac{j}{\ell^2}-\frac{j^2}{2\ell^4}+O(j^3\ell^{-6})$. Divide by $\ln\ell$.
\end{proof}

Thus, just below $\ell^2-1$, the lower exponent stays much closer to the average exponent than the upper exponent does: the ratio of the two gaps is about $j/\ell$. For $j=1$ we recover the asymptotics $1-\theta_\ell\sim1/(\ell(\ell+1)\ln\ell)$ of the CW2 exponent from Section~\ref{sec:max}. For comparison, at $k=\ell^2-1$ itself both exponents equal $1$ and $\bkl(n)=\lfloor n/\ell\rfloor+1$, while just above, at $k=\ell^2$, Theorem~\ref{thm:above-identity} gives the first of the following estimates (the second is elementary):
\[
\alo(\ell^2)\le\log_\ell\frac{\ell+\sqrt{\ell^2+4}}{2}=1+\frac{1}{\ell^2\ln\ell}+O(\ell^{-4}),\qquad \log_\ell\frac{\ell^2+1}{\ell}=1+\frac{1}{\ell^2\ln\ell}+O(\ell^{-4}).
\]

\subsection{Exact window minima}
For $2\ell-1\le k\le\ell^2-1$ and $m\ge1$ define
\[
n^\flat(m)=\begin{cases}\ell^m+r+1,& r\le\ell-2,\\ \ell^m,& r=\ell-1,\end{cases}
\]
We first give the values at these integers, then prove minimality. For $m=1$ the value is $2$ by~\eqref{eq:rec}.

\begin{proposition}\label{prop:flat}
Let $\ell\ge3$, $a\ge2$, $k=a\ell+r\le\ell^2-1$ and $m\ge2$. For $r\le\ell-2$, $\bkl(\ell^m+r+1)$ depends only on $a$, $\min(a,c')$ and $m$. If $c'\ge a$ (that is, $a+r\le\ell-1$), then
\begin{equation}\label{eq:flatvalue}
\bkl(\ell^m+r+1)=\frac{(a^2-a+1)\,a^{m-2}+a-2}{a-1}.
\end{equation}
If $1\le c'\le a-1$, define $X_1=Y_1=1$ and, for $L\ge1$,
\begin{equation}\label{eq:XY}
X_{L+1}=c'X_L+(a-c')Y_L,\qquad Y_{L+1}=X_{L+1}+Y_L .
\end{equation}
Then
\begin{equation}\label{eq:flatgeneral}
\bkl(\ell^m+r+1)=2+\sum_{L=2}^{m}X_L-Y_{m-1}.
\end{equation}
If $r=\ell-1$, then $\bkl$ is nondecreasing and $\Mn_k(m)=\bkl(\ell^m)=(a+1)^{m-1}+1$.
\end{proposition}

\begin{proof}
Let $n=\ell^m+r+1$, with digits $n_0=r+1$, $n_1=\dots=n_{m-1}=0$ and $n_m=1$. Let $V$ be counted by $b(n)$. Then $V\le\ell^{m-1}$, since $\ell V\le n<\ell^m+\ell$. If $V=0$ it is counted. If $V=\ell^{m-1}$, then $U=r+1$, and $V$ is counted because $v_{m-1}=1\ne a$. Otherwise $V$ has a least nonzero digit $v_j$ with $j\le m-1$, and then $v_{m-1}=0$. Indeed, if $v_{m-1}\ne0$ and $V\ne\ell^{m-1}$, then $\ell V\ge\ell^m+\ell>n$. So $j\le m-2$. We run~\eqref{eq:borrow}. At $p=0$ we get $x_0=r+1$ and $u_0=r+1>r$, so $v_0\ne a$. For $1\le p\le j$ we get $x_p=0$ and $u_p=0$. At $p=j+1\le m-1$ we get $u_{j+1}=\ell-v_j$, which exceeds $r$ iff $v_j\le c'$. For $j+2\le p\le m-1$ we get $u_p=\ell-1-v_{p-1}$, which exceeds $r$ iff $v_{p-1}<c'$. At $p=m$ we get $x_m=1-0-1=0$, so the borrow is absorbed. Hence $b(n)=2+\sum_{j=0}^{m-2}N_j$, where $N_j$ is the number of strings $(v_j,\dots,v_{m-1})$ with
\begin{itemize}
\item $v_j\in[1,a]$, and moreover $v_j\ne a$ if $j=0$;
\item $v_{m-1}=0$;
\item $v_j\le c'\Rightarrow v_{j+1}\ne a$, and $v_{p-1}<c'\Rightarrow v_p\ne a$ for $j+2\le p\le m-1$.
\end{itemize}
These conditions involve $\ell$ and $r$ only through $c'$. If $c'\ge a$, the condition $v_j\le c'$ always holds, so $v_{j+1}\ne a$. Inductively, if $v_{p-1}\ne a$ then $v_{p-1}<a\le c'$ and so $v_p\ne a$. Hence $v_p\ne a$ for all $p\ge j+1$, independently of the exact value of $c'\ge a$. This proves the first assertion. In this case $N_0=(a-1)a^{m-2}$ and $N_j=a\cdot a^{m-2-j}$ for $1\le j\le m-2$, so
\[
b(n)=2+(a-1)a^{m-2}+\sum_{i=1}^{m-2}a^i=2+(a-1)a^{m-2}+\frac{a^{m-1}-a}{a-1},
\]
which simplifies to~\eqref{eq:flatvalue}.

Now let $1\le c'\le a-1$. For $L\ge0$ and $w\in[0,a]$, let $f_L(w)$ be the number of strings $(w_0,\dots,w_L)$ with $w_0=w$, $w_L=0$, entries in $[0,a]$, and $w_{i-1}<c'\Rightarrow w_i\ne a$ for $1\le i\le L$. Thus $f_0(w)=\ind{w=0}$, and for $L\ge1$ the value $f_L(w)$ depends only on whether $w<c'$. Put $X_L=\sum_{w\ne a}f_{L-1}(w)$ and $Y_L=\sum_wf_{L-1}(w)$ for $L\ge1$. Then $X_1=Y_1=1$, and for $L\ge1$ we have $f_L(w)=X_L$ if $w<c'$ and $f_L(w)=Y_L$ if $w\ge c'$. Since $[0,a-1]$ contains $c'$ elements below $c'$ and $a-c'$ elements in $[c',a-1]$, and $a\ge c'$, this gives~\eqref{eq:XY}. Now fix $j\le m-2$ and put $L=m-1-j\ge1$. The first transition from $v_j$ forbids $v_{j+1}=a$ exactly when $v_j\le c'$, and the later transitions follow the rule defining $f$. Hence
\[
N_j=c'X_L+(a-c'-\ind{j=0})Y_L,
\]
because $v_j$ ranges over the $c'$ values in $[1,c']$ and the $a-c'$ values in $[c'+1,a]$, and for $j=0$ the value $a$, which lies in the second range, is excluded. Summing over $j$ and using $c'X_L+(a-c')Y_L=X_{L+1}$ gives~\eqref{eq:flatgeneral}. For $r=\ell-1$, Theorem~\ref{thm:residue} gives monotonicity and $\bkl(\ell^m)=F_a(\ell^{m-1}+1)=(a+1)^{m-1}+b_{a,\ell}(\ell^{m-1})=(a+1)^{m-1}+1$.
\end{proof}

The pair $(X_L,Y_L)$ in~\eqref{eq:XY} evolves by the matrix $\bigl(\begin{smallmatrix}c'&a-c'\\c'&a+1-c'\end{smallmatrix}\bigr)$ of Lemma~\ref{lem:rhoM}, whose spectral radius is $L_k$. Hence~\eqref{eq:flatgeneral} gives $\bkl(\ell^m+r+1)\asymp L_k^m$, in accordance with Theorem~\ref{thm:min}. For instance, for $a=2$ and $c'=1$ one finds $X_L=F_{2L-1}$, $Y_L=F_{2L}$ and $\bkl(\ell^m+r+1)=F_{2m-1}+1$. For $a=3$ and $c'=2$ the values are $4,11,35,117,397,\dots$, as in Table~\ref{tab:winmin}.

\begin{theorem}[Window minima]\label{thm:winmin}
For $\ell\ge2$, $2\ell-1\le k\le\ell^2-1$ and $m\ge1$,
\[
\Mn_k(m)=\bkl(n^\flat(m)).
\]
Thus Proposition~\ref{prop:flat} and the divisible case of Theorem~\ref{thm:residue} determine every such minimum.
\end{theorem}

\begin{proof}
The case $r=\ell-1$ follows from monotonicity and~\eqref{eq:A1}, giving $(a+1)^{m-1}+1$ even for $a=1$. Otherwise $a\ge2$. Fix a target $n$ in the window and define
\[
 E_p=T_p-s_p,\qquad
 Z_p=\#\{\sigma\in\Good_p(n):\beta_{p+1}(\sigma)=0\}.
\]
Thus $E_p$ counts prefixes allowing the digit $a$, and $Z_p$ counts those leaving no borrow. In particular $T_0=Z_0=1$ and $T_{p+1}=aT_p+E_p$. Every good prefix of length $m-1$ permits $v_{m-1}=0$. Those counted by $Z_{m-1}$ also permit $v_{m-1}=1$, since $1<a$ and the leading digit of $n$ is at least $1$. Consequently
\[
 b(n)\ge T_{m-1}+Z_{m-1},
\]
with equality when the leading digit is $1$. Extending by $0$ gives $Z_{p+1}\ge Z_p$. At $n^\flat(m)$ we have $E_0=0$ and $Z_p=1$ for $0\le p\le m-1$, since each zero target digit allows only a zero incoming digit and zero incoming borrow to leave no borrow.

Suppose first that $1\le c'\le a-1$. By (R2$^+$),
\[
 E_{p+1}\ge T_{p+1}-c'T_p=(a-c')T_p+E_p .
\]
For $n^\flat(m)$ this is equality for $0\le p\le m-2$. Indeed the target digit $n_{p+1}=0$ gives the unsafe choices $w=1,\dots,c'$ when $\beta_{p+1}=0$, and $w=0,\dots,c'-1$ when $\beta_{p+1}=1$. All are available because $c'<a$. The two inequalities for $T,E$ have nonnegative coefficients, so both counts are minimized simultaneously at $n^\flat(m)$ by induction. This proves the result in this case.

Suppose now that $c'\ge a$. For $h\ge1$ put
\[
 C_h=1+\frac{a^{h-1}-1}{a-1}.
\]
For $p+h\le m-1$ we claim
\[
 T_{p+h}+Z_{p+h}\ge a^hT_p+a^{h-1}E_p+C_hZ_p .
\]
The case $h=1$ follows from $Z_{p+1}\ge Z_p$. To increase $h$ by one apply the claim at $p+1$. Since $C_{h+1}=C_h+a^{h-1}$, it suffices to show
\[
 a^{h-1} E_{p+1}+C_h Z_{p+1}\ge(C_h+a^{h-1})Z_p .
\]
If $n_{p+1}<a$, each prefix counted by $Z_p$ admits $w=n_{p+1}$, giving $u_{p+1}=0$ and hence $E_{p+1}\ge Z_p$. Otherwise all $a$ choices $w<a$ leave no borrow, giving $Z_{p+1}\ge aZ_p$. Now $(a-1)C_h\ge a^{h-1}$, proving the claim. For $m\ge2$ put $p=0$, $h=m-1$ and discard the nonnegative $E_0$ term. The bound $a^{m-1}+C_{m-1}$ equals~\eqref{eq:flatvalue}. For $m=1$ the initial bound $T_0+Z_0=2$ suffices.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{ccl}
\toprule
$a$ & $\min(a,c')$ & $\Mn_k(m)$, $m=1,2,\dots$ \\
\midrule
1 & 0 & 2, 3, 5, 9, 17, 33, 65, 129, 257 \quad ($=2^{m-1}+1$)\\
2 & 2 & 2, 3, 6, 12, 24, 48, 96, 192, 384 \quad ($=3\cdot2^{m-2}$)\\
2 & 1 & 2, 3, 6, 14, 35, 90, 234, 611, 1598 \quad ($=F_{2m-1}+1$)\\
2 & 0 & 2, 4, 10, 28, 82, 244, 730, 2188, 6562 \quad ($=3^{m-1}+1$)\\
3 & 3 & 2, 4, 11, 32, 95, 284, 851, 2552, 7655 \quad ($=(7\cdot3^{m-2}+1)/2$)\\
3 & 2 & 2, 4, 11, 35, 117, 397, 1353, 4617, 15761\\
3 & 1 & 2, 4, 12, 42, 154, 572, 2132, 7954, 29682\\
3 & 0 & 2, 5, 17, 65, 257, 1025, 4097, 16385, 65537 \quad ($=4^{m-1}+1$)\\
4 & 4 & 2, 5, 18, 70, 278, 1110, 4438, 17750 \quad ($=(13\cdot4^{m-2}+2)/3$)\\
4 & 3 & 2, 5, 18, 74, 315, 1352, 5814, 25013\\
4 & 2 & 2, 5, 19, 83, 375, 1707, 7783, 35499\\
4 & 1 & 2, 5, 20, 92, 437, 2090, 10010, 47957\\
4 & 0 & 2, 6, 26, 126, 626, 3126, 15626, 78126 \quad ($=5^{m-1}+1$)\\
5 & 5 & 2, 6, 27, 132, 657, 3282, 16407 \quad ($=(21\cdot5^{m-2}+3)/4$)\\
5 & 4 & 2, 6, 27, 137, 713, 3729, 19521\\
5 & 3 & 2, 6, 28, 148, 802, 4366, 23788\\
5 & 2 & 2, 6, 29, 159, 893, 5037, 28433\\
5 & 1 & 2, 6, 30, 170, 986, 5742, 33462\\
5 & 0 & 2, 7, 37, 217, 1297, 7777, 46657 \quad ($=6^{m-1}+1$)\\
\bottomrule
\end{tabular}
\caption{Exact window minima from Theorem~\ref{thm:winmin} for $2\ell-1\le k\le\ell^2-1$. Each row depends only on $a$ and $\min(a,c')$. The closed forms involving $a^{m-2}$ apply from $m=2$.}\label{tab:winmin}
\end{table}

\begin{remark}
The growth rates in Table~\ref{tab:winmin} match Theorem~\ref{thm:min}. For instance, the row $(a,\min(a,c'))=(3,2)$ grows like $(2+\sqrt2)^m$, and $2+\sqrt2$ is the larger root of $x^2-4x+2$. The row $(3,1)$ grows like $(2+\sqrt3)^m$. The fact that the minimal values do not depend on $\ell$ reflects the fact that only the parameters $a$ and $c'$ enter the walk condition in the proof of Proposition~\ref{prop:flat}.
\end{remark}

\begin{remark}[The lower spectral radius]
In terms of Protasov's Theorem~\ref{thm:protasov}, Theorem~\ref{thm:min} computes the lower spectral radius $\lsr=L_k$ for all $\ell\le k\le\ell^2-1$. Lower spectral radii are in general harder to compute than joint spectral radii. They are not continuous~\cite{bochimorris2015}, and their exact values are known in few families; see~\cite{gp2013,pjb2010,jungersbook}. Here the minimizing ``product'' is realized by the word $10^m$, that is by $n=\ell^m$, or by $n^\flat(m)$, and the corresponding growth rate is the Perron root of the small matrix $M$.
\end{remark}

\section{Carry counts for arbitrary digit bounds}\label{sec:carry}

\subsection{Counting prefixes with unrestricted final carry}
Let $D$ be a finite set of nonnegative digits containing $0,\ldots,\ell-1$. Write $b_D$ for its representation function, $K=\max D$, $S=\lceil K/(\ell-1)\rceil$, and $I=\{0,\ldots,S\}$. In this section a word $w$ lists target digits \emph{least significant first}. From incoming carry $s\in I$ on target digit $e$, one can choose $d\in D$ precisely when $s+d=e+\ell t$ for some integer $t$. This outgoing carry lies in $I$ since $0\le s+d\le S+K\le\ell S$. Let $P_s(w)$ count paths from $s$ with arbitrary final carry and set $P(w)=P_0(w)$. Each path extends across any target digit, by choosing an ordinary digit in the required residue class.

If $w$ has length $m$ and value $v\in[0,\ell^m)$, let $N_t(w)$ count its paths from zero ending at $t$. Splitting the representation at position $m$ gives
\[
 b_D(v+\ell^m q)=\sum_{t\in I}N_t(w)b_D(q-t),\qquad
 P(w)=\sum_{t\in I}N_t(w).
\]
Choose $H$ such that $\ell^H\ge S$ and put $B=\max_{0\le z<\ell^{H+1}}b_D(z)$. For every $\ell^H\le q<\ell^{H+1}$ all $q-t$ are nonnegative. Thus
\begin{equation}\label{eq:carry-comparison}
 P(w)\le b_D(v+\ell^m q)\le B P(w).
\end{equation}
The same $H$ may be used for any fixed pair of alphabets by taking the larger choice. In particular the lower and upper exponents are respectively the liminf and limsup of $\log_\ell P(w)/m$ minimized and maximized over length-$m$ words. Indeed~\eqref{eq:carry-comparison} covers the full window $[\ell^{m+H},\ell^{m+H+1})$, and the bounded shift and factor do not affect either limit.

\subsection{Strict gaps about the mean}
Write $\alpha^\pm_D$ for these two exponents. We give effective bounds without assuming that an extremal matrix product is periodic.

\begin{theorem}\label{thm:gap}
Suppose $\ell\nmid |D|$. Put $y=|D|/\ell$, $J=S+1$ and let $M$ be the $J\times J$ integer matrix with entries $M_{s,t}=\ind{\ell t-s\in D}$. Write $f(x)=\det(xI_J-M)=\sum_{j=0}^J f_j x^j$, where $I_J$ is the identity matrix, and set
\[
 \eta=\frac{|f(y)|}{2\ell^J\sum_{j=0}^J |f_j|y^j}.
\]
Then $\eta>0$ and
\[
 \alpha^-_D\le\log_\ell y+\frac{\log_\ell(1-\eta)}J
 <\log_\ell y<
 \log_\ell y+\frac{\log_\ell(1+\eta)}J\le\alpha^+_D .
\]
\end{theorem}

\begin{proof}
Since $y$ is a rational noninteger, the monic integer polynomial $f$ cannot vanish at $y$. Fix any prefix $w$. Let $p$ be the row vector of probabilities $N_t(w)/P(w)$ and put $R(v)=P(wv)/(P(w)y^{|v|})$ for an appended word $v$. The average of $R$ over all length-$j$ words equals $1$, since from each state every string of $j$ chosen digits in $D$ produces exactly one target word. More generally $R(v)$ is the average of $R(vu)$ over all extensions of any fixed length.

For $j$ zeros one has $y^j R(0^j)=pM^j\one$. Cayley--Hamilton gives
\[
 \sum_{j=0}^J f_j y^j\bigl(1-R(0^j)\bigr)=f(y).
\]
Thus some $|1-R(0^j)|$ is at least $2\ell^J\eta$. Averaging over further extensions yields a length-$J$ word with at least that deviation on the same side. As the $\ell^J$ values have mean one, some value deviates on the opposite side by at least $2\ell^J\eta/(\ell^J-1)$. Hence every prefix has an extension of length $J$ with $R\le1-\eta$ and another with $R\ge1+\eta$. Iterating each choice separately gives length-$hJ$ words with counts at most $y^{hJ}(1-\eta)^h$ and at least $y^{hJ}(1+\eta)^h$, respectively. Apply~\eqref{eq:carry-comparison}.
\end{proof}

\subsection{Uniform comparison and consecutive bounds}
For $D=[0,k]$ write $P_{k,s}$ and $P_k$ for the preceding counts. We first control the effect of changing the incoming carry.

\begin{lemma}\label{lem:comparability}
Fix $k\ge2\ell-1$ and any integer $S\ge\lceil k/(\ell-1)\rceil$. There is a constant $C=C(k,\ell,S)$ such that every word $w$ satisfies
\[
 \max_{0\le s\le S}P_{k,s}(w)\le C\min_{0\le s\le S}P_{k,s}(w).
\]
\end{lemma}

\begin{proof}
Put $b=\lfloor(k+1)/\ell\rfloor\ge2$. Each digit step has between $b$ and $k+1$ choices. Put $L=2\sum_{i=0}^S b_{k,\ell}(i)$ and choose $h$ with $b^h>L$. For a word $u$ of length $h$ and value $v$, paths from $s$ to $t$ are exactly the strings of $h$ digits of value $z=\ell^ht+v-s$. Such a string exists for every integer in $[0,K_h]$, where $K_h=k(\ell^h-1)/(\ell-1)$. Indeed, when the least digit is adjoined, the intervals $[\ell j,\ell j+k]$ for consecutive $j$ cover without gaps.

Changing $s$ to $s'$ changes $z$ by at most $S$. Thus an endpoint $t$ available from $s$ can be lost only for $z$ within $S$ of $0$ or $K_h$. The total number of these paths from $s$ is at most $L$, since complementation $d\mapsto k-d$ interchanges the two ends and distinct $t$ give distinct $z$. Each shared endpoint has at most $(k+1)^h$ paths from $s$ and at least one from $s'$. For any suffix $v'$ this yields
\[
 P_{k,s}(uv')\le(k+1)^hP_{k,s'}(uv')+L\max_t P_{k,t}(v').
\]
Also $P_{k,s'}(uv')\ge b^h\min_t P_{k,t}(v')$. The ratio of maximum to minimum on $uv'$ is therefore bounded by $(k+1)^h$ plus $L/b^h$ times the corresponding ratio on $v'$. For words shorter than $h$ the ratio is at most $(k+1)^h$, so $C=(k+1)^h/(1-L/b^h)$ works by induction.
\end{proof}

\begin{theorem}\label{thm:strict-all}
For $k\ge\ell^2-1$ there exist $\delta>0$ and $c>0$ such that
\[
 b_{k+1,\ell}(n)\ge c\, n^\delta b_{k,\ell}(n)\qquad(n\ge1).
\]
Consequently both growth exponents increase strictly at every such step.
\end{theorem}

\begin{proof}
Use $S=\lceil(k+1)/(\ell-1)\rceil$ for both bounds and let $C$ be as in Lemma~\ref{lem:comparability}. For any two target digits $e,f$ and any incoming carry $s$, the first step at bound $k$ has at least $\ell$ consecutive outgoing carries. Indeed, its available digits are an arithmetic progression with difference $\ell$ and length at least $\lfloor(k+1)/\ell\rfloor$. Some outgoing carry $t$ therefore satisfies $t+k+1\equiv f\pmod\ell$. The second step can use the new digit $k+1$, giving at least one additional two-step path.

Let $\gamma=1+1/((k+1)^2 C)$. We claim
\[
 P_{k+1,s}(w)\ge\gamma^{\lfloor |w|/2\rfloor}P_{k,s}(w).
\]
This holds for lengths zero and one by inclusion. For $w=efv$ apply the induction hypothesis on $v$ from the endpoint of every old two-step path and one additional path. After factoring out $\gamma^{\lfloor |v|/2\rfloor}$, the old terms sum to $P_{k,s}(w)$ and the extra term contributes at least $\min_i P_{k,i}(v)$. This is at least $P_{k,s}(w)/((k+1)^2 C)$ by the lemma and the bound $(k+1)^2$ on the number of old paths. This proves the claim. Apply~\eqref{eq:carry-comparison} with a common $H$ to obtain the assertion with $\delta=\frac12\log_\ell\gamma$, adjusting $c$ for the finitely many smaller integers.
\end{proof}

Together with Theorem~\ref{thm:residue} and Theorem~\ref{thm:gap} this proves Theorem~\ref{thm:whole-intro}. In particular Corollary~\ref{cor:strict-intro} lists every plateau for either exponent.

\section{Beyond \texorpdfstring{$\ell^2$}{l²}: exact upper exponents by invariant polytopes}\label{sec:beyond}
For $k\ge\ell^2$ we will use the general counts of Section~\ref{sec:carry} and explicit matrix computations. We first explain how to certify upper exponents by invariant polytopes.
For $k\ge\ell^2$ the digit-pair encoding breaks down. The second component $v_p=\lfloor a_p/\ell\rfloor$ can now exceed $\ell-1$, so $V$ is no longer a base-$\ell$ number and the subtraction $n-\ell V$ interacts with carries in both directions. The residue class $k\equiv-1\pmod\ell$ is still settled by Theorem~\ref{thm:residue}. For the other classes we determine $\aup(k)=\log_\ell\jsr(A_0,\dots,A_{\ell-1})$ exactly, case by case, with computer-assisted proofs that are verified in exact arithmetic.

\subsection{A certificate lemma for nonnegative families}
For a finite set $\mathcal V\subset\R_{\ge0}^W$ put
\[
\operatorname{co}^-(\mathcal V)=\Bigl\{z\in\R^W_{\ge0}:\ z\le\sum_{v\in\mathcal V}\lambda_vv\ \text{for some }\lambda\ge0\text{ with }\sum_v\lambda_v\le1\Bigr\},
\]
where $\le$ is the coordinatewise order. This is a convex polytope, and it is \emph{downward closed}: if $0\le z'\le z\in\operatorname{co}^-(\mathcal V)$ then $z'\in\operatorname{co}^-(\mathcal V)$. Such ``positive polytopes'' are the natural invariant sets for nonnegative families; see Guglielmi and Protasov~\cite[\S5]{gp2016} and Mejstrik~\cite{mejstrik2020}. For a word $w=e_1\cdots e_p$ recall that $A_w=A_{e_p}\cdots A_{e_1}$.

\begin{lemma}[Certificate lemma]\label{lem:certificate}
Let $k\ge\ell-1$, let $A_0,\dots,A_{\ell-1}$ be the matrices~\eqref{eq:Ae}, and let $\rho>0$. Suppose there is a finite set $\mathcal V\subset\R^W_{\ge0}$ such that
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item $\rho^{-1}A_ev\in\operatorname{co}^-(\mathcal V)$ for every $v\in\mathcal V$ and every digit $e$;
\item some $v^*\in\mathcal V$ has positive first coordinate;
\item there are a word $w$ of length $p\ge1$ and a vector $0\ne r\in\R^W_{\ge0}$ with $A_wr=\rho^pr$.
\end{enumerate}
Then there are constants $0<c\le C$ such that $c\rho^m\le\Mx_k(m)\le C\rho^m$ for all $m\ge0$. Consequently $\jsr(A_0,\dots,A_{\ell-1})=\rho=\rho(A_w)^{1/p}$, the family has the finiteness property, and $\aup(k)=\log_\ell\rho$.
\end{lemma}

\begin{proof}
Write $P=\operatorname{co}^-(\mathcal V)$. First, $A_eP\subseteq\rho P$. Indeed, let $z\in P$ with $z\le\sum_v\lambda_vv$ and $\sum\lambda_v\le1$. By (C1), $\rho^{-1}A_ev\le\sum_u\mu^{(v)}_uu$ with $\mu^{(v)}\ge0$ and $\sum_u\mu^{(v)}_u\le1$. Since $A_e\ge0$ preserves the order,
\[
0\le\rho^{-1}A_ez\le\sum_v\lambda_v\rho^{-1}A_ev\le\sum_u\Bigl(\sum_v\lambda_v\mu^{(v)}_u\Bigr)u,
\]
and the total weight is at most $\sum_v\lambda_v\le1$. Hence $\rho^{-1}A_ez\in P$.

\emph{Upper bound.} By (C2), $v^*_1e_1\le v^*$, so $v^*_1e_1\in P$. For $n<\ell^{m+1}$ with expansion $d_m\cdots d_0$ (leading zeros allowed), $x(n)=A_{d_0}\cdots A_{d_m}e_1\in(v^*_1)^{-1}\rho^{m+1}P$. Every $z\in P$ satisfies $z_1\le\max_{u\in\mathcal V}u_1$. Hence $\bkl(n)=x(n)_1\le\rho^{m+1}\max_uu_1/v^*_1$.

\emph{Lower bound.} Fix $n_0\ge W-1$ with $h$ digits. Every coordinate of $x(n_0)$ is a value of $\bkl$ at a nonnegative argument, hence at least $1$ by Lemma~\ref{lem:elementary}(b). So $x(n_0)\ge\delta r$ with $\delta=1/\max_ir_i$. Let $N_j$ be obtained by appending $j$ copies of $w$ to the expansion of $n_0$. Then $N_j<\ell^{h+pj}$ and, by~\eqref{eq:transfer} and (C3),
\[
x(N_j)=A_w^jx(n_0)\ge\delta A_w^jr=\delta\rho^{pj}r .
\]
Choose $t$ with $r_{t+1}>0$. Then $\bkl(N_j-t)\ge\delta r_{t+1}\rho^{pj}$, and $N_j-t<\ell^{h+pj}$. Hence $\Mx_k(h+pj-1)\ge\delta r_{t+1}\rho^{pj}$. Since $\Mx_k$ is nondecreasing, this gives $\Mx_k(m)\ge c\rho^m$ for all $m$ with a suitable $c>0$.

Lemma~\ref{lem:jsr} now gives $\jsr=\lim\Mx_k(m)^{1/m}=\rho$. Since $\rho(A_w)\ge\rho^p$ by (C3) and $\rho(A_w)\le\jsr^p$ always, $\rho(A_w)^{1/p}=\jsr$.
\end{proof}

\begin{remark}
Lemma~\ref{lem:certificate} is a version of the invariant-polytope criterion of Guglielmi and Protasov~\cite[Thm.~3]{gp2013}, adapted to nonnegative matrices and to the specific growth function $\Mx_k(m)$. We have included the short proof because the version used here avoids any irreducibility hypothesis. The families $\{A_e\}$ are in fact reducible: the last coordinate never feeds back. Condition (C2) replaces irreducibility in the upper bound, and the positivity of $x(n_0)$ replaces it in the lower bound.
\end{remark}

\subsection{Exact verification}\label{subsec:verify}
A certificate for $(\ell,k)$ consists of the following data.
\begin{enumerate}[label=(\roman*)]
\item An integer polynomial $f$ and rational numbers $\mathrm{lo}<\mathrm{hi}$. The number $\rho$ is defined as the unique root of $f$ in $[\mathrm{lo},\mathrm{hi}]$.
\item A list of vertices. Each vertex is either \emph{explicit}, given as a vector in $\Q(\rho)^W$ together with a word $w$, or \emph{derived}, given as a pair (parent vertex, digit $e$) and defined as $\rho^{-1}A_e(\text{parent})$.
\item For every pair (vertex $v$, digit $e$) a \emph{check}: either ``$\rho^{-1}A_ev$ equals vertex $j$'', or a list of nonnegative rationals $\lambda_i$ with $\sum_i\lambda_i<1$, asserting $\rho^{-1}A_ev\le\sum_i\lambda_iv_i$ coordinatewise.
\end{enumerate}
Our verifier checks these data with exact rational arithmetic only. It uses no floating-point arithmetic and no linear programming. It performs the following steps.
\begin{enumerate}[label=(V\arabic*)]
\item $f$ is irreducible over $\Q$, and Sturm's theorem shows that $f$ has exactly one root in $[\mathrm{lo},\mathrm{hi}]$; moreover $\mathrm{lo}>(k+1)/\ell$. Elements of $K=\Q(\rho)$ are stored as polynomials of degree less than $\deg f$ with rational coefficients, and they are multiplied modulo $f$. The inverse $\rho^{-1}$ is computed exactly by the extended Euclidean algorithm; equivalently, $\rho^{-1}=-g(\rho)/f(0)$ where $f(x)=xg(x)+f(0)$, and $f(0)\ne0$ because $f$ is irreducible and $\rho\ne0$.
\item Since $f$ is irreducible, an element $g\in K$ is zero if and only if its reduced representative is the zero polynomial. The sign of a nonzero $g(\rho)$ is decided by interval arithmetic with exact rational endpoints. One evaluates $g$ on the current isolating interval. If the resulting interval excludes $0$, the sign is known. Otherwise one bisects the isolating interval, keeping the half on which $f$ changes sign, and repeats. This terminates because $g(\rho)\ne0$ and $g$ is continuous.
\item Each derived vertex is recomputed from its parent. Each explicit vertex $r$ with word $w$ is checked to satisfy $A_wr=\rho^{|w|}r$ exactly, and at least one nonzero explicit vertex has a nonempty word. All coordinates of all vertices are checked to be $\ge0$, and some vertex is checked to have a positive first coordinate.
\item For every vertex $v$ and digit $e$ the recorded check is verified exactly. Either $\rho^{-1}A_ev$ coincides with the indicated vertex, or every coordinate of $\sum_i\lambda_iv_i-\rho^{-1}A_ev$ is $\ge0$ and $\sum\lambda_i<1$. The verifier also checks that every pair $(v,e)$ is covered.
\end{enumerate}
If all checks pass, (C1)--(C3) of Lemma~\ref{lem:certificate} hold with $\mathcal V$ equal to the set of vertices. Then $\aup(k)=\log_\ell\rho$, and since $\rho\ge\mathrm{lo}>(k+1)/\ell$, the exponent exceeds the average order.  Real root isolation and Sturm sequences are classical~\cite{collinsakritas1976,bpr2006}. For computation in number fields see~\cite{cohen1993}. We used SymPy~\cite{sympy2017} for polynomial factorization and Sturm counts.

\subsection{Finding certificates}
Certificates were found with the invariant-polytope algorithm of Guglielmi and Protasov~\cite{gp2013,gp2016} in its version for nonnegative matrices~\cite{mejstrik2020}. The search is heuristic. Its output is checked by the verifier above, so it plays no role in the proof.
\begin{enumerate}
\item Compute $\max\rho(A_w)^{1/|w|}$ over all words up to a modest length (between $3$ and $10$, depending on $\ell$) in floating point, and select the candidate spectrum-maximizing words $w$ together with all words that come within a small tolerance.
\item Initialize $\mathcal V$ with the normalized Perron eigenvectors of $A_w$ for the candidate words and their cyclic shifts.
\item Repeatedly apply all $\rho^{-1}A_e$ to the newest vertices. Using linear programming (the HiGHS solver~\cite{highs2018} via SciPy~\cite{scipy2020}, with NumPy~\cite{numpy2020}), decide whether the image lies in the interior of $\operatorname{co}^-(\mathcal V)$. If not, add it as a new vertex.
\item When no new vertices appear, compute the minimal polynomial of $\rho$ exactly, express the explicit vertices in $\Q(\rho)$, and convert the LP weights to rationals, scaled so that $\sum\lambda_i<1$ with a safety margin. Vertices whose images coincide exactly with existing vertices are recorded as equalities.
\end{enumerate}
For $\ell=2$ and $k\in\{30,32,38,40\}$ this search did not terminate within our resource limits. For these four pairs Guglielmi and Protasov~\cite[Table~1]{gp2013} report $\jsr\approx15.500001$, $16.500001$, $19.500003$ and $20.500005$ respectively. We do not re-certify these values.

\subsection{Results}
Table~\ref{tab:certs} lists all $121$ certified pairs: $15$ with $\ell=2$, $22$ with $\ell=3$, $19$ with $\ell=4$, $17$ with $\ell=5$, $14$ with $\ell=6$, $19$ with $\ell=7$ and $15$ with $\ell=8$. More precisely:
\begin{itemize}
\item $\ell=2$: all even $k\in[4,36]$ except $30,32$;
\item $\ell=3$: all $k\in[9,40]$ with $k\not\equiv2\pmod3$;
\item $\ell=4$: all $k\in[16,40]$ with $k\not\equiv3\pmod4$;
\item $\ell=5$: all $k\in[25,45]$ with $k\not\equiv4\pmod5$;
\item $\ell=6$: all $k\in[36,48]$ with $k\not\equiv5\pmod6$, and $k\in\{51,52,58\}$;
\item $\ell=7$: all $k\in[49,63]$ with $k\not\equiv6\pmod7$, and $k\in\{66,67,68,74,75,82\}$;
\item $\ell=8$: all $k\in[64,80]$ with $k\not\equiv7\pmod8$.
\end{itemize}
Each row gives the extremal words recorded in the certificate (the words $w$ of the explicit vertices), the value $\rho=\jsr$, the upper exponent $\aup(k)=\log_\ell\rho$, the average exponent $\log_\ell\frac{k+1}{\ell}$, the size of the original generating list, and the minimal polynomial of $\rho$. A dagger marks rows whose values were previously computed by Protasov~\cite{protasov2000} and Guglielmi--Protasov~\cite{gp2013} (all rows with $\ell=2$: the row $k=4$ is in~\cite{protasov2000}, and for $6\le k\le36$ our values agree with the six-decimal values of~\cite[Table~1]{gp2013} to within $10^{-6}$, with the same spectrum maximizing products) or by Protasov--Jungers--Blondel and Guglielmi--Protasov ($\ell=3$, $k=13$; \cite[\S8.4]{gp2013} gives $\jsr=\rho(A_2A_3)^{1/2}\approx4.72204513$, matching our extremal word $12$). An asterisk distinguishes the rows with $\ell\ge6$.

{\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{rrp{2.1cm}llllp{5.3cm}}
\caption{Certified upper exponents for $k\ge\ell^2$, $\ell\nmid k+1$: $\aup_\ell(k)=\log_\ell\jsr$ with $\jsr$ the root of the stated minimal polynomial in the certified isolating interval.}\label{tab:certs}\\
\toprule
$\ell$ & $k$ & words & $\jsr$ & $\aup(k)$ & $\log_\ell\frac{k+1}{\ell}$ & $|\mathcal V|$ & minimal polynomial of $\jsr$\\
\midrule
\endfirsthead
\toprule
$\ell$ & $k$ & words & $\jsr$ & $\aup(k)$ & $\log_\ell\frac{k+1}{\ell}$ & $|\mathcal V|$ & minimal polynomial of $\jsr$\\
\midrule
\endhead
\bottomrule
\endfoot
2 & 4$^{\dagger}$ & \texttt{01} & 2.538615763549 & 1.3440420500 & 1.3219280949 & 13 & $x^{4} - 2 x^{3} - 2 x^{2} + 2 x - 1$ \\
2 & 6$^{\dagger}$ & \texttt{0, 1} & 3.511547141695 & 1.8121068031 & 1.8073549221 & 14 & $x^{3} - 4 x^{2} + 2 x - 1$ \\
2 & 8$^{\dagger}$ & \texttt{01} & 4.503099421939 & 2.1709183307 & 2.1699250014 & 24 & $x^{8} - 3 x^{7} - 9 x^{6} + 9 x^{5} + 5 x^{4} - x^{3} - x^{2} - x + 1$ \\
2 & 10$^{\dagger}$ & \texttt{0, 1} & 5.505892424682 & 2.4609764225 & 2.4594316186 & 16 & $x^{4} - 5 x^{3} - 3 x^{2} + x + 1$ \\
2 & 12$^{\dagger}$ & \texttt{0, 1} & 6.502167753024 & 2.7009207774 & 2.7004397181 & 18 & $x^{6} - 8 x^{5} + 10 x^{4} - 2 x^{3} + 2 x^{2} - 1$ \\
2 & 14$^{\dagger}$ & \texttt{01} & 7.500105989843 & 2.9069109836 & 2.9068905956 & 44 & $x^{14} - 5 x^{13} - 25 x^{12} + 42 x^{11} + 40 x^{10} - 28 x^{9} + 12 x^{8} + 14 x^{7} - 16 x^{6} + 4 x^{5} + 4 x^{4} - 2 x^{3} - x^{2} + x + 1$ \\
2 & 16$^{\dagger}$ & \texttt{01} & 8.500057852346 & 3.0874726604 & 3.0874628413 & 50 & $x^{16} - 6 x^{15} - 30 x^{14} + 70 x^{13} + 42 x^{12} - 42 x^{11} + 6 x^{10} + 2 x^{9} + 6 x^{8} - 10 x^{7} - 2 x^{6} + 2 x^{5} - 2 x^{4} + 2 x^{3} + 2 x^{2} - 2 x + 1$ \\
2 & 18$^{\dagger}$ & \texttt{0, 1} & 9.500423475794 & 3.2479918222 & 3.2479275134 & 26 & $x^{9} - 12 x^{8} + 24 x^{7} - 2 x^{6} - 4 x^{5} + 2 x^{4} - 4 x^{3} + 2 x^{2} + 2 x - 1$ \\
2 & 20$^{\dagger}$ & \texttt{0, 1} & 10.500373401906 & 3.3923687271 & 3.3923174228 & 30 & $x^{10} - 13 x^{9} + 26 x^{8} + 3 x^{7} - 5 x^{6} + 8 x^{5} - 3 x^{4} - x^{3} + 2 x^{2} - x - 1$ \\
2 & 22$^{\dagger}$ & \texttt{01} & 11.500052540044 & 3.5235685473 & 3.5235619561 & 64 & $x^{22} - 8 x^{21} - 56 x^{20} + 168 x^{19} + 168 x^{18} - 200 x^{17} + 36 x^{16} - 68 x^{15} + 132 x^{14} - 76 x^{13} + 88 x^{12} - 72 x^{11} - 8 x^{10} - 4 x^{9} - 20 x^{8} + 16 x^{7} - 8 x^{6} + 4 x^{4} + 4 x^{3} + 1$ \\
2 & 24$^{\dagger}$ & \texttt{0, 1} & 12.500059459128 & 3.6438630523 & 3.6438561898 & 40 & $x^{12} - 16 x^{11} + 45 x^{10} - 16 x^{9} + 6 x^{8} - 20 x^{7} + 32 x^{6} - 4 x^{5} + 6 x^{4} - 8 x^{3} + x^{2} + 1$ \\
2 & 26$^{\dagger}$ & \texttt{01} & 13.500030820920 & 3.7548907959 & 3.7548875022 & 76 & $x^{26} - 9 x^{25} - 81 x^{24} + 243 x^{23} + 437 x^{22} - 355 x^{21} - 121 x^{20} - 167 x^{19} - 43 x^{18} + 39 x^{17} - 51 x^{16} + 81 x^{15} + 33 x^{14} + 15 x^{13} + 23 x^{12} + 33 x^{11} + 23 x^{10} - 13 x^{9} - 25 x^{8} - 7 x^{7} + x^{6} - 3 x^{5} - x^{4} + 3 x^{3} + x^{2} - x - 1$ \\
2 & 28$^{\dagger}$ & \texttt{01} & 14.500008747135 & 3.8579818654 & 3.8579809951 & 76 & $x^{28} - 10 x^{27} - 90 x^{26} + 330 x^{25} + 462 x^{24} - 630 x^{23} + 26 x^{22} - 58 x^{21} - 22 x^{20} + 62 x^{19} - 346 x^{18} - 38 x^{17} - 166 x^{16} + 82 x^{15} - 30 x^{14} + 14 x^{13} + 70 x^{12} - 34 x^{11} + 6 x^{10} + 14 x^{9} - 6 x^{8} - 2 x^{7} + 6 x^{6} + 2 x^{5} - 2 x^{4} + 2 x^{3} - 2 x^{2} + 2 x - 1$ \\
2 & 34$^{\dagger}$ & \texttt{0, 1} & 17.500006644628 & 4.1292835647 & 4.1292830169 & 201 & $x^{16} - 21 x^{15} + 58 x^{14} + 55 x^{13} + 31 x^{12} + 28 x^{11} + 56 x^{10} + 8 x^{9} + 4 x^{8} + 16 x^{7} - 4 x^{5} - x^{4} - 3 x^{3} - 2 x^{2} + x + 1$ \\
2 & 36$^{\dagger}$ & \texttt{0, 1} & 18.500011699529 & 4.2094542780 & 4.2094533656 & 94 & $x^{18} - 24 x^{17} + 106 x^{16} - 80 x^{15} + 28 x^{14} - 50 x^{13} + 32 x^{12} - 42 x^{11} + 46 x^{10} - 34 x^{9} + 22 x^{8} - 26 x^{7} + 4 x^{6} - 2 x^{5} + 8 x^{4} + 2 x^{2} - 1$ \\
3 & 9 & \texttt{01} & 3.380857867589 & 1.1087892397 & 1.0959032743 & 26 & $x^{4} - 3 x^{3} - 2 x^{2} + 3 x - 2$ \\
3 & 10 & \texttt{1} & 3.732050807569 & 1.1987467376 & 1.1826583386 & 20 & $x^{2} - 4 x + 1$ \\
3 & 12 & \texttt{1} & 4.424076847035 & 1.3535818322 & 1.3347175195 & 17 & $x^{3} - 5 x^{2} + 3 x - 2$ \\
3 & 13$^{\dagger}$ & \texttt{12} & 4.722045134000 & 1.4129115548 & 1.4021735027 & 50 & $x^{4} - 4 x^{3} - 4 x^{2} + 3 x - 1$ \\
3 & 15 & \texttt{12} & 5.359839033164 & 1.5282315343 & 1.5237190143 & 57 & $x^{4} - 4 x^{3} - 8 x^{2} + 4 x - 1$ \\
3 & 16 & \texttt{0, 2} & 5.678823030129 & 1.5808525138 & 1.5789019232 & 34 & $x^{3} - 6 x^{2} + 2 x - 1$ \\
3 & 18 & \texttt{1} & 6.340317471268 & 1.6811470803 & 1.6801438592 & 56 & $x^{3} - 6 x^{2} - 2 x - 1$ \\
3 & 19 & \texttt{12} & 6.678964373089 & 1.7285105593 & 1.7268330279 & 73 & $x^{4} - 5 x^{3} - 12 x^{2} + 6 x - 5$ \\
3 & 21 & \texttt{12} & 7.344855697034 & 1.8150171663 & 1.8135880922 & 73 & $x^{6} - 6 x^{5} - 12 x^{4} + 17 x^{3} - 11 x^{2} + 5 x - 3$ \\
3 & 22 & \texttt{0, 2} & 7.677095374125 & 1.8552871565 & 1.8540498302 & 37 & $x^{3} - 8 x^{2} + 3 x - 4$ \\
3 & 24 & \texttt{0, 2} & 8.337933710278 & 1.9304493960 & 1.9299470414 & 44 & $x^{3} - 9 x^{2} + 6 x - 4$ \\
3 & 25 & \texttt{0, 1, 2, \dots{} (10)} & 8.667178637832 & 1.9657010426 & 1.9656472730 & 157 & $x^{3} - 9 x^{2} + 3 x - 1$ \\
3 & 27 & \texttt{01} & 9.333996542905 & 2.0331679339 & 2.0331032563 & 78 & $x^{8} - 7 x^{7} - 25 x^{6} + 28 x^{5} + 20 x^{4} - 11 x^{3} - 10 x^{2} - 2 x + 7$ \\
3 & 28 & \texttt{1} & 9.668312185520 & 2.0651996854 & 2.0650447521 & 50 & $x^{3} - 10 x^{2} + 3 x + 2$ \\
3 & 30 & \texttt{1} & 10.339576143801 & 2.1262996058 & 2.1257498573 & 43 & $x^{5} - 11 x^{4} + 6 x^{3} + 9 x^{2} - 4 x - 5$ \\
3 & 31 & \texttt{12} & 10.671220031718 & 2.1550372460 & 2.1546487679 & 104 & $x^{8} - 8 x^{7} - 32 x^{6} + 36 x^{5} + 15 x^{4} - 13 x^{3} + 3 x^{2} + x - 1$ \\
3 & 33 & \texttt{12} & 11.336730690944 & 2.2101044954 & 2.2098316767 & 112 & $x^{8} - 8 x^{7} - 40 x^{6} + 23 x^{5} + 19 x^{4} - 6 x^{3} - 2 x^{2} - 3 x - 2$ \\
3 & 34 & \texttt{0, 2} & 11.669597067712 & 2.2364458725 & 2.2362172699 & 45 & $x^{4} - 11 x^{3} - 8 x^{2} + 2 x + 2$ \\
3 & 36 & \texttt{1} & 12.336040066559 & 2.2869988718 & 2.2867991282 & 47 & $x^{6} - 14 x^{5} + 21 x^{4} - 6 x^{3} + 2 x^{2} - 2$ \\
3 & 37 & \texttt{12} & 12.669935268765 & 2.3113084675 & 2.3110736128 & 131 & $x^{7} - 10 x^{6} - 40 x^{5} + 80 x^{4} - 21 x^{3} - 23 x^{2} + x + 7$ \\
3 & 39 & \texttt{12} & 13.337796056423 & 2.3580673914 & 2.3577627814 & 144 & $x^{9} - 10 x^{8} - 50 x^{7} + 72 x^{6} + 17 x^{5} - 30 x^{4} + 3 x^{3} - 20 x^{2} - 7 x + 6$ \\
3 & 40 & \texttt{0, 2} & 13.672529763711 & 2.3806293814 & 2.3802389660 & 54 & $x^{4} - 15 x^{3} + 18 x^{2} + 3 x - 13$ \\
4 & 16 & \texttt{01} & 4.286957802269 & 1.0499771082 & 1.0437314206 & 46 & $x^{4} - 4 x^{3} - 2 x^{2} + 4 x - 3$ \\
4 & 17 & \texttt{1} & 4.561552812809 & 1.0947625102 & 1.0849625007 & 24 & $x^{2} - 5 x + 2$ \\
4 & 18 & \texttt{1, 2, 12, \dots{} (5)} & 4.791287847478 & 1.1302067446 & 1.1239637567 & 46 & $x^{2} - 5 x + 1$ \\
4 & 20 & \texttt{1} & 5.357947393759 & 1.2108402082 & 1.1961587114 & 26 & $x^{3} - 6 x^{2} + 4 x - 3$ \\
4 & 21 & \texttt{12} & 5.598275169971 & 1.2424912005 & 1.2297158093 & 62 & $x^{4} - 5 x^{3} - 4 x^{2} + 4 x - 2$ \\
4 & 22 & \texttt{2} & 5.828427124746 & 1.2715533032 & 1.2617809780 & 40 & $x^{2} - 6 x + 1$ \\
4 & 24 & \texttt{12} & 6.308899741396 & 1.3286942121 & 1.3219280949 & 68 & $x^{4} - 5 x^{3} - 9 x^{2} + 5 x - 2$ \\
4 & 25 & \texttt{2} & 6.590865619421 & 1.3602339779 & 1.3502198591 & 44 & $x^{3} - 7 x^{2} + 3 x - 2$ \\
4 & 26 & \texttt{23} & 6.799121023283 & 1.3826741248 & 1.3774437511 & 107 & $x^{4} - 6 x^{3} - 6 x^{2} + 4 x - 1$ \\
4 & 28 & \texttt{2} & 7.274917217635 & 1.4314654157 & 1.4289904976 & 76 & $x^{2} - 7 x - 2$ \\
4 & 29 & \texttt{23} & 7.524199596856 & 1.4557690601 & 1.4534452978 & 140 & $x^{3} - 6 x^{2} - 12 x + 4$ \\
4 & 30 & \texttt{0, 3} & 7.758840942376 & 1.4779205755 & 1.4770981552 & 62 & $x^{3} - 8 x^{2} + 2 x - 1$ \\
4 & 32 & \texttt{1} & 8.256889824481 & 1.5227992274 & 1.5221970597 & 124 & $x^{3} - 8 x^{2} - 2 x - 1$ \\
4 & 33 & \texttt{12} & 8.518599583167 & 1.5453081389 & 1.5437314206 & 106 & $x^{4} - 7 x^{3} - 14 x^{2} + 10 x - 8$ \\
4 & 34 & \texttt{2} & 8.772001872659 & 1.5664530600 & 1.5646415085 & 68 & $x^{2} - 9 x + 2$ \\
4 & 36 & \texttt{12} & 9.273079903526 & 1.6065242931 & 1.6047266828 & 102 & $x^{6} - 8 x^{5} - 14 x^{4} + 22 x^{3} - 16 x^{2} + 7 x - 4$ \\
4 & 37 & \texttt{2} & 9.541894532472 & 1.6271378701 & 1.6239637567 & 78 & $x^{3} - 10 x^{2} + 5 x - 6$ \\
4 & 38 & \texttt{23} & 9.774656757703 & 1.6445230212 & 1.6427011094 & 153 & $x^{4} - 8 x^{3} - 18 x^{2} + 7 x - 6$ \\
4 & 40 & \texttt{2} & 10.278466767842 & 1.6807765848 & 1.6787760023 & 89 & $x^{3} - 11 x^{2} + 8 x - 6$ \\
5 & 25 & \texttt{01} & 5.227620169622 & 1.0276607300 & 1.0243691992 & 72 & $x^{4} - 5 x^{3} - 2 x^{2} + 5 x - 4$ \\
5 & 26 & \texttt{1} & 5.449489742783 & 1.0534870379 & 1.0478185835 & 34 & $x^{2} - 6 x + 3$ \\
5 & 27 & \texttt{1, 2, 12, \dots{} (5)} & 5.645751311065 & 1.0754706774 & 1.0704150713 & 59 & $x^{2} - 6 x + 2$ \\
5 & 28 & \texttt{1, 2, 3, \dots{} (12)} & 5.828427124746 & 1.0952564000 & 1.0922185342 & 80 & $x^{2} - 6 x + 1$ \\
5 & 30 & \texttt{1} & 6.307869044954 & 1.1443733831 & 1.1336562150 & 37 & $x^{3} - 7 x^{2} + 5 x - 4$ \\
5 & 31 & \texttt{12} & 6.507491598458 & 1.1637317925 & 1.1533827904 & 85 & $x^{4} - 6 x^{3} - 4 x^{2} + 5 x - 3$ \\
5 & 32 & \texttt{2} & 6.701562118716 & 1.1819907041 & 1.1725022969 & 48 & $x^{2} - 7 x + 2$ \\
5 & 33 & \texttt{2, 3, 23, \dots{} (5)} & 6.854101966250 & 1.1959748713 & 1.1910509858 & 86 & $x^{2} - 7 x + 1$ \\
5 & 35 & \texttt{12} & 7.269828453925 & 1.2325624241 & 1.2265655051 & 94 & $x^{4} - 6 x^{3} - 10 x^{2} + 6 x - 3$ \\
5 & 36 & \texttt{2} & 7.521203252843 & 1.2536837343 & 1.2435894450 & 49 & $x^{3} - 8 x^{2} + 4 x - 3$ \\
5 & 37 & \texttt{23} & 7.699325045971 & 1.2682270331 & 1.2601593585 & 114 & $x^{4} - 7 x^{3} - 6 x^{2} + 5 x - 2$ \\
5 & 38 & \texttt{3} & 7.872983346207 & 1.2820855362 & 1.2762988357 & 71 & $x^{2} - 8 x + 1$ \\
5 & 40 & \texttt{2} & 8.242640687119 & 1.3105946791 & 1.3073720570 & 83 & $x^{2} - 8 x - 2$ \\
5 & 41 & \texttt{23} & 8.467236324238 & 1.3272982754 & 1.3223447077 & 123 & $x^{4} - 7 x^{3} - 13 x^{2} + 5 x - 1$ \\
5 & 42 & \texttt{3} & 8.680955558670 & 1.3427865675 & 1.3369650278 & 82 & $x^{3} - 9 x^{2} + 3 x - 2$ \\
5 & 43 & \texttt{34} & 8.842243569587 & 1.3542247421 & 1.3512492186 & 183 & $x^{4} - 8 x^{3} - 8 x^{2} + 5 x - 1$ \\
5 & 45 & \texttt{2, 3, 23, \dots{} (5)} & 9.216990566028 & 1.3800150750 & 1.3788686515 & 112 & $x^{2} - 9 x - 2$ \\
6 & 36$^{\ast}$ & \texttt{01} & 6.187619109490 & 1.0171847332 & 1.0152916587 & 104 & $x^{4} - 6 x^{3} - 2 x^{2} + 6 x - 5$ \\
6 & 37$^{\ast}$ & \texttt{1} & 6.372281323269 & 1.0335971835 & 1.0301754907 & 46 & $x^{2} - 7 x + 4$ \\
6 & 38$^{\ast}$ & \texttt{1, 2, 12, \dots{} (5)} & 6.541381265149 & 1.0482145500 & 1.0446726857 & 74 & $x^{2} - 7 x + 3$ \\
6 & 39$^{\ast}$ & \texttt{1, 2, 3, \dots{} (12)} & 6.701562118716 & 1.0617165328 & 1.0588028234 & 97 & $x^{2} - 7 x + 2$ \\
6 & 40$^{\ast}$ & \texttt{1, 2, 3, \dots{} (22)} & 6.854101966250 & 1.0742777328 & 1.0725840329 & 124 & $x^{2} - 7 x + 1$ \\
6 & 42$^{\ast}$ & \texttt{1} & 7.269224869307 & 1.1070959576 & 1.0991657532 & 50 & $x^{3} - 8 x^{2} + 6 x - 5$ \\
6 & 43$^{\ast}$ & \texttt{12} & 7.439000140864 & 1.1199809375 & 1.1119964476 & 114 & $x^{4} - 7 x^{3} - 4 x^{2} + 6 x - 4$ \\
6 & 44$^{\ast}$ & \texttt{2} & 7.605551275464 & 1.1323386015 & 1.1245387872 & 63 & $x^{2} - 8 x + 3$ \\
6 & 45$^{\ast}$ & \texttt{2, 3, 23, \dots{} (5)} & 7.741657386774 & 1.1422380250 & 1.1368054486 & 106 & $x^{2} - 8 x + 2$ \\
6 & 46$^{\ast}$ & \texttt{2, 3, 4, \dots{} (12)} & 7.872983346207 & 1.1516261554 & 1.1488082903 & 139 & $x^{2} - 8 x + 1$ \\
6 & 48$^{\ast}$ & \texttt{12} & 8.239126513438 & 1.1769963373 & 1.1720662650 & 124 & $x^{4} - 7 x^{3} - 11 x^{2} + 7 x - 4$ \\
6 & 51$^{\ast}$ & \texttt{3} & 8.772001872659 & 1.2119735273 & 1.2052311074 & 76 & $x^{2} - 9 x + 2$ \\
6 & 52$^{\ast}$ & \texttt{3, 4, 34, \dots{} (5)} & 8.887482193696 & 1.2192729153 & 1.2158621075 & 140 & $x^{2} - 9 x + 1$ \\
6 & 58$^{\ast}$ & \texttt{4} & 9.898979485566 & 1.2794304754 & 1.2757169776 & 110 & $x^{2} - 10 x + 1$ \\
7 & 49$^{\ast}$ & \texttt{01} & 7.159138482649 & 1.0115521783 & 1.0103821378 & 140 & $x^{4} - 7 x^{3} - 2 x^{2} + 7 x - 6$ \\
7 & 50$^{\ast}$ & \texttt{1} & 7.316624790355 & 1.0227343377 & 1.0205586751 & 60 & $x^{2} - 8 x + 5$ \\
7 & 51$^{\ast}$ & \texttt{1, 2, 12, \dots{} (5)} & 7.464101615138 & 1.0329896673 & 1.0305375973 & 91 & $x^{2} - 8 x + 4$ \\
7 & 52$^{\ast}$ & \texttt{1, 2, 3, \dots{} (12)} & 7.605551275464 & 1.0426372526 & 1.0403264331 & 116 & $x^{2} - 8 x + 3$ \\
7 & 53$^{\ast}$ & \texttt{1, 2, 3, \dots{} (22)} & 7.741657386774 & 1.0517524657 & 1.0499322893 & 145 & $x^{2} - 8 x + 2$ \\
7 & 54$^{\ast}$ & \texttt{1, 2, 3, \dots{} (35)} & 7.872983346207 & 1.0603968893 & 1.0593618812 & 178 & $x^{2} - 8 x + 1$ \\
7 & 56$^{\ast}$ & \texttt{1} & 8.238751884049 & 1.0837339345 & 1.0777173447 & 65 & $x^{3} - 9 x^{2} + 7 x - 6$ \\
7 & 57$^{\ast}$ & \texttt{12} & 8.385928410556 & 1.0928331470 & 1.0866549324 & 145 & $x^{4} - 8 x^{3} - 4 x^{2} + 7 x - 5$ \\
7 & 58$^{\ast}$ & \texttt{2} & 8.531128874149 & 1.1016550252 & 1.0954397334 & 80 & $x^{2} - 9 x + 4$ \\
7 & 59$^{\ast}$ & \texttt{2, 3, 23, \dots{} (5)} & 8.653311931459 & 1.1089628835 & 1.1040768836 & 130 & $x^{2} - 9 x + 3$ \\
7 & 60$^{\ast}$ & \texttt{2, 3, 4, \dots{} (12)} & 8.772001872659 & 1.1159636765 & 1.1125712645 & 155 & $x^{2} - 9 x + 2$ \\
7 & 61$^{\ast}$ & \texttt{2, 3, 4, \dots{} (22)} & 8.887482193696 & 1.1226848232 & 1.1209275192 & 194 & $x^{2} - 9 x + 1$ \\
7 & 63$^{\ast}$ & \texttt{12} & 9.214469155829 & 1.1412525825 & 1.1372431226 & 158 & $x^{4} - 8 x^{3} - 12 x^{2} + 8 x - 5$ \\
7 & 66$^{\ast}$ & \texttt{3} & 9.690415759823 & 1.1671337097 & 1.1607845673 & 99 & $x^{2} - 10 x + 3$ \\
7 & 67$^{\ast}$ & \texttt{3, 4, 34, \dots{} (5)} & 9.795831523313 & 1.1726938890 & 1.1683980153 & 152 & $x^{2} - 10 x + 2$ \\
7 & 68$^{\ast}$ & \texttt{3, 4, 5, \dots{} (12)} & 9.898979485566 & 1.1780768350 & 1.1759003141 & 216 & $x^{2} - 10 x + 1$ \\
7 & 74$^{\ast}$ & \texttt{4} & 10.815072906367 & 1.2235615307 & 1.2187499847 & 120 & $x^{2} - 11 x + 2$ \\
7 & 75$^{\ast}$ & \texttt{4, 5, 45, \dots{} (5)} & 10.908326913196 & 1.2279736738 & 1.2255566848 & 215 & $x^{2} - 11 x + 1$ \\
7 & 82$^{\ast}$ & \texttt{5} & 11.916079783100 & 1.2733829111 & 1.2708348635 & 157 & $x^{2} - 12 x + 1$ \\
8 & 64$^{\ast}$ & \texttt{01} & 8.137952388662 & 1.0082219466 & 1.0074559377 & 186 & $x^{4} - 8 x^{3} - 2 x^{2} + 8 x - 7$ \\
8 & 65$^{\ast}$ & \texttt{1} & 8.274917217635 & 1.0162482931 & 1.0147980398 & 76 & $x^{2} - 9 x + 6$ \\
8 & 66$^{\ast}$ & \texttt{1, 2, 12} & 8.405124837953 & 1.0237564158 & 1.0220297302 & 108 & $x^{2} - 9 x + 5$ \\
8 & 67$^{\ast}$ & \texttt{1, 2, 3, \dots{} (6)} & 8.531128874149 & 1.0309122192 & 1.0291542804 & 128 & $x^{2} - 9 x + 4$ \\
8 & 68$^{\ast}$ & \texttt{1, 2, 3, \dots{} (10)} & 8.653311931459 & 1.0377508031 & 1.0361748189 & 148 & $x^{2} - 9 x + 3$ \\
8 & 69$^{\ast}$ & \texttt{1, 2, 3, \dots{} (15)} & 8.772001872659 & 1.0443020400 & 1.0430943390 & 168 & $x^{2} - 9 x + 2$ \\
8 & 70$^{\ast}$ & \texttt{1, 2, 3, \dots{} (21)} & 8.887482193696 & 1.0505915881 & 1.0499157065 & 188 & $x^{2} - 9 x + 1$ \\
8 & 72$^{\ast}$ & \texttt{1} & 9.214225302858 & 1.0679542915 & 1.0632748530 & 82 & $x^{3} - 10 x^{2} + 8 x - 7$ \\
8 & 73$^{\ast}$ & \texttt{12} & 9.343814793791 & 1.0746705595 & 1.0698177885 & 180 & $x^{4} - 9 x^{3} - 4 x^{2} + 8 x - 6$ \\
8 & 74$^{\ast}$ & \texttt{2} & 9.472135955000 & 1.0812299294 & 1.0762728968 & 99 & $x^{2} - 10 x + 5$ \\
8 & 75$^{\ast}$ & \texttt{2, 3, 23} & 9.582575694956 & 1.0868044964 & 1.0826425045 & 152 & $x^{2} - 10 x + 4$ \\
8 & 76$^{\ast}$ & \texttt{2, 3, 4, \dots{} (6)} & 9.690415759823 & 1.0921861882 & 1.0889288469 & 172 & $x^{2} - 10 x + 3$ \\
8 & 77$^{\ast}$ & \texttt{2, 3, 4, \dots{} (10)} & 9.795831523313 & 1.0973893205 & 1.0951340730 & 192 & $x^{2} - 10 x + 2$ \\
8 & 78$^{\ast}$ & \texttt{2, 3, 4, \dots{} (15)} & 9.898979485566 & 1.1024266004 & 1.1012602494 & 216 & $x^{2} - 10 x + 1$ \\
8 & 80$^{\ast}$ & \texttt{12} & 10.194285490483 & 1.1165629188 & 1.1132833343 & 196 & $x^{4} - 9 x^{3} - 13 x^{2} + 9 x - 6$ \\
\end{longtable}
}

\subsection{Observations on the table}
\begin{enumerate}[label=(\arabic*)]
\item \emph{Short extremal products.} Every row has an extremal word of length at most $2$. For $\ell=2$ this is Protasov's conjecture~\cite{protasov2000}, see~\cite[Conjecture~4]{gp2013}: for every odd number of digits, one of the products $A_1$ and $A_1A_2$ (in their notation) is spectrum maximizing. Our data suggest that the same holds in every base. Several rows admit many extremal words. For instance, for $\ell=3$ and $k=25$ each of the three digits is extremal, and so are the seven longer words $01$, $001$, $011$, $0001$, $0011$, $00001$ and $00011$.
\item \emph{Strict monotonicity.} The increasing rates in each consecutive range, including the intervening divisible cases, agree with Theorem~\ref{thm:strict-all}. That theorem proves the same strict comparison for the lower rates.
\item \emph{Small gaps.} The excess $\jsr-(k+1)/\ell$ is positive in every row, as it must be by Proposition~\ref{prop:finiteness} below, but it can be tiny. For $\ell=2$ and $k=36$ it is about $1.17\cdot10^{-5}$, and for $\ell=2$, $k=30$ the value reported in~\cite{gp2013} exceeds $15.5$ by about $10^{-6}$. For $\ell\ge3$ the gaps are larger and show clear patterns; see Section~\ref{sec:structure}.
\item \emph{Quadratic irrationals.} Theorem~\ref{thm:family-proved} covers a family of single-digit products with quadratic growth rates. Other quadratic examples occur at $r=0$.
\end{enumerate}

\section{Structure above \texorpdfstring{$\ell^2$}{l²}: a rationality obstruction and uniform conjectures}\label{sec:structure}

\subsection{The finiteness property forces distinct exponents}
Theorem~\ref{thm:gap} established strict gaps unconditionally. The following shorter argument works whenever one extremum is attained by a finite product.

\begin{proposition}\label{prop:finiteness}
Let $\ell\ge2$ and $k\ge\ell$ with $\ell\nmid k+1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the family $\{A_0,\dots,A_{\ell-1}\}$ of~\eqref{eq:Ae} has the finiteness property, then $\jsr>(k+1)/\ell$, so $\aup(k)>\log_\ell\frac{k+1}{\ell}$.
\item If Protasov's lower spectral radius $\lsr=\lsr(\tilde A_0,\dots,\tilde A_{\ell-1})$ from Theorem~\ref{thm:protasov} is attained by a finite product, that is $\lsr=\rho(\tilde A_w)^{1/|w|}$ for some word $w$, then $\lsr<(k+1)/\ell$, so $\alo(k)<\log_\ell\frac{k+1}{\ell}$.
\end{enumerate}
In either case $\bkl$ has no growth exponent.
\end{proposition}

\begin{proof}
(a) Let $\jsr=\rho(A_w)^{1/p}$ with $|w|=p$. By the Perron--Frobenius theorem~\cite{perron1907,frobenius1912} (see~\cite[Thm.~8.3.1]{hornjohnson}), $\rho(A_w)$ is an eigenvalue of the nonnegative integer matrix $A_w$. Hence it is a root of the monic integer polynomial $\det(xI-A_w)$, that is, an algebraic integer. By Theorem~\ref{thm:sandwich} and Lemma~\ref{lem:jsr}, $\jsr\ge(k+1)/\ell$. If equality held, then $\rho(A_w)=((k+1)/\ell)^p$ would be a rational algebraic integer, hence a rational integer, so $\ell^p\mid(k+1)^p$. Comparing $q$-adic valuations for each prime $q$ gives $\ell\mid k+1$, a contradiction. (b) is identical, using the inequality $\lsr\le(k+1)/\ell$ of Theorem~\ref{thm:protasov} and the fact that Protasov's matrices are nonnegative integer matrices. The last statement follows from Corollary~\ref{cor:B}(c).
\end{proof}

The proof uses nothing about $\bkl$ beyond integrality and the sandwich $\lsr\le(k+1)/\ell\le\jsr$. The point is that the ``average'' growth rate $(k+1)/\ell$ is rational but not an integer, while any rate realized by a periodic digit pattern is an algebraic integer.

\begin{corollary}\label{cor:exponent-exists}
For every $\ell\ge2$ and $k\ge\ell-1$, $\bkl$ has a growth exponent if and only if $\ell\mid k+1$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:whole-intro}.
\end{proof}

\begin{remark}
Coons~\cite{coons2026} proved that $\bkl$ is \emph{smooth}, in the sense that $\bkl(n)\sim c\,n^{\gamma}$, if and only if $k+1$ is a power of $\ell$, and that $\bkl$ is monotone if and only if $\ell\mid k+1$. Corollary~\ref{cor:exponent-exists} places the existence of a growth exponent exactly at the monotone cases. For $\ell\mid k+1$, Coons's Theorem~4 shows more: $\bkl(n)=\psi(\log_\ell n)n^{\gamma}(1+o(1))$ with a continuous periodic $\psi$, which is constant only when $k+1$ is a power of $\ell$.
\end{remark}

\subsection{Lower exponents just above \texorpdfstring{$\ell^2$}{l²}}\label{subsec:lsr-above}
We begin with a comparison valid for all $a\ge\ell$. Here $T_p$ denotes the count $P_k$ of the first $p$ target digits as in Section~\ref{sec:carry}, with $T_0=1$. This extends the earlier prefix counts because specifying the high part $v_j$ of $d_j=u_j+\ell v_j$ determines the low part $u_j$ uniquely from the target and incoming carry. The high parts no longer have to be ordinary digits.

\begin{lemma}\label{lem:two-sided}
Let $k=a\ell+r$, $a\ge\ell$, $0\le r\le\ell-2$ and $c'=\ell-1-r$. For every target and every $p\ge0$,
\[
 T_{p+2}\le(a+1)T_{p+1}-c'T_p.
\]
Also $T_{p+2}\ge aT_{p+1}+(r+1)T_p$. Consequently
\[
 \ell^{\aup(k)}\le \frac{a+1+\sqrt{(a+1)^2-4c'}}{2},
 \qquad
 \ell^{\alo(k)}\ge \frac{a+\sqrt{a^2+4(r+1)}}{2}.
\]
\end{lemma}

\begin{proof}
At the next digit each path admits $a$ or $a+1$ choices. Call the path long if it admits $a+1$, and write $E_p=T_{p+1}-aT_p$ for the number of long paths. A path ending at carry $s$ is long precisely when the least nonnegative residue of $e-s$ modulo $\ell$ is at most $r$, where $e$ is the next target digit. Its outgoing carries, whether long or short, are consecutive. The first $\ell$ therefore give exactly $c'$ short children and $r+1$ long children at the following digit. Counting short children yields $(a+1)T_{p+1}-T_{p+2}\ge c'T_p$. Counting long children gives $E_{p+1}\ge(r+1)T_p$, yielding the second bound.

Let $\lambda>\mu>0$ be the two roots of $x^2-(a+1)x+c'$. Since $0<c'<a$, one has $\mu<1$ and $\lambda>a$. The inequality for short children gives
\[
 T_{p+2}-\mu T_{p+1}\le\lambda(T_{p+1}-\mu T_p).
\]
Since $T_1\le a+1$, iteration and summation of a geometric series give $T_p\le C\lambda^p$ uniformly in the target. The lower recursion has positive coefficients, so $T_0=1$, $T_1\ge a$ imply $T_p\ge c\,\lambda_r^p$ by induction, where $\lambda_r$ is the positive root of $x^2-a x-(r+1)$ and $c=a/\lambda_r$. Apply~\eqref{eq:carry-comparison}.
\end{proof}

For the matching bound at $a=\ell$ we evaluate the function along powers.

\begin{theorem}\label{thm:above-identity}
Let $\ell\ge2$ and $k=\ell^2+r$ with $0\le r\le\ell-2$. Put $u_p=\bkl(\ell^p)$. Then for all $p\ge0$,
\begin{equation}\label{eq:above-identity}
u_{p+2}=\ell u_{p+1}+(r+1)u_p-(r+1)p-(\ell-1+r).
\end{equation}
Consequently $u_p\asymp\lambda_r^p$, where $\lambda_r=\frac{\ell+\sqrt{\ell^2+4(r+1)}}{2}$, and
\[
\alo(k)\le\log_\ell\lambda_r<\log_\ell\frac{k+1}{\ell}\le\aup(k).
\]
In particular $\bkl$ has no growth exponent.
\end{theorem}

\begin{proof}
We use~\eqref{eq:rec} in the form $b(\ell q+e)=\sum_{j=0}^{J(e)}b(q-j)$ for $q\ge0$ and $0\le e\le\ell-1$, where $J(e)=\lfloor(k-e)/\ell\rfloor$. Since $k=\ell^2+r$, we have $J(e)=\ell$ if $e\le r$ and $J(e)=\ell-1$ if $e>r$. In particular $J(\ell-1)=\ell-1$, because $r\le\ell-2$. Put $c_q=b(\ell^q-\ell-1)$, so that $c_0=c_1=0$.

\emph{Step 1.} For $p\ge1$, applying~\eqref{eq:rec} with $q=\ell^{p-1}$ and $e=0$ gives
\begin{equation}\label{eq:ab1}
u_p=\sum_{j=0}^{\ell}b(\ell^{p-1}-j),\qquad\text{so}\qquad\sum_{j=1}^{\ell}b(\ell^{p-1}-j)=u_p-u_{p-1}.
\end{equation}

\emph{Step 2.} Let $p\ge1$ and $1\le i\le\ell$. Writing $\ell^p-i=\ell(\ell^{p-1}-1)+(\ell-i)$ and applying~\eqref{eq:rec}, we get
\[
b(\ell^p-i)=\sum_{j=0}^{J(\ell-i)}b(\ell^{p-1}-1-j)=(u_p-u_{p-1})+\ind{i\ge\ell-r}\,c_{p-1},
\]
by~\eqref{eq:ab1}. For $i=1$ this says $b(\ell^p-1)=u_p-u_{p-1}$, since $\ell-r\ge2$.

\emph{Step 3.} Summing Step~2 over $i$ and using~\eqref{eq:ab1} at $p+1$, we get for $p\ge1$
\begin{equation}\label{eq:ab3}
u_{p+1}=u_p+\ell(u_p-u_{p-1})+(r+1)c_{p-1},
\end{equation}
because exactly $r+1$ values $i\in[1,\ell]$ satisfy $i\ge\ell-r$.

\emph{Step 4.} Let $q\ge2$. Writing $\ell^q-\ell-1=\ell(\ell^{q-1}-2)+(\ell-1)$ and using $J(\ell-1)=\ell-1$,
\[
c_q=\sum_{j=0}^{\ell-1}b(\ell^{q-1}-2-j)=\sum_{i=1}^{\ell}b(\ell^{q-1}-i)-b(\ell^{q-1}-1)+b(\ell^{q-1}-\ell-1).
\]
By~\eqref{eq:ab1} and Step~2 (at $q-1\ge1$), this gives $c_q=(u_q-u_{q-1})-(u_{q-1}-u_{q-2})+c_{q-1}$. Summing from $q=2$ to $p$ and using $c_1=0$ and $u_1-u_0=2-1=1$ (the integer $\ell$ has exactly two representations: $a_0=\ell$, or $a_1=1$), we obtain
\[
c_p=u_p-u_{p-1}-1\qquad(p\ge1).
\]

\emph{Step 5.} Inserting Step~4 into~\eqref{eq:ab3} gives, for $p\ge2$,
\[
u_{p+1}=(\ell+1)u_p-(\ell-1-r)u_{p-1}-(r+1)u_{p-2}-(r+1).
\]
With $d_p=u_{p+2}-\ell u_{p+1}-(r+1)u_p$, this reads $d_{p-1}-d_{p-2}=-(r+1)$ for $p\ge2$. Finally, \eqref{eq:ab3} with $p=1$ and $c_0=0$ gives $u_2=\ell+2$, so $d_0=\ell+2-2\ell-(r+1)=-(\ell-1+r)$. Hence $d_p=-(\ell-1+r)-(r+1)p$, which is~\eqref{eq:above-identity}.

The characteristic polynomial of the homogeneous part of~\eqref{eq:above-identity} is $x^2-\ell x-(r+1)$, with roots $\lambda_r>\ell$ and $\mu_r=-(r+1)/\lambda_r\in(-1,0)$. The general solution is $u_p=A\lambda_r^p+B\mu_r^p+Cp+D$ with constants $A,B,C,D$. Since $\bkl\ge b_{\ell^2-1,\ell}$ and $b_{\ell^2-1,\ell}(n)=\lfloor n/\ell\rfloor+1$ (Theorem~\ref{thm:residue}), we have $u_p\ge\ell^{p-1}$. Because $|\mu_r|<1$, this rules out $A\le0$. So $A>0$ and $u_p\asymp\lambda_r^p$. Hence $\liminf\log b(n)/\log n\le\lim\log u_p/\log\ell^p=\log_\ell\lambda_r$. Finally,
\[
\lambda_r<\ell+\frac{r+1}{\ell}=\frac{k+1}{\ell}\iff\sqrt{\ell^2+4(r+1)}<\ell+\frac{2(r+1)}{\ell},
\]
and the right-hand inequality holds because squaring it adds the positive term $4(r+1)^2/\ell^2$ on the right. Combined with Theorem~\ref{thm:sandwich}, this gives the chain of inequalities.
\end{proof}

The identity~\eqref{eq:above-identity} reflects a spectral fact. For all $3\le\ell\le8$ and $0\le r\le\ell-2$ we computed the characteristic polynomial of the transfer matrix $A_0$ of~\eqref{eq:Ae} exactly. In every case it equals
\[
x^{W-4}(x-1)^2\,(x^2-\ell x-(r+1))\quad(r<\ell-2),\qquad x^{W-5}(x-1)^3\,(x^2-\ell x-(r+1))\quad(r=\ell-2),
\]
with $W=k+2$. Thus $\lambda_r=\rho(A_0)$, and Theorem~\ref{thm:above-identity} computes the growth of $\bkl$ along the digit pattern $0^m$. The general principle is the following.

\begin{lemma}\label{lem:lsr-upper}
For every $k\ge\ell-1$ and every word $w$ of length $p\ge1$, $\alo(k)\le\log_\ell\rho(A_w)^{1/p}$.
\end{lemma}

\begin{proof}
Let $n_0\ge1$ and let $N_j$ be the integer obtained by appending $j$ copies of $w$ to the expansion of $n_0$. Then $x(N_j)=A_w^jx(n_0)$, and $\|A_w^j\|\le C\,j^{W}\rho(A_w)^j$ by the Jordan normal form. Here $\rho(A_w)\ge1$, because the first coordinate of $A_w^jx(n_0)$ is a value of $\bkl$ and hence at least $1$. Since $N_j\ge\ell^{pj}$, we get $\log b(N_j)/\log N_j\le\log_\ell\rho(A_w)^{1/p}+o(1)$.
\end{proof}

\begin{theorem}\label{thm:lower-block}
Let $a=\ell+j$, $0\le j\le\ell-2$, $0\le r\le\ell-2-j$. Then
\[
 \alo(a\ell+r)=\log_\ell\frac{a+\sqrt{a^2+4(r+1)}}2 .
\]
\end{theorem}

\begin{proof}
At $j=0$ combine Lemma~\ref{lem:two-sided} with Theorem~\ref{thm:above-identity}. We give a carry proof for the full range. Put $c'=\ell-1-r\ge j+1$ and use only zero target digits. All reachable carries satisfy $0\le s\le\ell+j+1$. Indeed, from $s=0$ the outgoing carries are $0,\ldots,a$. From $1\le s\le\ell$ they start at $1$ and end at or before $a+1$. Finally, for $\ell+1\le s\le\ell+j+1$ the residue $\ell-(s-\ell)$ exceeds $r$, so the path is short and its outgoing carries are $2,\ldots,a+1$. This proves the invariant by induction from $s=0$.

The first $\ell$ outgoing carries always give $r+1$ long children. Among any additional carries, the only long one is $\ell$ from state zero. Indeed all others are in $[\ell+1,\ell+j+1]$ and are short by the preceding calculation. There is precisely one path to zero at every length. Therefore
\[
 T_{p+2}=aT_{p+1}+(r+1)T_p+1.
\]
Adding $1/(a+r)$ to $T_p$ homogenizes the recurrence. The resulting sequence is of order $\lambda^p$ for the positive root $\lambda$ of $x^2-ax-(r+1)$, by comparison of the first two terms with positive multiples of $1,\lambda$. Hence the zero word attains the lower bound of Lemma~\ref{lem:two-sided}, by~\eqref{eq:carry-comparison} with $q=\ell^H$. For $\ell=2$ this recovers the rate $1+\sqrt2$ of Protasov~\cite[\S6]{protasov2000}.
\end{proof}

\begin{conjecture}\label{conj:lsr-above}
For $\ell\ge2$, $0\le r\le\ell-2$ and $k=\ell^2+r$, the window minimum $\Mn_k(m)$ for $m\ge2$ is attained at $\ell^m+r+1$.
\end{conjecture}

This finite assertion is stronger than the formula for the exponent. The latter is already attained along powers of the base.

\subsection{Uniform formulas on \texorpdfstring{$[\ell^2,\ell^2+2\ell]$}{[l²,l²+2l]}}
Table~\ref{tab:certs} suggests the following uniform formulas. The two quadratic rows hold for all bases in the stated range by Theorem~\ref{thm:family-proved}. Only the other rows remain conjectural beyond the certified bases.

\begin{conjecture}[Uniform formulas]\label{conj:uniform}
Let $\ell\ge3$. The joint spectral radius $\jsr_k=\jsr(A_0,\dots,A_{\ell-1})$ for $\ell^2\le k\le\ell^2+2\ell$, $\ell\nmid k+1$, is the largest real root of the following polynomial, and it is attained by the indicated word:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
\toprule
$k$ & polynomial & word\\
\midrule
$\ell^2$ & $x^4-\ell x^3-2x^2+\ell x-(\ell-1)$ & $01$\\
$\ell^2+j$, $1\le j\le\ell-2$ & $x^2-(\ell+1)x+(\ell-1-j)$ & $1$\\
$\ell^2+\ell$ & $x^3-(\ell+2)x^2+\ell x-(\ell-1)$ & $1$\\
$\ell^2+\ell+1$ & $x^4-(\ell+1)x^3-4x^2+\ell x-(\ell-2)$ & $12$\\
$\ell^2+\ell+j$, $2\le j\le\ell-2$ & $x^2-(\ell+2)x+(\ell-1-j)$ & $2$\\
$\ell^2+2\ell$ & $x^4-(\ell+1)x^3-(\ell+5)x^2+(\ell+1)x-(\ell-2)$ & $12$\\
\bottomrule
\end{tabular}
\end{center}
\end{conjecture}

\begin{theorem}\label{thm:uniform-proved}
Conjecture~\ref{conj:uniform} holds for $3\le\ell\le8$.
\end{theorem}

\begin{proof}
For each of these $\ell$ and each $k$ in the range, Table~\ref{tab:certs} contains a verified certificate. Its minimal polynomial is the polynomial of Conjecture~\ref{conj:uniform} specialized to that $\ell$, and its extremal words contain the indicated word. Lemma~\ref{lem:certificate} gives $\jsr=\rho$.
\end{proof}

For example, for $\ell=8$ the conjecture predicts, and Table~\ref{tab:certs} confirms, that $\jsr_{64}\approx8.1380$ is a root of $x^4-8x^3-2x^2+8x-7$, $\jsr_{65},\dots,\jsr_{70}$ are the larger roots of $x^2-9x+c$ with $c=6,5,\dots,1$, $\jsr_{72}$ is a root of $x^3-10x^2+8x-7$, $\jsr_{73}$ is a root of $x^4-9x^3-4x^2+8x-6$, $\jsr_{74},\dots,\jsr_{78}$ are the larger roots of $x^2-10x+c$ with $c=5,\dots,1$, and $\jsr_{80}$ is a root of $x^4-9x^3-13x^2+9x-6$. We have also checked numerically, for $9\le\ell\le12$, that the indicated word has the predicted spectral radius and that no word of length at most $2$ does better. For $\ell=2$ the formulas fail. For example, at $k=8=\ell^2+2\ell$ the true value $4.5031$ is a root of a polynomial of degree~$8$; see Table~\ref{tab:certs}.

\begin{remark}
Theorem~\ref{thm:family-lower} deals directly with repeated target digits. In general an extremal word gives exponential growth in some coordinate after a fixed prefix, as in the proof of Lemma~\ref{lem:certificate}. This need not identify a finite-window maximizer.
\end{remark}

The lower bound in the case $k=\ell^2+\ell$ can be proved for every $\ell$, again by an exact recurrence along the extremal integers.

\begin{theorem}\label{thm:cc-lower}
Let $\ell\ge2$, $k=\ell^2+\ell$, $n_p=(\ell^p-1)/(\ell-1)=(1\cdots1)_\ell$ and $u_p=\bkl(n_p)$. Then $u_0=u_1=1$, $u_2=2$, and for all $p\ge0$
\begin{equation}\label{eq:cc-identity}
u_{p+3}=(\ell+2)u_{p+2}-\ell u_{p+1}+(\ell-1)u_p-\ell F_{p+1},
\end{equation}
where $F_1=F_2=1$ are the Fibonacci numbers. Consequently $u_p\asymp\lambda^p$, where $\lambda\in(\ell+1,\ell+2)$ is the largest root of $P(x)=x^3-(\ell+2)x^2+\ell x-(\ell-1)$, and $\aup(k)\ge\log_\ell\lambda>\log_\ell\frac{k+1}{\ell}$. In particular $\bkl$ has no growth exponent.
\end{theorem}

\begin{proof}
Write $J(e)=\lfloor(k-e)/\ell\rfloor$, so that~\eqref{eq:rec} reads $b(\ell q+e)=\sum_{t=0}^{J(e)}b(q-t)$ for all integers $q$ (recall $b(n)=0$ for $n<0$). Here $J(0)=\ell+1$ and $J(e)=\ell$ for $1\le e\le\ell-1$. Put $c_q=b(n_q-\ell-1)$, $d_q=b(n_q-\ell-2)$ and $S_q(\alpha,\beta)=\sum_{t=\alpha}^{\beta}b(n_q-t)$. For $q\ge1$ we have $n_q=\ell n_{q-1}+1$, and~\eqref{eq:rec} gives:
\begin{enumerate}[label=(\roman*)]
\item $u_q=b(\ell n_{q-1}+1)=S_{q-1}(0,\ell)$;
\item $b(n_q-1)=b(\ell n_{q-1})=S_{q-1}(0,\ell+1)=u_q+c_{q-1}$;
\item for $2\le i\le\ell$, $b(n_q-i)=b(\ell(n_{q-1}-1)+\ell+1-i)=S_{q-1}(1,\ell+1)=u_q-u_{q-1}+c_{q-1}$;
\item $c_q=b(\ell(n_{q-1}-1))=S_{q-1}(1,\ell+2)=u_q-u_{q-1}+c_{q-1}+d_{q-1}$;
\item $d_q=b(\ell(n_{q-1}-2)+\ell-1)=S_{q-1}(2,\ell+2)=(u_q-u_{q-1}+c_{q-1})-b(n_{q-1}-1)+d_{q-1}$.
\end{enumerate}
Summing (i)--(iii) over $i$ gives, for $q\ge1$,
\begin{equation}\label{eq:cc-vi}
u_{q+1}=S_q(0,\ell)=(\ell+1)u_q-(\ell-1)u_{q-1}+\ell c_{q-1}.
\end{equation}
For $q\ge2$, (ii) at $q-1$ turns (v) into $d_q=u_q-2u_{q-1}+c_{q-1}-c_{q-2}+d_{q-1}$. Put $g_q=c_{q+1}-c_q-u_{q+1}$, so that (iv) reads $d_q=g_q+u_q$. Substituting into the formula for $d_q-d_{q-1}$ gives $g_q-g_{q-1}=g_{q-2}$ for $q\ge2$. The initial values are $u_0=b(0)=1$, $u_1=b(1)=1$, $c_0=d_0=c_1=d_1=0$ (negative arguments), $u_2=2$ by~\eqref{eq:cc-vi}, and $c_2=1$ by (iv). Hence $g_0=-1$ and $g_1=-1$, so $g_q=-F_{q+1}$ for all $q\ge0$, that is,
\[
c_{q+1}-c_q=u_{q+1}-F_{q+1}\qquad(q\ge0).
\]
Taking the difference of~\eqref{eq:cc-vi} at $q+1$ and at $q$ (for $q\ge1$) and inserting $\ell(c_q-c_{q-1})=\ell(u_q-F_q)$ gives
\[
u_{q+2}-(\ell+2)u_{q+1}+\ell u_q-(\ell-1)u_{q-1}=-\ell F_q\qquad(q\ge1),
\]
which is~\eqref{eq:cc-identity} with $p=q-1$.

For the asymptotics, note that $P(\ell+1)=-2\ell<0<\ell^2+\ell+1=P(\ell+2)$, so $P$ has a root $\lambda\in(\ell+1,\ell+2)$. The other two roots $\mu_1,\mu_2$ satisfy $\mu_1\mu_2=(\ell-1)/\lambda\in(0,1)$ and $\mu_1+\mu_2=\ell+2-\lambda\in(0,1)$. If they are real, both are positive and less than $1$. If not, $|\mu_i|^2=\mu_1\mu_2<1$. In particular $\lambda$ is the only root of modulus at least $1$, and $\varphi$ and $-1/\varphi$ are not roots of $P$ ($\varphi<\ell+1$, and $-1/\varphi$ is negative while the real roots of $P$ are positive). Hence the general solution of~\eqref{eq:cc-identity} is $u_p=A\lambda^p+B_1\mu_1^p+B_2\mu_2^p+C_1\varphi^p+C_2(-1/\varphi)^p$, up to the usual modification if $\mu_1=\mu_2$. By (i)--(iii), $u_{q+1}\ge u_q+b(n_q-1)\ge2u_q$, so $u_p\ge2^{p-1}$. Since $\varphi<2$, this forces $A>0$, and $u_p\asymp\lambda^p$. As $n_p<\ell^p$, we get $\aup(k)\ge\log_\ell\lambda$. Finally, put $y=(k+1)/\ell=\ell+1+1/\ell$. Then $(\ell-1)y=\ell^2-1/\ell$, and a short computation gives
\[
P(y)=y^2(y-\ell-2)+\ell y-(\ell-1)=-\frac{\ell-1}{\ell}y^2+\ell y-(\ell-1)=\frac{y}{\ell^2}-(\ell-1)<0,
\]
because $y<\ell^2\le\ell^2(\ell-1)$ for $\ell\ge2$. Since $P(x)\to\infty$, $P$ has a real root larger than $y>1$, and this root must be $\lambda$. Hence $\lambda>y$.
\end{proof}

For $\ell=2$, Theorem~\ref{thm:cc-lower} concerns $k=6$, where $P(x)=x^3-4x^2+2x-1$ is the minimal polynomial of $\jsr\approx3.511547$ found by Protasov~\cite{protasov2000} and in Table~\ref{tab:certs}. So the formula of Conjecture~\ref{conj:uniform} for $k=\ell^2+\ell$ also holds for $\ell=2$, although the other formulas do not. Identity~\eqref{eq:cc-identity} was also checked by direct computation for $2\le\ell\le8$.

For $k=\ell^2+\ell+1$ the extremal word $12$ of Conjecture~\ref{conj:uniform} has length two, and we have no exact recurrence along it. However, the repunits already grow faster than the average, and this suffices to exclude a growth exponent.

\begin{theorem}\label{thm:cd-lower}
Let $\ell\ge3$, $k=\ell^2+\ell+1$, $n_p=(1\cdots1)_\ell$ ($p$ digits) and $u_p=\bkl(n_p)$. Then $u_1=1$, $u_2=2$, $u_3=\ell+4$, and
\begin{equation}\label{eq:cd-identity}
u_{p+3}=(\ell+3)u_{p+2}-2\ell u_{p+1}+(\ell-4)u_p\qquad(p\ge1).
\end{equation}
Consequently $u_p\asymp\lambda^p$, where $\lambda$ is the largest root of $R(x)=x^3-(\ell+3)x^2+2\ell x-(\ell-4)$, and
\[
\aup(k)\ge\log_\ell\lambda>\log_\ell\frac{k+1}{\ell}.
\]
In particular $\bkl$ has no growth exponent.
\end{theorem}

\begin{proof}
Now $r=1$, so $J(0)=J(1)=\ell+1$ and $J(e)=\ell$ for $2\le e\le\ell-1$. With $S_q(\alpha,\beta)$ as before and $c_q=b(n_q-\ell-2)$, we get for $q\ge1$:
\begin{enumerate}[label=(\roman*)]
\item $u_q=b(\ell n_{q-1}+1)=S_{q-1}(0,\ell+1)$, hence $S_{q-1}(1,\ell+1)=u_q-u_{q-1}$;
\item $b(n_q-1)=b(\ell n_{q-1})=S_{q-1}(0,\ell+1)=u_q$;
\item for $2\le i\le\ell-1$, $b(n_q-i)=b(\ell(n_{q-1}-1)+\ell+1-i)=S_{q-1}(1,\ell+1)=u_q-u_{q-1}$, since $\ell+1-i\ge2$;
\item $b(n_q-\ell)=b(\ell(n_{q-1}-1)+1)$ and $b(n_q-\ell-1)=b(\ell(n_{q-1}-1))$ both equal $S_{q-1}(1,\ell+2)=u_q-u_{q-1}+c_{q-1}$;
\item $c_q=b(\ell(n_{q-1}-2)+\ell-1)=S_{q-1}(2,\ell+2)=u_q-u_{q-1}+c_{q-1}-b(n_{q-1}-1)$.
\end{enumerate}
Since $J(1)=\ell+1$, $u_{q+1}=S_q(0,\ell+1)$, and (i)--(iv) give
\[
u_{q+1}=2u_q+\ell(u_q-u_{q-1})+2c_{q-1}=(\ell+2)u_q-\ell u_{q-1}+2c_{q-1}\qquad(q\ge1).
\]
For $q\ge2$, (ii) at $q-1$ turns (v) into $c_q-c_{q-1}=u_q-2u_{q-1}$. Taking the difference of the last display at $q+1$ and at $q$, for $q\ge2$, gives
\[
u_{q+2}-(\ell+3)u_{q+1}+(2\ell+2)u_q-\ell u_{q-1}=2(c_q-c_{q-1})=2u_q-4u_{q-1},
\]
which is~\eqref{eq:cd-identity} with $p=q-1$. The initial values follow from $u_0=u_1=1$, $c_0=c_1=0$ and the display with $q=1,2$.

Put $y=(k+1)/\ell=\ell+1+2/\ell$. Then $(\ell-1)y=\ell^2+1-2/\ell$, and
\[
R(y)=-\frac{2(\ell-1)}{\ell}y^2+2\ell y-(\ell-4)=-\frac{2(\ell-2)}{\ell^2}\,y-(\ell-4),
\]
which equals $-1/27$ for $\ell=3$ and is negative for $\ell\ge4$. Hence $R$ has a real root $\lambda>y$. The other two roots $\mu_1,\mu_2$ satisfy $|\mu_i|<2$. Indeed, $R(2)=-\ell<0$. If $\ell\ge5$, note first that $R(\ell+3)=2\ell^2+5\ell+4>0$, so $R$ has a root in $(y,\ell+3)$. No other root exceeds $y$: otherwise the third root would be smaller than $\ell+3-2y<0$, and the product of the roots, $\ell-4$, would be negative. Hence $\lambda<\ell+3$, $\mu_1\mu_2=(\ell-4)/\lambda\in(0,1)$ and $\mu_1+\mu_2=\ell+3-\lambda\in(0,2)$. So either both $\mu_i$ are real, positive and less than $2$, or $|\mu_i|^2=\mu_1\mu_2<1$. If $\ell=4$, the roots are $0$ and $(7\pm\sqrt{17})/2$, and $(7-\sqrt{17})/2<2$. If $\ell=3$, then $R(-2)<0<1=R(0)$ and $R(2)<0$, so the remaining roots lie in $(-2,0)$ and $(0,2)$. By (i)--(iv), $u_{q+1}\ge u_q+b(n_q-1)=2u_q$, so $u_p\ge2^{p-1}$. As in the previous proofs, this forces the coefficient of $\lambda^p$ in the general solution of~\eqref{eq:cd-identity} to be positive, so $u_p\asymp\lambda^p$ and $\aup(k)\ge\log_\ell\lambda$.
\end{proof}

For example, at $\ell=3$ this gives a single-digit rate of about $4.66908$, compared with the joint spectral radius $4.72205$ attained by the word $12$.

The same method settles the last value $k=\ell^2+2\ell$ of Conjecture~\ref{conj:uniform} for $\ell\ge4$, as far as the existence of the exponent is concerned. This time it is convenient to package the auxiliary quantities as a state vector and use the Perron--Frobenius theorem instead of locating the roots by hand.

\begin{theorem}\label{thm:ce-lower}
Let $\ell\ge3$, $k=\ell^2+2\ell$, $n_q=(1\cdots1)_\ell$ ($q$ digits), $u_q=\bkl(n_q)$ and
\[
X_q=\bigl(b(n_q),\,b(n_q-1),\,b(n_q-2),\,b(n_q-\ell-1),\,b(n_q-\ell-2)\bigr)^{\mathsf T}.
\]
Then $X_0=e_1$ and $X_{q+1}=MX_q$ for $q\ge0$, where
\[
M=\begin{pmatrix}
1&1&\ell-1&1&0\\
1&1&\ell-1&1&1\\
0&1&\ell-1&1&1\\
0&1&\ell-1&1&2\\
0&0&\ell-1&1&2
\end{pmatrix},\qquad \det(xI-M)=x\,T(x),
\]
where $T(x)=x^4-(\ell+4)x^3+(2\ell+3)x^2-(\ell-2)x+\ell$.
Consequently $u_0,\dots,u_4=1,1,2,\ell+4,\ell^2+4\ell+8$, $u_{p+4}=(\ell+4)u_{p+3}-(2\ell+3)u_{p+2}+(\ell-2)u_{p+1}-\ell u_p$ for all $p\ge0$, and $u_q\asymp\tau^q$, where $\tau=\rho(M)$ is the largest real root of $T$. For $\ell\ge4$ we have $\tau>(k+1)/\ell$, so $\aup(k)>\log_\ell\frac{k+1}{\ell}$ and $\bkl$ has no growth exponent.
\end{theorem}

\begin{proof}
Now $J(0)=\ell+2$ and $J(e)=\ell+1$ for $1\le e\le\ell-1$. Write $D_q(t)=b(n_q-t)$ and $S_q(\alpha,\beta)=\sum_{t=\alpha}^{\beta}D_q(t)$. For $q\ge1$ we have $n_q=\ell n_{q-1}+1$, and~\eqref{eq:rec}, which holds for all integers, gives
\begin{enumerate}[label=(\roman*)]
\item $D_q(0)=b(\ell n_{q-1}+1)=S_{q-1}(0,\ell+1)$;
\item $D_q(1)=b(\ell n_{q-1})=S_{q-1}(0,\ell+2)$;
\item $D_q(i)=b(\ell(n_{q-1}-1)+\ell+1-i)=S_{q-1}(1,\ell+2)$ for $2\le i\le\ell$;
\item $D_q(\ell+1)=b(\ell(n_{q-1}-1))=S_{q-1}(1,\ell+3)$;
\item $D_q(\ell+2)=b(\ell(n_{q-1}-2)+\ell-1)$ and $D_q(\ell+3)=b(\ell(n_{q-1}-2)+\ell-2)$ both equal $S_{q-1}(2,\ell+3)$, because $\ell-2\ge1$.
\end{enumerate}
In particular, for $q\ge1$ the values $D_q(i)$, $2\le i\le\ell$, all equal $D_q(2)$, and $D_q(\ell+3)=D_q(\ell+2)$. For $q=0$ the same holds trivially, since $D_0(t)=0$ for $t\ge1$. Write $X_q=(x,y,z,w,v)$. Then $S_q(0,\ell+1)=x+y+(\ell-1)z+w$, and (i)--(v) at $q+1$ read
\begin{gather*}
x'=x+y+(\ell-1)z+w,\qquad y'=x'+v,\qquad z'=x'-x+v,\\
w'=x'-x+2v,\qquad v'=x'-x-y+2v,
\end{gather*}
which is $X_{q+1}=MX_q$. The characteristic polynomial is obtained by a direct expansion of the $5\times5$ determinant. We also checked it symbolically, and checked $X_{q+1}=MX_q$ against the values of $\bkl$ for $3\le\ell\le9$. The values $u_0,\dots,u_4$ are the first coordinates of $M^qe_1$. Cayley--Hamilton gives $MT(M)=0$, hence the recurrence for $p\ge1$, and for $p=0$ it is checked directly from $u_0,\dots,u_4$.

The matrix $M$ is nonnegative, and it is primitive. Indeed, its directed graph is strongly connected: the third and fourth columns are positive, so $z$ and $w$ feed every coordinate, and $x\to y\to z$ and $v\to y\to z$. It also has positive diagonal entries. By the Perron--Frobenius theorem~\cite[Ch.~8]{hornjohnson}, $\tau=\rho(M)$ is a simple eigenvalue that strictly dominates all other eigenvalues in modulus, and $M^q/\tau^q$ converges to $\xi\pi^{\mathsf T}/(\pi^{\mathsf T}\xi)$, where $\xi,\pi>0$ are right and left Perron vectors. Hence $u_q=e_1^{\mathsf T}M^qe_1\sim\frac{\xi_1\pi_1}{\pi^{\mathsf T}\xi}\tau^q$. As $\tau\ne0$, $\tau$ is a root of $T$, and as it dominates, it is the largest real root. Since $n_q<\ell^q$, we get $\aup(k)\ge\log_\ell\tau$.

Finally let $y=(k+1)/\ell=\ell+2+\frac1\ell$. A computation gives
\[
\ell^4\,T(y)=-\bigl(\ell^6-\ell^5-4\ell^4-6\ell^3-6\ell^2-4\ell-1\bigr).
\]
For $\ell\ge4$ we have $\ell^6\ge\ell^5+3\ell^5\ge\ell^5+12\ell^4$ and $8\ell^4\ge32\ell^3>6\ell^3+6\ell^2+4\ell+1$, so $T(y)<0$. Hence $T$ has a real root larger than $y$, and therefore $\tau>y$.
\end{proof}

For $\ell=3$ the theorem still gives the recurrence, but now $T(y)=67/81>0$ and $\tau\approx5.32538<16/3$. So the digit $1$ does not beat the average, in accordance with the list of exceptions in Section~\ref{sec:open}. The pair $(3,15)$ is covered by Table~\ref{tab:certs}, and so is $(2,8)$.

The state-vector method also handles the next two values. Here the extremal digit is $2$.

\begin{theorem}\label{thm:cf-lower}
Let $n_q=(22\cdots2)_\ell=2(\ell^q-1)/(\ell-1)$ and $u_q=\bkl(n_q)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\ell\ge3$ and $k=\ell^2+2\ell+1$. Then $u_q$ is the first coordinate of $M_F^qe_1$, where
\[
M_F=\begin{pmatrix}
1&2&\ell-2&1&0\\
1&2&\ell-2&2&0\\
0&2&\ell-2&2&0\\
0&2&\ell-2&2&1\\
0&1&\ell-2&2&1
\end{pmatrix},\qquad \det(xI-M_F)=(x^2-x-1)\,C_F(x),
\]
with $C_F(x)=x^3-(\ell+3)x^2+(\ell-1)x-(\ell-2)$.
\item Let $\ell\ge4$ and $k=\ell^2+2\ell+2$. Then $u_0=1$ and, for $q\ge1$, $u_q$ is the first coordinate of $M_G^{q-1}e_1$, where
\[
M_G=\begin{pmatrix}
3&\ell-3&3&0\\
2&\ell-3&3&0\\
2&\ell-3&3&1\\
1&\ell-3&3&1
\end{pmatrix},\qquad \det(xI-M_G)=x\,C_G(x),
\]
with $C_G(x)=x^3-(\ell+4)x^2+2\ell x-(\ell-6)$.
\end{enumerate}
In both cases $u_q\asymp\tau^q$, where $\tau$ is the largest real root of $C_F$, respectively $C_G$, and $\tau>(k+1)/\ell$. Hence $\aup(k)>\log_\ell\frac{k+1}{\ell}$, and $\bkl$ has no growth exponent.
\end{theorem}

\begin{proof}
We use the notation $D_q(t)=b(n_q-t)$ and $S_q(\alpha,\beta)$ from the proof of Theorem~\ref{thm:ce-lower}. Now $n_q=\ell n_{q-1}+2$ for $q\ge1$. For $t\ge0$ write $n_q-t=\ell(n_{q-1}-s)+d$ with $0\le d\le\ell-1$. Then~\eqref{eq:rec} gives $D_q(t)=S_{q-1}(s,s+J(d))$.

(a) Here $r=1$, so $J(0)=J(1)=\ell+2$ and $J(d)=\ell+1$ for $d\ge2$. Going through $t=0,1,\dots,\ell+3$ gives
\begin{gather*}
D_q(0)=S_{q-1}(0,\ell+1),\qquad D_q(1)=D_q(2)=S_{q-1}(0,\ell+2),\\
D_q(t)=S_{q-1}(1,\ell+2)\ (3\le t\le\ell),\qquad D_q(\ell+1)=D_q(\ell+2)=S_{q-1}(1,\ell+3),\\
D_q(\ell+3)=S_{q-1}(2,\ell+3),
\end{gather*}
where for $t=\ell+3$ we used $d=\ell-1\ge2$. Let $X_q=(D_q(0),D_q(1),D_q(3),D_q(\ell+1),D_q(\ell+3))=(x,y,z,w,v)$. The equalities among the $D_q(t)$ hold for $q\ge1$, and trivially for $q=0$, where $X_0=e_1$. Since $S_q(0,\ell+1)=x+2y+(\ell-2)z+w$, we get
\[
x'=x+2y+(\ell-2)z+w,\quad y'=x'+w,\quad z'=x'-x+w,\quad w'=x'-x+w+v,\quad v'=x'-x-y+w+v,
\]
which is $X_{q+1}=M_FX_q$. Finally $u_q=D_q(0)$.

(b) Here $r=2$, so $J(d)=\ell+2$ for $d\le2$ and $J(d)=\ell+1$ for $d\ge3$. Now
\begin{gather*}
D_q(0)=D_q(1)=D_q(2)=S_{q-1}(0,\ell+2),\qquad D_q(t)=S_{q-1}(1,\ell+2)\ (3\le t\le\ell-1),\\
D_q(\ell)=D_q(\ell+1)=D_q(\ell+2)=S_{q-1}(1,\ell+3),\qquad D_q(\ell+3)=S_{q-1}(2,\ell+3),
\end{gather*}
where for $t=\ell+3$ we used $d=\ell-1\ge3$. These equalities hold for $q\ge1$, but not for $q=0$, because $D_0(0)=1\ne0=D_0(1)$. Let $X_q=(D_q(0),D_q(3),D_q(\ell),D_q(\ell+3))=(x,z,w,v)$ for $q\ge1$. Then $X_1=e_1$, because $n_1=2$ and $b(2)=b(1)=b(0)=1$. Since $S_q(0,\ell+2)=3x+(\ell-3)z+3w$,
\[
x'=3x+(\ell-3)z+3w,\qquad z'=x'-x,\qquad w'=x'-x+v,\qquad v'=x'-2x+v,
\]
which is $X_{q+1}=M_GX_q$ for $q\ge1$.

In both cases the characteristic polynomials are obtained by direct expansion; we also checked them symbolically, and checked the state recursions against the values of $\bkl$ for $3\le\ell\le9$, respectively $4\le\ell\le10$. Both matrices are nonnegative and primitive. In $M_F$ the second, third and fourth columns are positive, $x\to y$ and $v\to w$, and the diagonal is positive. In $M_G$ the first three columns are positive, $v\to w$, and the diagonal is positive. As in the proof of Theorem~\ref{thm:ce-lower}, the Perron--Frobenius theorem gives $u_q\asymp\tau^q$, where $\tau=\rho(M_F)$, respectively $\rho(M_G)$, is a simple dominant eigenvalue. For $M_F$, $\tau$ is not a root of $x^2-x-1$, because the spectral radius of a nonnegative matrix is at least each of its diagonal entries, so $\tau\ge2>\varphi$. Hence $\tau$ is the largest real root of $C_F$, respectively $C_G$.

For the comparison with the average, let $y=(k+1)/\ell$. In case (a), $y=\ell+2+\frac2\ell$ and
\[
\ell^3C_F(y)=-2\bigl(\ell^4-\ell^3-3\ell^2-6\ell-4\bigr)<0\qquad(\ell\ge3),
\]
because $\ell^4-\ell^3\ge2\ell^3\ge3\ell^2+9\ell>3\ell^2+6\ell+4$. In case (b), $y=\ell+2+\frac3\ell$ and
\[
\ell^3C_G(y)=-\bigl(2\ell^4-4\ell^3-6\ell^2-18\ell-27\bigr)<0\qquad(\ell\ge4),
\]
because $2\ell^4-4\ell^3\ge4\ell^3\ge16\ell^2\ge6\ell^2+40\ell>6\ell^2+18\ell+27$. In both cases $C(y)<0$, so the largest real root satisfies $\tau>y$. Since $n_q<\ell^q$ for $\ell\ge3$, we get $\aup(k)\ge\log_\ell\tau>\log_\ell y$.
\end{proof}

\subsection{The whole range \texorpdfstring{$\ell^2\le k<2\ell^2$}{l²<= k<2l²}}\label{subsec:whole}
The proofs above share a pattern, and with one more idea the pattern extends to every $k<2\ell^2$. The idea is that we never need to locate all roots of the characteristic polynomial. A crude lower bound for $\bkl$ together with Pringsheim's theorem singles out the relevant root.

\begin{lemma}\label{lem:pringsheim}
Let $k=a\ell+r$ with $a\ge1$ and $0\le r\le\ell-1$. Let $(n_q)$ be integers with $\ell^{q-q_0}\le n_q<\ell^{q+q_0}$ for some fixed $q_0$, and put $u_q=\bkl(n_q)$. Suppose that $(u_q)_{q\ge q_1}$ satisfies a linear recurrence with constant coefficients and characteristic polynomial $\chi$, and that $\chi$ has exactly one real root $\tau$ in $[a,\infty)$. Then $\limsup_q u_q^{1/q}=\tau$ and $\aup(k)\ge\log_\ell\tau$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:elementary}(a), $\bkl\ge b_{a\ell-1,\ell}$, and by~\eqref{eq:A2} (Theorem~\ref{thm:residue} with $a-1$ in place of $a$) we have $b_{a\ell-1,\ell}(n)\ge C_1n^{\log_\ell a}$. Hence $u_q\ge C_1a^{q-q_0}$, and $R=\limsup u_q^{1/q}$ satisfies $a\le R<\infty$. The generating function $U(z)=\sum_{q\ge q_1}u_qz^q$ is rational, and its poles are among the reciprocals of the nonzero roots of $\chi$. Its radius of convergence is $1/R$. Since $u_q\ge0$, Pringsheim's theorem~\cite[Thm.~IV.6]{flajoletsedgewick} shows that $z=1/R$ is a singularity of $U$, hence a pole. So $R$ is a real root of $\chi$ with $R\ge a$, that is, $R=\tau$. Finally, $\log u_q/\log n_q\ge\log u_q/((q+q_0)\log\ell)$, and the limsup of the right-hand side is $\log_\ell\tau$.
\end{proof}

In the proofs of Theorems~\ref{thm:cc-lower}--\ref{thm:cf-lower}, and of Theorem~\ref{thm:family-lower} below, we located the roots by hand or used the Perron--Frobenius theorem. Lemma~\ref{lem:pringsheim} needs much less, because $\chi$ only has to be controlled on $[a,\infty)$. For a cubic or quartic $\chi$ that is convex on $[a,\infty)$, it suffices to check $\chi(a)<0$.

\begin{theorem}\label{thm:whole}
Let $\ell\ge3$ and $1\le c\le\ell-1$, and let $k=(\ell+c)\ell+r$ with $0\le r\le\ell-2$. In each of the following cases, with the indicated digit $e$ and $n_q=(ee\cdots e)_\ell$ ($q$ digits), the sequence $u_q=\bkl(n_q)$ satisfies, for $q\ge1$, the linear recurrence with characteristic polynomial $\chi$:
\begin{enumerate}[label=\textup{(\Alph*)}]
\item $0\le r\le c-3$, $e=r+2$: \quad $\chi=(x-2)\bigl(x^2-(\ell+c)x-2(r+1)\bigr)$;
\item $r=c-2$, $e=c-1$: \quad $\chi=x^4-(\ell+c+2)x^3+(2\ell+3)x^2-(\ell-3c+4)x+\ell$;
\item $r=c-1$, $2\le c\le\ell-2$, $e=c-1$: \quad $\chi=x^3-(\ell+c+2)x^2+(2\ell+2)x-(\ell-2c)$;
\item $r=c$, $c\le\ell-2$, $e=c$: \quad $\chi=x^3-(\ell+c+2)x^2+2\ell x-(\ell-2c-2)$;
\item $c=\ell-1$, $r=\ell-2$ (that is, $k=2\ell^2-2$), $e=0$ and $n_q=\ell^q$: \quad $\chi=(x-1)(x^2-x-1)(x^3-2\ell x^2+2x-1)$.
\end{enumerate}
In each case $\chi$ has exactly one real root $\tau\ge\ell+c$. Moreover $\tau>(k+1)/\ell$, except in the four cases $(\ell,k)=(3,15)$ in~(B), $(4,25)$ and $(5,36)$ in~(C) with $c=2$, and $(5,42)$ in~(C) with $c=3$. Consequently, apart from these four cases, $\aup(k)\ge\log_\ell\tau>\log_\ell\frac{k+1}{\ell}$.
\end{theorem}

Cases (B) with $c=2$, (D) with $c=1$ and (D) with $c=2$ are Theorems~\ref{thm:ce-lower}, \ref{thm:cd-lower} and~\ref{thm:cf-lower}(b). The four exceptional pairs are covered by Theorem~\ref{thm:cf-lower}(a) and Table~\ref{tab:certs}.

\begin{proof}
Throughout, $a=\ell+c$, $J(d)=\lfloor(k-d)/\ell\rfloor$ equals $a$ for $d\le r$ and $a-1$ for $d>r$, $D_q(t)=b(n_q-t)$, and we abbreviate $\sigma_q(s,\beta)=S_q(s,\ell+\beta)=\sum_{t=s}^{\ell+\beta}D_q(t)$. For $q\ge1$ we have $n_q=\ell n_{q-1}+e$. Writing $n_q-t=\ell(n_{q-1}-s)+d$ with $0\le d\le\ell-1$ gives $D_q(t)=S_{q-1}(s,s+J(d))$ for every $t\ge0$. In each case we list the resulting blocks of equal values, which follow by computing $(s,d)$; the inequalities $c\le\ell-1$, respectively $c\le\ell-2$, guarantee that the digits $d$ called ``large'' exceed $r$.

\emph{Case (A).} Here $e-2=r$, and $u_{q+1}=b(\ell n_q+e)=\sigma_q(0,c-1)$, since $e>r$. For $q\ge1$,
\[
D_q(t)=\begin{cases}
\sigma_{q-1}(0,c-1)=u_q,& t\in\{0,1\},\\
\sigma_{q-1}(0,c),& 2\le t\le e,\\
\sigma_{q-1}(1,c),& e+1\le t\le\ell+1,\\
\sigma_{q-1}(1,c+1),& \ell+2\le t\le\ell+e,\\
\sigma_{q-1}(2,c+1)=:v_q,& \ell+e+1\le t\le\ell+c+1.
\end{cases}
\]
Hence, for $p\ge1$, $\sigma_p(0,c)=u_{p+1}+v_p$, $\sigma_p(1,c)=u_{p+1}+v_p-u_p$, $\sigma_p(1,c+1)=u_{p+1}+2v_p-u_p$ and $\sigma_p(2,c+1)=u_{p+1}+2v_p-2u_p$. Summing the blocks over $0\le t\le\ell+c-1$, whose sizes are $2,e-1,\ell+1-e,e-1,c-1-e$, gives
\[
u_{p+2}=(\ell+c)u_{p+1}-(\ell+2c-2-2e)u_p+(\ell+2c-4)v_p,\qquad v_{p+1}=u_{p+1}-2u_p+2v_p .
\]
The characteristic polynomial of this system in the state $(u_{p+1},u_p,v_p)$ is $(x-2)(x^2-(\ell+c)x+2-2e)$, which is $\chi$.

\emph{Case (B).} Here $r=e-1$, $u_{q+1}=\sigma_q(0,c-1)$, and for $q\ge1$
\[
D_q(t)=\begin{cases}
\sigma_{q-1}(0,c-1)=u_q,& t=0,\\
\sigma_{q-1}(0,c)=:y_q,& 1\le t\le e,\\
\sigma_{q-1}(1,c),& e+1\le t\le\ell,\\
\sigma_{q-1}(1,c+1),& \ell+1\le t\le\ell+e,\\
\sigma_{q-1}(2,c+1)=:v_q,& t\in\{\ell+c,\ell+c+1\}.
\end{cases}
\]
As in case (A), this gives $u_{p+2}=(\ell+e+1)u_{p+1}-\ell u_p+(\ell+2e)v_p$ and $v_{p+1}=u_{p+1}-u_p+2v_p-y_p$ with $y_p=u_p+v_{p-1}$. In the state $(u_{p+1},u_p,v_p,v_{p-1})$ the characteristic polynomial is $x^4-(\ell+e+3)x^3+(2\ell+3)x^2-(\ell-3e+1)x+\ell$. To see this, substitute $u_p=x^p$ and $v_p=\lambda x^p$. The second relation gives $\lambda=x(x-2)/(x-1)^2$, and the first becomes $(x^2-(\ell+e+1)x+\ell)(x-1)^2=(\ell+2e)x(x-2)$. With $e=c-1$ this is $\chi$.

\emph{Cases (C) and (D).} Now $r\ge e$ and $u_{q+1}=\sigma_q(0,c)$. For $q\ge1$ we have $D_q(t)=u_q$ for $0\le t\le e$, $D_q(t)=\sigma_{q-1}(1,c)$ for $e+1\le t\le\ell-1$, $D_q(t)=\sigma_{q-1}(1,c+1)$ for $\ell\le t\le\ell+e$, and $D_q(\ell+e+1)=\sigma_{q-1}(2,c+1)=:v_q$. In case (C) also $D_q(\ell+e+2)=v_q$, which uses $c\le\ell-2$. In case (D), $\ell+e=\ell+c$, so only $t\le\ell+c+1=\ell+e+1$ occurs. In case (C), $\ell+e+1=\ell+c$, so $t\le\ell+e+2$ occurs. Summing over $0\le t\le\ell+c$ and using $\sigma_p(1,c)=u_{p+1}-u_p$, $\sigma_p(1,c+1)=u_{p+1}-u_p+v_p$ and $\sigma_p(2,c+1)=u_{p+1}-2u_p+v_p$ gives
\[
u_{p+2}=(\ell+c+1)u_{p+1}-\gamma u_p+(c+1)v_p,\qquad v_{p+1}=u_{p+1}-2u_p+v_p,
\]
with $\gamma=\ell$ in case (D) and $\gamma=\ell+2$ in case (C). The characteristic polynomial in the state $(u_{p+1},u_p,v_p)$ is
\[
(x-\ell-c-1)x(x-1)+\gamma(x-1)-(c+1)(x-2),
\]
which is $\chi$ in both cases.

\emph{Case (E).} Here $a=2\ell-1$, $r=\ell-2$, $n_q=\ell n_{q-1}$ and $n_0=1$. Now $D_q(0)=S_{q-1}(0,2\ell-1)$, $D_q(1)=S_{q-1}(1,2\ell-1)$, $D_q(t)=S_{q-1}(1,2\ell)$ for $2\le t\le\ell$, $D_q(\ell+1)=S_{q-1}(2,2\ell)$, $D_q(t)=S_{q-1}(2,2\ell+1)$ for $\ell+2\le t\le2\ell$, and $D_q(2\ell+1)=S_{q-1}(3,2\ell+1)$. Let $X_q=(D_q(0),D_q(1),D_q(2),D_q(\ell+1),D_q(\ell+2),D_q(2\ell+1))$. Then $X_0=(1,1,0,0,0,0)$, and $X_{q+1}=MX_q$ with
\[
M=\begin{pmatrix}
1&1&\ell-1&1&\ell-2&0\\
0&1&\ell-1&1&\ell-2&0\\
0&1&\ell-1&1&\ell-1&0\\
0&0&\ell-1&1&\ell-1&0\\
0&0&\ell-1&1&\ell-1&1\\
0&0&\ell-2&1&\ell-1&1
\end{pmatrix},
\]
whose characteristic polynomial is $\chi$. Here $u_q=D_q(0)$ and $\ell^q\le n_q<\ell^{q+1}$.

All five recurrences were also checked against the values of $\bkl$ for $3\le\ell\le9$ and all admissible $(c,r)$.

\emph{Roots.} Let $y=(k+1)/\ell=a+\frac{r+1}{\ell}$. In case (A) the roots are $2$, a negative root, and the larger root $\tau$ of the quadratic factor $f$. Since $f(y)=y\cdot\frac{r+1}{\ell}-2(r+1)=(r+1)(\frac y\ell-2)<0$, because $y<a+1\le2\ell$, we get $\tau>y>a$. In cases (B)--(E) let $g$ be the cubic or quartic factor. Then $g''>0$ on $[a,\infty)$. For a cubic this holds because $g''(x)=6x-2(a+2)$ in (C)--(D) and $6x-4\ell$ in (E). For the quartic in (B), $g''(x)=6x(2x-a-2)+4\ell+6$. Moreover:
\begin{itemize}
\item (B): $g(a)=-2(c-1)\ell^2-(2c-1)(2c-3)\ell-2c(c-1)(c-2)<0$;
\item (C): $g(a)=-(2c-1)\ell-2c(c-2)<0$;
\item (D): $g(a)=-(2c+1)\ell-2c^2+2c+2<0$;
\item (E): $g(2\ell-1)=-4(\ell-1)^2<0$.
\end{itemize}
A function that is convex on $[a,\infty)$, negative at $a$ and tends to $+\infty$ has exactly one zero $\tau$ in $[a,\infty)$, and it is negative on $[a,\tau)$. The other factors of $\chi$ have only roots smaller than $a$. So $\chi$ has exactly one real root $\tau\ge a$, and $\tau>y$ if and only if $g(y)<0$. In case (E), $\ell^3g(y)=-(\ell-1)(\ell^2-\ell-1)<0$. In cases (B)--(D), $\ell^{\deg g}g(y)$ is a polynomial $N(\ell,c)$. Substituting $\ell=c+1+m$ in case (B), respectively $\ell=c+2+m$ in cases (C) and (D), turns $N$ into a polynomial in $m\ge0$ and $c$. Writing $c=c_0+c'$ with $c'\ge0$, all of its coefficients are negative in the following ranges: (B) for $c_0=3$, and for $c=2$ with $\ell=4+m$; (C) for $c_0=4$, and for $c\in\{2,3\}$ with $\ell=6+m$; (D) for $c_0=1$. This proves $g(y)<0$ in all cases except $(\ell,c)=(3,2)$ in (B), and $(\ell,c)\in\{(4,2),(5,2),(5,3)\}$ in (C), where $g(y)>0$. These are the four listed exceptions. The claim about $\aup$ now follows from Lemma~\ref{lem:pringsheim}.
\end{proof}

\begin{corollary}\label{cor:whole}
For every $\ell\ge2$ and every $\ell-1\le k\le2\ell^2-1$, the function $\bkl$ has a growth exponent if and only if $\ell\mid k+1$.
\end{corollary}

\begin{proof}
Write $k=(\ell+c)\ell+r$. The residue class $r=\ell-1$ is Theorem~\ref{thm:residue}, and $k<\ell^2$ is Corollary~\ref{cor:strict-intro}(iv). For $c=0$ use Theorem~\ref{thm:above-identity}. For $c=1$ use Theorems~\ref{thm:cc-lower} ($r=0$) and~\ref{thm:cd-lower} ($r=1$, $\ell\ge3$). For $c\ge1$ and $c<r\le\ell-2$ use Theorem~\ref{thm:family-lower}, and for $2\le c\le\ell-1$ and $0\le r\le\min(c,\ell-2)$ use Theorem~\ref{thm:whole}. The four exceptions of Theorem~\ref{thm:whole}, and $\ell=2$, where the range is $k\le7$, are covered by Theorem~\ref{thm:cf-lower}(a), Table~\ref{tab:certs} and Theorem~\ref{thm:cc-lower}.
\end{proof}

The repeated-digit arguments here supply explicit rates for particular subsequences. Theorem~\ref{thm:gap} also applies beyond this range.

\subsection{A family of quadratic exponents}
The first inequality of Lemma~\ref{lem:two-sided} is sharp on the following family. We give the repeated-digit identity before proving equality.

The parameter range $\ell\le a\le2\ell-1$, $a-\ell<r\le\ell-2$ contains $(\ell-1)(\ell-2)/2$ pairs per base. It includes both quadratic rows of Conjecture~\ref{conj:uniform}.

\begin{theorem}\label{thm:family-lower}
Let $\ell\ge3$ and $k=a\ell+r$ with $\ell\le a\le2\ell-1$ and $a-\ell<r\le\ell-2$. Put $e=a-\ell+1$, $n_p=e(\ell^p-1)/(\ell-1)=(e\cdots e)_\ell$ ($p$ digits) and $u_p=\bkl(n_p)$. Then $u_0=u_1=1$ and
\begin{equation}\label{eq:family-identity}
u_{p+1}=(a+1)u_p-(\ell-1-r)u_{p-1}-r\qquad(p\ge1).
\end{equation}
Consequently $u_p\asymp\lambda^p$, where $\lambda=\frac{(a+1)+\sqrt{(a+1)^2-4(\ell-1-r)}}{2}$, and
\[
\aup(k)\ge\log_\ell\lambda>\log_\ell\frac{k+1}{\ell}.
\]
In particular $\bkl$ has no growth exponent, and $\rho(A_e)\ge\lambda$.
\end{theorem}

\begin{proof}
Note that $1\le e\le r\le\ell-2$. We use~\eqref{eq:rec} in the form $b(\ell q+e')=\sum_{i=0}^{J(e')}b(q-i)$ with $J(e')=\lfloor(k-e')/\ell\rfloor$, for all integers $q$ and $0\le e'\le\ell-1$. For $q<0$ both sides vanish, since $\ell q+e'<0$. Here $J(e')=a$ if $e'\le r$, and $J(e')=a-1$ if $e'>r$. Put
\[
V_p=\sum_{t=0}^{a}b(n_{p-1}-1-t),\qquad W_p=b(n_{p-1}-1-a)\qquad(p\ge1).
\]

\emph{Step 1.} For $p\ge1$, $n_p=\ell n_{p-1}+e$ and $e\le r$ give $u_p=\sum_{t=0}^{a}b(n_{p-1}-t)=u_{p-1}+V_p-W_p$.

\emph{Step 2.} For $p\ge1$ we compute $u_{p+1}=\sum_{i=0}^{a}b(n_p-i)$. If $0\le i\le e$, then $n_p-i=\ell n_{p-1}+(e-i)$ with $e-i\le r$, so $b(n_p-i)=\sum_{t=0}^ab(n_{p-1}-t)=u_p$. If $e<i\le a=e+\ell-1$, then $n_p-i=\ell(n_{p-1}-1)+e'$ with $e'=\ell+e-i\in[1,\ell-1]$, and $b(n_p-i)$ equals $V_p$ if $e'\le r$ and $V_p-W_p$ if $e'>r$. Exactly $\ell-1-r$ of the values $e'\in[1,\ell-1]$ exceed $r$. Hence
\[
u_{p+1}=(e+1)u_p+(\ell-1)V_p-(\ell-1-r)W_p=(a+1)u_p-(\ell-1)u_{p-1}+rW_p,
\]
where we used Step~1 and $e+\ell=a+1$.

\emph{Step 3.} For $p\ge1$, $n_p-1-a=\ell n_{p-1}+e-e-\ell=\ell(n_{p-1}-1)+0$, so $W_{p+1}=\sum_{t=0}^ab(n_{p-1}-1-t)=V_p=u_p-u_{p-1}+W_p$ by Step~1. Since $W_1=b(-1-a)=0$ and $u_0=b(0)=1$, telescoping gives $W_p=u_{p-1}-1$ for all $p\ge1$.

Inserting Step~3 into Step~2 gives~\eqref{eq:family-identity}. Also $u_1=b(e)=1$, since $e<\ell$.

For the asymptotics, let $\mu=(\ell-1-r)/\lambda$ be the other root of $x^2-(a+1)x+(\ell-1-r)$. The general solution of~\eqref{eq:family-identity} is $u_p=A\lambda^p+B\mu^p+C$ with $C=r/(a+r+1-\ell)$. By Step~2, $u_{p+1}\ge(e+1)u_p\ge2u_p$, so $u_p\ge2^{p-1}$. Since $\lambda\ge\frac{a+1}{2}\ge\frac{\ell+1}{2}\ge2$, we get $0<\mu=(\ell-1-r)/\lambda\le2(\ell-2)/(\ell+1)<2$. If $A\le0$, then $u_p\le|B|\mu^p+C=o(2^p)$, a contradiction. Hence $A>0$, and $u_p\asymp\lambda^p$. Since $n_p<\ell^p$, Lemma~\ref{lem:jsr} gives $\aup(k)\ge\log_\ell\lambda$, and $x(n_p)=A_e^pe_1$ gives $\rho(A_e)\ge\lambda$. Finally, with $c=\ell-1-r$ and $s=(r+1)/\ell$, we have $(k+1)/\ell=a+s$ and $1-s=c/\ell$, so
\[
(a+s)^2-(a+1)(a+s)+c=c-(a+s)(1-s)=\frac{c}{\ell}\,(\ell-a-s)<0,
\]
because $a\ge\ell$. Thus $(k+1)/\ell$ lies strictly between the two roots, and $\lambda>(k+1)/\ell$.
\end{proof}

\begin{theorem}[Quadratic family]\label{thm:family-proved}
For $\ell\ge3$, $k=a\ell+r$, $\ell\le a\le2\ell-1$ and $a-\ell<r\le\ell-2$,
\[
 \ell^{\aup(k)}=\rho(A_{a-\ell+1})=
 \frac{a+1+\sqrt{(a+1)^2-4(\ell-1-r)}}2 .
\]
\end{theorem}
\begin{proof}
Lemma~\ref{lem:two-sided} bounds the joint spectral radius from above by the displayed root. Theorem~\ref{thm:family-lower} bounds the spectral radius of the indicated matrix from below by the same number. The latter radius cannot exceed the joint spectral radius.
\end{proof}

For the quartic rows of Conjecture~\ref{conj:uniform}, replacing one repeated digit by a repeated two-letter word suggests looking at the squares of the roots. For instance, at $\ell=3$ and $k=9$, if $x$ runs through the roots of the proposed quartic, then $x^2$ runs through the roots of $Q(z)=z^4-13z^3+18z^2-z+4$. The values at successive repetitions of $01$ begin $1,1,4,37,406,4612,52669$. The two alternating digits lead to different auxiliary coordinates at the two parities, complicating the search for a uniform identity.

\begin{remark}[Why the same quadratic occurs twice]
Below $\ell^2$ the consecutive outgoing carries are distinct modulo $\ell$ and at most $\ell-1-r$ are short. Above $\ell^2$ the outgoing carries cover the residue classes, so at least $\ell-1-r$ are short. Thus the same quadratic controls opposite inequalities. Powers attain the lower rate below $\ell^2$ when $a+r\ge\ell-1$, and the repeated digit of Theorem~\ref{thm:family-proved} attains the upper rate in its stated range.
\end{remark}

\subsection{The residue \texorpdfstring{$r=0$}{r=0}}
Some rows of Table~\ref{tab:certs} with $r=0$ are also quadratic. The values $(\ell,k)=(4,28)$, $(5,40)$ and $(5,45)$ give $x^2-7x-2$, $x^2-8x-2$ and $x^2-9x-2$, with extremal digits $2$, $2$ and $2,3$, respectively, so $\jsr=\frac{a+\sqrt{a^2+8}}{2}$ with $a=7,8,9$. The value $(3,18)$ is not of this form: there $\jsr$ is a root of the cubic $x^3-6x^2-2x-1$. We have not found a general pattern for $r=0$.

\subsection{Summary for \texorpdfstring{$\ell=3$}{l=3}}
Table~\ref{tab:l3} collects what is known for $\ell=3$ and $3\le k\le26$. For $k<9$ both exponents are given by Theorems~\ref{thm:max-intro} and~\ref{thm:min-intro}. For $k\equiv2\pmod3$ they coincide by Theorem~\ref{thm:residue}. For the remaining $k\ge9$, $\aup$ is taken from the certified Table~\ref{tab:certs}, and the column for $\alo$ gives the upper bound $\log_3\rho(A_w)^{1/|w|}$ of Lemma~\ref{lem:lsr-upper} for the best word $w$ of length at most $3$. For $k=9,10,12$ this bound is exact by Theorem~\ref{thm:lower-block}. The exponent exists exactly in the residue class, and in every other row
\[
\alo(k)<\log_3\frac{k+1}{3}<\aup(k).
\]
Both gaps tend to shrink as $k$ grows, though not monotonically. For $k=25$ the upper gap is about $5\cdot10^{-5}$ and the lower gap is at least $8\cdot10^{-5}$. Both are visible only through the exact certificate and the explicit word $w=12$.

\begin{table}[ht]
\centering
\small
\caption{Growth exponents of $b_{k,3}$ for $3\le k\le26$. The column $\log_3\frac{k+1}{3}$ is the average exponent of Lemma~\ref{lem:average} and~\eqref{eq:protasov-sandwich}. In the $\alo$ column, entries with $\le$ are upper bounds from Lemma~\ref{lem:lsr-upper} with the word $w$ shown. All numerical entries are rounded.}\label{tab:l3}
\begin{tabular}{rcclcccc}
\toprule
$k$ & $(a,r)$ & $\aup$ & source & $\log_3\frac{k+1}{3}$ & $\alo$ & source & exists?\\
\midrule
3 & $(1,0)$ & $0.438018$ & Thm.~\ref{thm:max-intro} & $0.261860$ & $0$ & Thm.~\ref{thm:min-intro} & no\\
4 & $(1,1)$ & $0.630930$ & Thm.~\ref{thm:max-intro} & $0.464974$ & $0$ & Thm.~\ref{thm:min-intro} & no\\
5 & $(1,2)$ & $0.630930$ & Thm.~\ref{thm:max-intro} & $0.630930$ & $0.630930$ & Thm.~\ref{thm:min-intro} & yes\\
6 & $(2,0)$ & $0.802261$ & Thm.~\ref{thm:max-intro} & $0.771244$ & $0.630930$ & Thm.~\ref{thm:min-intro} & no\\
7 & $(2,1)$ & $0.914838$ & Thm.~\ref{thm:max-intro} & $0.892789$ & $0.876036$ & Thm.~\ref{thm:min-intro} & no\\
8 & $(2,2)$ & $1.000000$ & Thm.~\ref{thm:max-intro} & $1.000000$ & $1.000000$ & Thm.~\ref{thm:min-intro} & yes\\
9 & $(3,0)$ & $1.108789$ & Table~\ref{tab:certs} & $1.095903$ & $1.087520$ & Thm.~\ref{thm:lower-block} & no\\
10 & $(3,1)$ & $1.198747$ & Table~\ref{tab:certs} & $1.182658$ & $1.156183$ & Thm.~\ref{thm:lower-block} & no\\
11 & $(3,2)$ & $1.261860$ & Thm.~\ref{thm:residue} & $1.261860$ & $1.261860$ & Thm.~\ref{thm:residue} & yes\\
12 & $(4,0)$ & $1.353582$ & Table~\ref{tab:certs} & $1.334718$ & $1.314054$ & Thm.~\ref{thm:lower-block} & no\\
13 & $(4,1)$ & $1.412912$ & Table~\ref{tab:certs} & $1.402174$ & $\le 1.391147$ & $w=01$ & no\\
14 & $(4,2)$ & $1.464974$ & Thm.~\ref{thm:residue} & $1.464974$ & $1.464974$ & Thm.~\ref{thm:residue} & yes\\
15 & $(5,0)$ & $1.528232$ & Table~\ref{tab:certs} & $1.523719$ & $\le 1.519046$ & $w=01$ & no\\
16 & $(5,1)$ & $1.580853$ & Table~\ref{tab:certs} & $1.578902$ & $\le 1.575536$ & $w=1$ & no\\
17 & $(5,2)$ & $1.630930$ & Thm.~\ref{thm:residue} & $1.630930$ & $1.630930$ & Thm.~\ref{thm:residue} & yes\\
18 & $(6,0)$ & $1.681147$ & Table~\ref{tab:certs} & $1.680144$ & $\le 1.677739$ & $w=0$ & no\\
19 & $(6,1)$ & $1.728511$ & Table~\ref{tab:certs} & $1.726833$ & $\le 1.725139$ & $w=01$ & no\\
20 & $(6,2)$ & $1.771244$ & Thm.~\ref{thm:residue} & $1.771244$ & $1.771244$ & Thm.~\ref{thm:residue} & yes\\
21 & $(7,0)$ & $1.815017$ & Table~\ref{tab:certs} & $1.813588$ & $\le 1.812140$ & $w=01$ & no\\
22 & $(7,1)$ & $1.855287$ & Table~\ref{tab:certs} & $1.854050$ & $\le 1.852463$ & $w=1$ & no\\
23 & $(7,2)$ & $1.892789$ & Thm.~\ref{thm:residue} & $1.892789$ & $1.892789$ & Thm.~\ref{thm:residue} & yes\\
24 & $(8,0)$ & $1.930449$ & Table~\ref{tab:certs} & $1.929947$ & $\le 1.929722$ & $w=1$ & no\\
25 & $(8,1)$ & $1.965701$ & Table~\ref{tab:certs} & $1.965647$ & $\le 1.965562$ & $w=12$ & no\\
26 & $(8,2)$ & $2.000000$ & Thm.~\ref{thm:residue} & $2.000000$ & $2.000000$ & Thm.~\ref{thm:residue} & yes\\
\bottomrule
\end{tabular}
\end{table}

\section{Open problems}\label{sec:open}

We first record the status of the Calkin--Wilf problems, as listed by Coons~\cite{coons2026}. The ninth problem was answered by Coons and Tyler~\cite{coonstyler2014}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{p{0.9cm}p{7.2cm}p{5.6cm}}
\toprule
& Question & Status\\
\midrule
CW1 & Is $k=\ell^2-1$ the first nonconstant case of smooth growth? & Yes: smooth iff $k+1$ is a power of $\ell$; Coons~\cite[Thm.~6]{coons2026}.\\
CW2 & Is $k=\ell^2-1$ the first time we get linear maximum growth? & Yes, by~\cite[Prop.~6.9]{dst1999}, explicitly~\cite[Thm.~1]{gadagkar2026}. See Corollary~\ref{cor:cw2-intro}.\\
CW3 & Is $k=\ell^2-1$ the first time we get linear minimum growth? & Yes; Coons~\cite[Thm.~1]{coons2026}; exact $\alo$ in Theorem~\ref{thm:min-intro}.\\
CW4 & Is $k=\ell^2-1$ the first case of nonconstant monotone growth? & Yes for $\ell=2$, no for $\ell\ge3$. The first bound is $2\ell-1$ by~\cite[Thm.~3]{coons2026}.\\
CW5 & Is $\bkl$ ever log-convex? & Not eventually log-convex for $k\ne\ell-1$; Coons~\cite[Thm.~5]{coons2026}.\\
CW6 & Consecutive digit sets? & See Section~\ref{subsec:digitsets}.\\
CW7 & General digit sets? & Partial criterion in Theorem~\ref{thm:gap}.\\
CW8 & For which $(k,\ell)$ is $\bkl$ monotone? & Exactly when $\ell\mid k+1$; Coons~\cite[Thm.~3]{coons2026}.\\
CW9 & The ninth problem of the Calkin--Wilf preprint; see~\cite{coons2026} & Answered by Coons--Tyler~\cite{coonstyler2014} (maximal order of Stern's sequence).\\
\bottomrule
\end{tabular}
\end{center}

The counterexamples to universal strict increase come from the known formulas~\cite{dst1999,protasov2000,gadagkar2026}. Corollary~\ref{cor:strict-intro} and Theorem~\ref{thm:strict-all} give the full classification.

\subsection{Short extremal products}
Theorem~\ref{thm:gap} and the Berger--Wang theorem imply that for $\ell\nmid k+1$, $k\ge\ell$, some finite product has normalized spectral radius greater than $(k+1)/\ell$. This argument does not give a short word attaining the joint spectral radius.
\begin{question}
For $k\ge\ell$, does a product of length one or two always attain the joint spectral radius?
\end{question}
In the binary case see~\cite[Conj.~4]{gp2013}. The need for length two already occurs for Stern's sequence in Example~\ref{ex:stern-mats}.

\subsection{Lower spectral radii above \texorpdfstring{$\ell^2$}{l²}}
Our certificates only concern the joint spectral radius. The lower spectral radius can also be certified by invariant cones~\cite{gp2013,pjb2010,jungersbook}, using ``antinorms''~\cite{gp2013}, but the computations are harder because the minimum of $\bkl$ over a window is attained at sparse integers and the extremal antinorm is in general infinite. For $\ell=2$, Guglielmi and Protasov~\cite[Table~1]{gp2013} computed $\lsr$ for all odd $k+1\le41$.

\begin{problem}\label{prob:lsr}
Compute $\alo(k)$ for the nondivisible cases $k=a\ell+r$, $a\ge\ell$, $a+r>2\ell-2$, $\ell\ge3$. When does the sequence of powers of the base give this exponent?
\end{problem}

Theorem~\ref{thm:lower-block} treats the first block above $\ell^2$. Conjecture~\ref{conj:lsr-above} concerns exact finite minima there. For larger $k$ the minimizers drift away from $\ell^m$. For example, for $\ell=3$ and $k=13$ the smallest minimizer in $[3^m,3^{m+1})$ is $3^m+t_m$ with $t_m=2,2,8,8,8,26,89,269$ for $m=3,\dots,10$. A version of the proof of Theorem~\ref{thm:min}(b) with a triple encoding may still work, but the extremal digit patterns are no longer sparse.

\subsection{A triple encoding}
\begin{problem}\label{prob:triple}
Let $\ell^2\le k<\ell^3$. Develop an encoding $a_p=u_p+\ell v_p+\ell^2v'_p$ of representations with digits in $[0,k]$, with two borrow automata, and use it to determine $\aup(k)$ and $\alo(k)$ in closed form.
\end{problem}

Lemma~\ref{lem:two-sided} shows that one larger carry already suffices for the quadratic cases. The remaining rows of Conjecture~\ref{conj:uniform} involve cubic and quartic polynomials.

\subsection{The maximal order}
Question~\ref{q:maxorder} asks for $\limsup\bkl(n)/n^{\aup(k)}$. Conjecture~\ref{conj:maxorder} predicts the value $K_k$ exactly when $r\ge a-1$. When $r\le a-2$, the windows suggest that integers obtained from $n_*$ by perturbing a bounded number of high-order digits beat $n_*$ in the normalized sense. Describing these numbers would require understanding the second-order structure of the maximizers, which we have only explored numerically (Table~\ref{tab:argmax}).

\subsection{Consecutive and general digit sets}\label{subsec:digitsets}
The remaining Calkin--Wilf problems CW6 and CW7 ask what can be said about \emph{consecutive} and \emph{general} digit sets. Let $D\subset\N$ be finite with $0\in D$, and let $b_{D,\ell}(n)$ count representations $n=\sum_ja_j\ell^j$ with $a_j\in D$. The generating function is $\prod_{j\ge0}p_D(z^{\ell^j})$ with $p_D(z)=\sum_{d\in D}z^d$. The recurrence~\eqref{eq:rec} becomes $b_{D,\ell}(\ell n+e)=\sum_{d\in D,\ d\equiv e}b_{D,\ell}(n-(d-e)/\ell)$, and the transfer matrix construction of Section~\ref{sec:prelim} goes through verbatim. When $D$ contains the ordinary digits the comparison~\eqref{eq:carry-comparison} applies and $\ell\nmid |D|$ implies distinct exponents by Theorem~\ref{thm:gap}. If $D$ omits ordinary digits, some values can vanish and a convention for $\log0$ or a restriction to the support is needed.

For consecutive digit sets $D=[s,k]$ with $s\ge1$ (so that $0\notin D$), only the integers $n$ with suitable lengths have representations, and one usually considers $n$ in the cone generated by the lengths. For $D=\{0\}\cup[s,k]$ the methods of Sections~\ref{sec:encoding}--\ref{sec:min} apply with minor modifications whenever $k<\ell^2$. If $s\le\ell-1$, the clash condition then acquires the additional constraint ``$u_p\notin[1,s-1]$ or $v_p\ge1$''. We expect that the analogues of Theorems~\ref{thm:max-intro} and~\ref{thm:min-intro} can be obtained in this way, with characteristic polynomials depending on $a$, $r$ and $s$.

The case of general $D$ is closely related to the study of self-affine tiles and refinement equations~\cite{daubechieslagarias1992,daubechieslagarias1992b,protasov1997,gp2016,heilstrang1995}. In both settings the relevant transfer operators are of the form $f\mapsto\sum_{d\in D}f(\ell x-d)$, restricted to suitable finite-dimensional invariant subspaces, and the regularity exponents are logarithms of joint spectral radii. Protasov's treatment of $\bkl$~\cite{protasov2000} is in this spirit, and Coons~\cite{coons2026} notes that for every digit set one still has $P(z)=C(z)(1-z)^{-\log_\ell|D|}(1+o(1))$ as $z\to1^-$, where $C$ is bounded away from $0$ and $\infty$ on $(0,1)$ and satisfies $C(z)=C(z^\ell)$; this comes from the Bell--Coons asymptotics for Mahler functions~\cite{bellcoons2017}.

\begin{problem}
For a finite digit set $D\ni0$, characterize in terms of $D$ alone when $b_{D,\ell}$ has a growth exponent, when it is monotone, and when its maximal growth is linear.
\end{problem}

For $D=[0,k]$ with $k\ge\ell-1$, both existence of a growth exponent and monotonicity are equivalent to $\ell\mid k+1$ by Corollary~\ref{cor:exponent-exists} and Coons~\cite{coons2026}, respectively. Linear maximal growth occurs exactly at $k=\ell^2-1$ by Corollary~\ref{cor:cw2-intro}.

\subsection{Regular sequences}
Coons emphasized that the deeper question behind CW2 is to understand the maximal growth of arbitrary regular sequences~\cite{allouche1992,allouche2003,alloucheshallitbook,bellcoonshare2016,coons2017,coonsspiegelhofer2018,cem2022,cegm2023}. For a regular sequence given by a linear representation $(u,\{A_e\},v)$, the growth exponent of its maximal values equals $\log_\ell$ of the joint spectral radius of the reduced representation~\cite{dumas2013,dumas2014,coons2017,heubergerkrenn2020}. The proofs of Theorems~\ref{thm:max-intro} and~\ref{thm:min-intro} show that for the specific regular sequences $\bkl$ with $k<\ell^2$ one can do much better than computing spectral radii numerically. A combinatorial encoding reduces the problem to $2\times2$ recursions. It would be interesting to know for which regular sequences such ``low-rank'' reductions exist.

\begin{problem}
Find general conditions on an $\ell$-regular sequence of nonnegative integers ensuring that its window maxima and window minima satisfy linear recurrences of bounded order.
\end{problem}

Such recurrences exist whenever the joint spectral radius is attained by a product whose leading eigenvector generates an invariant polytope with finitely many vertices, as in Lemma~\ref{lem:certificate}. Indeed, in that case the extremal values along the periodic pattern satisfy the recurrence given by the characteristic polynomial of $A_w$. The exact equality $\Mx_k(m)=y_m$ for all $m$, as in Theorem~\ref{thm:max}, is however a much stronger property.

\appendix

\section{The certificate format and the verifier}\label{app:format}

A certificate can be encoded by the following fields.
\begin{itemize}
\item \texttt{l}, \texttt{k}: the base and the maximal digit;
\item \texttt{minpoly}: the integer coefficients of $f$, leading coefficient first;
\item \texttt{interval}: two rationals $\mathrm{lo}<\mathrm{hi}$, written as strings;
\item \texttt{vertices}: a list whose entries are either \texttt{["root", $w$, $v$]}, with $w$ a nonempty word over the digits and $v$ a list of $W=k+2$ elements of $\Q(\rho)$, each given by $\deg f$ rational coordinates in the power basis $1,\rho,\dots,\rho^{\deg f-1}$; or \texttt{[$j$, $e$]}, meaning the vertex $\rho^{-1}A_ev_j$ for an earlier vertex $v_j$;
\item \texttt{checks}: a list of quadruples \texttt{[$j$, $e$, "eq", $i$]}, asserting $\rho^{-1}A_ev_j=v_i$, or \texttt{[$j$, $e$, "le", $\{i:\lambda_i\}$]}, asserting $\rho^{-1}A_ev_j\le\sum_i\lambda_iv_i$ coordinatewise with $\lambda_i\ge0$ rational and $\sum_i\lambda_i<1$.
\end{itemize}

The verifier performs the following steps, in exact rational arithmetic.

\medskip
\noindent\textbf{Algorithm V} (verification of a certificate for $(\ell,k)$).
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item Build $A_0,\dots,A_{\ell-1}$ from~\eqref{eq:Ae}. As a self-test, compare the vector $x(n)=A_{d_0}\cdots A_{d_t}e_1$ with the values $\bkl(n),\dots,\bkl(n-W+1)$ computed from the definition by brute force, for all $n<\ell^4$ and several pairs $(\ell,k)$.
\item Check that $f$ is irreducible over $\Q$, that $0<\mathrm{lo}<\mathrm{hi}$, that $f(\mathrm{lo})f(\mathrm{hi})\ne0$, and that $f$ has exactly one root in $[\mathrm{lo},\mathrm{hi}]$ (Sturm). Check that $\mathrm{lo}>(k+1)/\ell$.
\item Represent elements of $K=\Q[x]/(f)$ by reduced coefficient vectors. Compute $\rho^{-1}$ by the extended Euclidean algorithm.
\item For a nonzero $g\in K$, determine the sign of $g(\rho)$ as follows. Starting from $[\mathrm{lo},\mathrm{hi}]$, compute a rational enclosure of $g$ on the interval by bounding each monomial. If the enclosure lies on one side of $0$, return its sign. Otherwise bisect, keep the half on which $f$ changes sign, and repeat.
\item Expand the vertex list, computing derived vertices from their parents. Check that every coordinate of every vertex has sign $\ge0$.
\item For each \texttt{root} vertex $(w,v)$, check $A_wv=\rho^{|w|}v$ exactly and $v\ne0$.
\item For each check, recompute $y=\rho^{-1}A_ev_j$ and verify either $y=v_i$ coordinatewise, or $\lambda_i\ge0$, $\sum\lambda_i<1$ and $\operatorname{sign}(\sum_i\lambda_iv_i-y)_t\ge0$ for every coordinate $t$. Check that every pair $(j,e)$ occurs exactly once.
\item Check that some vertex has positive first coordinate.
\end{enumerate}
\medskip

Steps 5--8 establish (C1)--(C3) of Lemma~\ref{lem:certificate}. A check of type ``eq'' is a special case of (C1), with $\lambda$ a unit vector. Step 2 gives $\jsr=\rho>(k+1)/\ell$. The sign test in Step 4 terminates because $g(\rho)\ne0$ whenever $g\ne0$ in $K$ (as $f$ is irreducible), so $g$ has constant sign on a sufficiently small interval around $\rho$, while the enclosures converge to $g(\rho)$ as the interval shrinks.

\subsection{Reconstructing the checks from the printed table}
\label{sec:printedtests}

Table~\ref{tab:certs} and the following instructions suffice to reproduce the finite tests. Stored convex coefficients save computation. For each row treat the printed spectral radius $r$ as a rational decimal. A Sturm count isolates a unique root $\rho$ of the printed polynomial in $(r-10^{-10},r+10^{-10})$. Check $\rho>(k+1)/\ell$. Apply the digits of each listed word from left to right. Expand abbreviated lists as follows.
\begin{itemize}
\item For $(3,25)$ take
$0,1,2,01,001,011,0001,0011,00001,00011$.
\item For any other ellipsis let $a$ be the first listed digit and $q$ the parenthesized count. Put $S=\{a,\ldots,a+s-1\}$. For $\ell=8$ choose $s$ by $q=s(s+1)/2$. Otherwise choose $s$ by $q=s(s+1)/2+s(s-1)$. Take the one-letter words in $S$ and all words $ij$ with $i,j\in S$ and $i<j$. For $\ell\ne8$ include also $aij$ for $i,j\in S$ and $j>a$.
\end{itemize}

For each resulting $w$ solve $(A_w-\rho^{|w|}I)v=0$ over the ordered field $\Q(\rho)$. In every case the eigenvalue is simple and there is a nonnegative solution with largest coordinate $1$, uniquely specifying $v$. Let $S_0$ consist of these vectors. Put $T_e=\rho^{-1}A_e$ and form
\[
 S_{j+1}=S_j\cup\{T_e v:v\in S_j,\ 0\le e<\ell\}.
\]
Write $H(S)$ for the set of nonnegative vectors dominated by convex combinations from $S$. At depth $D$ check that some member of $S_D$ has positive first coordinate and that $S_{D+1}\subset H(S_D)$. For $y\ge0$ test membership in $H(S)$ by solving
\[
 \lambda_v\ge0,\qquad \sum_{v\in S}\lambda_v=1,\qquad
 \sum_{v\in S}\lambda_v v\ge y.
\]
One may enumerate basic solutions of this bounded system over $\Q(\rho)$. Discarding a vector dominated by a convex combination of the others saves work even during construction. Indeed, when $H(S)=H(S')$, positivity and linearity give
$H(S\cup\bigcup_e T_e S)=H(S'\cup\bigcup_e T_e S')$.

\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Base & 2 & 3 & 4 & 5 & 6 & 7 & 8\\
\midrule
Rows & 15 & 22 & 19 & 17 & 14 & 19 & 15\\
Depth $D$ & 8 & 6 & 5 & 5 & 4 & 4 & 4\\
Stored vertices & 786 & 1452 & 1461 & 1412 & 1367 & 2616 & 2291\\
Digit images & 1572 & 4356 & 5844 & 7060 & 8202 & 18312 & 18328\\
\bottomrule
\end{tabular}
\end{center}

Algorithm~V verifies these depth bounds as follows. The explicit vertices are exactly $S_0$. Assign them depth zero and each derived vertex one plus its parent's depth. The maximum depths and aggregate counts are given above. Thus the stored set $\mathcal V$ lies in $S_D$. Its downward convex hull contains $S_0$ and is invariant under every $T_e$, so it contains every $S_j$. Consequently $H(\mathcal V)=H(S_D)$ and the depth test passes. Conversely, success of the depth test makes $H(S_D)$ invariant. Together with the eigenvectors and first-coordinate test this gives the same bounds by Lemma~\ref{lem:certificate}. The number of retained vectors can vary with the pruning order.

\section{A worked example: \texorpdfstring{$\ell=3$}{l=3}, \texorpdfstring{$k=10$}{k=10}}\label{app:example}

For $(\ell,k)=(3,10)$ we have $W=12$, and the three transfer matrices are
\[
\setlength{\arraycolsep}{2.2pt}
\renewcommand{\arraystretch}{0.85}
A_0=\begin{pmatrix}
1&1&1&1&0&0&0&0&0&0&0&0\\
0&1&1&1&0&0&0&0&0&0&0&0\\
0&1&1&1&1&0&0&0&0&0&0&0\\
0&1&1&1&1&0&0&0&0&0&0&0\\
0&0&1&1&1&0&0&0&0&0&0&0\\
0&0&1&1&1&1&0&0&0&0&0&0\\
0&0&1&1&1&1&0&0&0&0&0&0\\
0&0&0&1&1&1&0&0&0&0&0&0\\
0&0&0&1&1&1&1&0&0&0&0&0\\
0&0&0&1&1&1&1&0&0&0&0&0\\
0&0&0&0&1&1&1&0&0&0&0&0\\
0&0&0&0&1&1&1&1&0&0&0&0
\end{pmatrix},\quad
A_1=\begin{pmatrix}
1&1&1&1&0&0&0&0&0&0&0&0\\
1&1&1&1&0&0&0&0&0&0&0&0\\
0&1&1&1&0&0&0&0&0&0&0&0\\
0&1&1&1&1&0&0&0&0&0&0&0\\
0&1&1&1&1&0&0&0&0&0&0&0\\
0&0&1&1&1&0&0&0&0&0&0&0\\
0&0&1&1&1&1&0&0&0&0&0&0\\
0&0&1&1&1&1&0&0&0&0&0&0\\
0&0&0&1&1&1&0&0&0&0&0&0\\
0&0&0&1&1&1&1&0&0&0&0&0\\
0&0&0&1&1&1&1&0&0&0&0&0\\
0&0&0&0&1&1&1&0&0&0&0&0
\end{pmatrix},
\]
and $A_2$ is obtained from $A_1$ by moving every row down by one position (dropping the last row) and inserting the new first row $(1,1,1,0,\dots,0)$. Row $t$ of $A_e$ encodes~\eqref{eq:rec} for $b(3n+e-t)$. For example, the first row of $A_0$ is $b(3n)=b(n)+b(n-1)+b(n-2)+b(n-3)$, because the admissible last digits are $0,3,6,9$.

The spectral radii of the single digits are $\rho(A_0)=\rho(A_2)=\frac{3+\sqrt{17}}2\approx3.5616$ and $\rho(A_1)=2+\sqrt3\approx3.7321$. The latter exceeds the average $11/3$. A Perron eigenvector of $A_1$ is
\[
r=\bigl(1,\,1,\,\sqrt3-1,\,1,\,1,\,\sqrt3-1,\,4\sqrt3-6,\,4\sqrt3-6,\,\sqrt3-1,\,15\sqrt3-25,\,15\sqrt3-25,\,16\sqrt3-27\bigr)^{\mathsf T},
\]
whose entries are all positive ($16\sqrt3-27\approx0.713$ is the smallest). One checks directly that $A_1r=(2+\sqrt3)r$. For instance, the first coordinate is $1+1+(\sqrt3-1)+1=2+\sqrt3$, and the third is $1+(\sqrt3-1)+1=1+\sqrt3=(2+\sqrt3)(\sqrt3-1)$. The eigenvector gives the lower bound. Lemma~\ref{lem:two-sided} gives the matching upper bound. Thus $\jsr=2+\sqrt3$ and
\[
\aup_3(10)=\log_3(2+\sqrt3)\approx1.19875>\log_3\tfrac{11}{3}\approx1.18266 .
\]
The repeated digit $1$ attains the upper exponent by Theorem~\ref{thm:family-proved}. By Theorem~\ref{thm:lower-block}, $\alo_3(10)=\log_3((3+\sqrt{17})/2)\approx1.15618$. Conjecture~\ref{conj:lsr-above} concerns the additional assertion that $3^m+2$ attains the exact window minimum.

\section{Further tables}\label{app:tables}

\subsection{Maximal values}
Table~\ref{tab:ym} lists the sequences $y_m$ of Theorem~\ref{thm:max} for $a\le5$ and $1\le c\le a+1$. The value $c=a+1$ corresponds to $r=\ell-1$, where $y_m=(a+1)^m$ (Theorem~\ref{thm:residue}). The rows $(a,c)=(1,1)$, $(2,1)$, $(2,2)$ and $(4,1)$ are, respectively, Fibonacci numbers $F_{m+2}$, the numerators of the convergents of $\sqrt2$, the sequence~\cite{oeisA028859}, and Fibonacci numbers $F_{3m+2}$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{ccl}
\toprule
$a$ & $c$ & $y_0,y_1,\dots,y_{10}$\\
\midrule
1 & 1 & 1, 2, 3, 5, 8, 13, 21, 34, 55, 89, 144 \\
1 & 2 & 1, 2, 4, 8, 16, 32, 64, 128, 256, 512, 1024 \\
2 & 1 & 1, 3, 7, 17, 41, 99, 239, 577, 1393, 3363, 8119 \\
2 & 2 & 1, 3, 8, 22, 60, 164, 448, 1224, 3344, 9136, 24960 \\
2 & 3 & 1, 3, 9, 27, 81, 243, 729, 2187, 6561, 19683, 59049 \\
3 & 1 & 1, 4, 13, 43, 142, 469, 1549, 5116, 16897, 55807, 184318 \\
3 & 2 & 1, 4, 14, 50, 178, 634, 2258, 8042, 28642, 102010, 363314 \\
3 & 3 & 1, 4, 15, 57, 216, 819, 3105, 11772, 44631, 169209, 641520 \\
3 & 4 & 1, 4, 16, 64, 256, 1024, 4096, 16384, 65536, 262144, 1048576 \\
4 & 1 & 1, 5, 21, 89, 377, 1597, 6765, 28657, 121393, 514229, 2178309 \\
4 & 2 & 1, 5, 22, 98, 436, 1940, 8632, 38408, 170896, 760400, 3383392 \\
4 & 3 & 1, 5, 23, 107, 497, 2309, 10727, 49835, 231521, 1075589, 4996919 \\
4 & 4 & 1, 5, 24, 116, 560, 2704, 13056, 63040, 304384, 1469696, 7096320 \\
4 & 5 & 1, 5, 25, 125, 625, 3125, 15625, 78125, 390625, 1953125, 9765625 \\
5 & 1 & 1, 6, 31, 161, 836, 4341, 22541, 117046, 607771, 3155901, 16387276 \\
5 & 2 & 1, 6, 32, 172, 924, 4964, 26668, 143268, 769676, 4134916, 22213932 \\
5 & 3 & 1, 6, 33, 183, 1014, 5619, 31137, 172542, 956121, 5298231, 29359518 \\
5 & 4 & 1, 6, 34, 194, 1106, 6306, 35954, 204994, 1168786, 6663906, 37994674 \\
5 & 5 & 1, 6, 35, 205, 1200, 7025, 41125, 240750, 1409375, 8250625, 48300000 \\
5 & 6 & 1, 6, 36, 216, 1296, 7776, 46656, 279936, 1679616, 10077696, 60466176 \\
\bottomrule
\end{tabular}
\caption{The maximal values $y_m=\max_{0\le n<\ell^{m+1}}\bkl(n)$ of Theorem~\ref{thm:max}, as a function of $a=\lfloor k/\ell\rfloor$ and $c=\min(r+1,a+1)$. They depend on $(\ell,k)$ only through $(a,c)$.}\label{tab:ym}
\end{table}

The appearance of $F_{3m+2}$ for $(a,c)=(4,1)$ reflects the identity $\varphi^3=2+\sqrt5$, the larger root of $x^2-4x-1$, together with the initial values $F_2=1$ and $F_5=5=a+1$. The case $(a,c)=(4,1)$ occurs for $k=4\ell$ with $\ell\ge5$.

\subsection{Reproducibility}
\begin{sloppypar}
The finite checks supplement the proofs. The polytope calculations use Python with SymPy~\cite{sympy2017}, NumPy~\cite{numpy2020} and SciPy~\cite{scipy2020}. The following tests can also be carried out directly from the displayed recurrences.
\end{sloppypar}
\begin{enumerate}[label=(\arabic*)]
\item For $2\le\ell\le9$, $\ell-1\le k\le\ell^2+\ell-2$, use~\eqref{eq:rec} in increasing order up to the largest complete window with $\ell^{m+1}\le1{,}300{,}000$. For every $m\ge1$ compare the window minimum with the value at the stated or conjectured minimizing index. For $k<\ell^2$ compare the initial-segment maximum with $y_m$ and the value at $n_*(m)$, using the constant sequence for $k=\ell-1$. These tests gave $1{,}729$ matching minima and $1{,}492$ matching maxima. Tests above $\ell^2$ do not prove Conjecture~\ref{conj:lsr-above}.
\item For $2\le\ell\le18$, $0\le j\le\ell-2$, $0\le r\le\ell-2-j$, count paths from zero on successive zero target digits, updating the full vector of carry counts. The inhomogeneous recurrence in the proof of Theorem~\ref{thm:lower-block} agreed through length $20$ in all $969$ cases.
\item For $2\le\ell\le16$, $k=(\ell+c)\ell+r$ with $0\le c\le\ell-1$ and $0\le r\le\ell-2$, iterate the transfer matrices through index $20$. For $r>c$ compare with~\eqref{eq:family-identity}, for $c=r=0$ with~\eqref{eq:above-identity}, for $(c,r)=(1,0)$ with~\eqref{eq:cc-identity}, and in the remaining cases with the recurrence of Theorem~\ref{thm:whole}. Use $x(1)$ for powers and $x(0)$ for repeated digits. All $24{,}138$ integer recurrence checks across $1{,}360$ parameter choices agreed.
\item For each of the $121$ rows of Table~\ref{tab:certs}, the proof requires both the eigenvector equality and all the upper inclusion tests. Appendix~\ref{app:format} describes the checks.
\end{enumerate}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}